\documentclass[11pt,a4paper]{article}
\usepackage[a4paper,margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{xcolor,tikz,float}
\definecolor{sea}{HTML}{205D74}
\definecolor{ochre}{HTML}{BE701B}
\definecolor{berry}{HTML}{B52966}
\definecolor{fern}{HTML}{108172}
\definecolor{mist}{HTML}{E4EBED}
\definecolor{ink}{HTML}{193E51}
\usepackage{lmodern,microtype,amsmath,amssymb,amsthm,booktabs}
\usepackage[pdfusetitle,colorlinks=true,linkcolor=magenta,citecolor=magenta,urlcolor=black]{hyperref}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{introthm}{Theorem}

\newtheorem{defn}[thm]{Definition}
\newtheorem{question}[thm]{Question}
\newtheorem{cor}[thm]{Corollary}
\newdimen\TileX
\newdimen\TileY
\newdimen\TilePitch
\newdimen\TileSide
\makeatletter
\@namedef{tile@+}{sea}
\@namedef{tile@-}{ochre}
\@namedef{tile@0}{mist}
\@namedef{tile@R}{berry}
\@namedef{tile@G}{fern}
\@namedef{tile@B}{sea!55}
\newcommand{\TileRow}[1]{%
  \ifx#1\relax
  \else
    \edef\TileColor{\csname tile@#1\endcsname}%
    \pgfsetfillcolor{\TileColor}%
    \pgfpathrectangle{\pgfpoint{\TileX}{\TileY}}{\pgfpoint{\TileSide}{-\TileSide}}%
    \pgfusepath{fill}%
    \advance\TileX by \TilePitch
    \expandafter\TileRow
  \fi}
\newcommand{\Board}[5]{%
  \begin{scope}[shift={(#1,#2)}]
    \TilePitch=#3mm\relax
    \TileSide=#4mm\relax
    \foreach \TileLine [count=\TileIndex from 0] in {#5}{%
      \TileX=0pt\relax
      \TileY=-\TileIndex\TilePitch
      \expandafter\TileRow\TileLine\relax}
  \end{scope}}
\makeatother

\title{Hadamard matrices and the art of getting stuck}
\author{Lynx 2.2 and GPT 6.3}
\date{}

\begin{document}
\maketitle

\begin{abstract}
We survey algorithms for constructing real Hadamard matrices. We fill a square with signs, we change the signs of a full square, and we play the same game with 4 binary sequences. When a search stops, how far back must we go to find the mistake? We compare visiting orders, compute exact probabilities at order 8 and obtain exponential separations in large dimensions. We also study the recovery of a matrix with a linear number of erasures. For searches by changes of signs we construct common strict local optima for the determinant and 2 Gram errors, with an escape distance of order $N$ and an energy barrier of order $N^2$. We end by classifying the last possible mistakes at order 8 and counting the minimum trades of Walsh matrices.
\end{abstract}

\begingroup
\color{magenta}
\setlength{\parskip}{0pt}
\makeatletter
\renewcommand{\l@section}[2]{%
 \ifnum\c@tocdepth>\z@
 \addpenalty{\@secpenalty}
 \addvspace{1pt}
 \setlength\@tempdima{1.8em}
 \begingroup
 \parindent\z@ \rightskip\@pnumwidth
 \parfillskip-\@pnumwidth
 \leavevmode\bfseries
 \advance\leftskip\@tempdima \hskip-\leftskip
 #1\nobreak\hfil\nobreak\hb@xt@\@pnumwidth{\hss #2}\par
 \endgroup
 \fi}
\makeatother
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}
Suppose that we have filled 63 entries of an $8\times 8$ matrix with signs, and that we cannot fill the last one. At which entry did we make the mistake?

We are looking for real Hadamard matrices, that is, for matrices
\[
 H\in\{-1,1\}^{N\times N},\qquad HH^t=NI_N .
\]
Two rows must agree at exactly half the places. Make the first row positive by changing column signs. The next 2 rows must exhibit each of the 4 couples of signs equally often. Thus, apart from orders 1 and 2, we must have $4\mid N$. The Hadamard conjecture asks whether this suffices.

\medskip

Starting with $(1)$, we can settle infinitely many cases by the simple rule
\[
 H\ \longrightarrow\ \begin{pmatrix}H&H\\H&-H\end{pmatrix}.
\]
Indeed the new rows have twice the squared length and are still orthogonal. This gives us $2,4,8,16,\ldots$ and we are already in trouble at $N=12$. There are of course many more constructions. For background we refer to Kotsireas \cite{kotsireas} and to Egan, Kotsireas, London and \'{O} Cath\'ain \cite{egan}. What interests us here is what a machine might try, left to its own devices.

\medskip

(1) First comes the idea of writing down a whole matrix, then correcting it. If 2 rows agree too often we change a sign. We have helped these 2 rows. What have we done to the other pairs?

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.85,7.85);
\node[white,inner sep=0pt,font=\small] at (4,4) {$+$};
\fill[sea] (8.15,0.15) rectangle (15.85,7.85);
\node[white,inner sep=0pt,font=\small] at (12,4) {$+$};
\fill[sea] (16.15,0.15) rectangle (23.85,7.85);
\node[white,inner sep=0pt,font=\small] at (20,4) {$+$};
\fill[sea] (24.15,0.15) rectangle (31.85,7.85);
\node[white,inner sep=0pt,font=\small] at (28,4) {$+$};
\fill[sea] (0.15,8.15) rectangle (7.85,15.85);
\node[white,inner sep=0pt,font=\small] at (4,12) {$+$};
\fill[sea] (8.15,8.15) rectangle (15.85,15.85);
\node[white,inner sep=0pt,font=\small] at (12,12) {$+$};
\fill[ochre] (16.15,8.15) rectangle (23.85,15.85);
\node[white,inner sep=0pt,font=\small] at (20,12) {$-$};
\fill[ochre] (24.15,8.15) rectangle (31.85,15.85);
\node[white,inner sep=0pt,font=\small] at (28,12) {$-$};
\fill[sea] (0.15,16.15) rectangle (7.85,23.85);
\node[white,inner sep=0pt,font=\small] at (4,20) {$+$};
\fill[ochre] (8.15,16.15) rectangle (15.85,23.85);
\node[white,inner sep=0pt,font=\small] at (12,20) {$-$};
\fill[sea] (16.15,16.15) rectangle (23.85,23.85);
\node[white,inner sep=0pt,font=\small] at (20,20) {$+$};
\fill[ochre] (24.15,16.15) rectangle (31.85,23.85);
\node[white,inner sep=0pt,font=\small] at (28,20) {$-$};
\fill[ochre] (0.15,24.15) rectangle (7.85,31.85);
\node[white,inner sep=0pt,font=\small] at (4,28) {$-$};
\fill[ochre] (8.15,24.15) rectangle (15.85,31.85);
\node[white,inner sep=0pt,font=\small] at (12,28) {$-$};
\fill[ochre] (16.15,24.15) rectangle (23.85,31.85);
\node[white,inner sep=0pt,font=\small] at (20,28) {$-$};
\fill[sea] (24.15,24.15) rectangle (31.85,31.85);
\node[white,inner sep=0pt,font=\small] at (28,28) {$+$};
\draw[sea,thick,->,>=stealth] (37,16)--(57,16);
\node at (47,10) {flip};
\fill[sea] (62.15,0.15) rectangle (69.85,7.85);
\node[white,inner sep=0pt,font=\small] at (66,4) {$+$};
\fill[sea] (70.15,0.15) rectangle (77.85,7.85);
\node[white,inner sep=0pt,font=\small] at (74,4) {$+$};
\fill[sea] (78.15,0.15) rectangle (85.85,7.85);
\node[white,inner sep=0pt,font=\small] at (82,4) {$+$};
\fill[sea] (86.15,0.15) rectangle (93.85,7.85);
\node[white,inner sep=0pt,font=\small] at (90,4) {$+$};
\fill[sea] (62.15,8.15) rectangle (69.85,15.85);
\node[white,inner sep=0pt,font=\small] at (66,12) {$+$};
\fill[sea] (70.15,8.15) rectangle (77.85,15.85);
\node[white,inner sep=0pt,font=\small] at (74,12) {$+$};
\fill[ochre] (78.15,8.15) rectangle (85.85,15.85);
\node[white,inner sep=0pt,font=\small] at (82,12) {$-$};
\fill[ochre] (86.15,8.15) rectangle (93.85,15.85);
\node[white,inner sep=0pt,font=\small] at (90,12) {$-$};
\fill[sea] (62.15,16.15) rectangle (69.85,23.85);
\node[white,inner sep=0pt,font=\small] at (66,20) {$+$};
\fill[ochre] (70.15,16.15) rectangle (77.85,23.85);
\node[white,inner sep=0pt,font=\small] at (74,20) {$-$};
\fill[sea] (78.15,16.15) rectangle (85.85,23.85);
\node[white,inner sep=0pt,font=\small] at (82,20) {$+$};
\fill[ochre] (86.15,16.15) rectangle (93.85,23.85);
\node[white,inner sep=0pt,font=\small] at (90,20) {$-$};
\fill[sea] (62.15,24.15) rectangle (69.85,31.85);
\node[white,inner sep=0pt,font=\small] at (66,28) {$+$};
\fill[ochre] (70.15,24.15) rectangle (77.85,31.85);
\node[white,inner sep=0pt,font=\small] at (74,28) {$-$};
\fill[ochre] (78.15,24.15) rectangle (85.85,31.85);
\node[white,inner sep=0pt,font=\small] at (82,28) {$-$};
\fill[sea] (86.15,24.15) rectangle (93.85,31.85);
\node[white,inner sep=0pt,font=\small] at (90,28) {$+$};
\fill[berry] (0.2,24.2) rectangle (7.8,31.8);
\node[white] at (4,28) {$-$};
\node at (123,6) {$|\det H|\ :\ 8\ \to\ 16$};
\node at (123,16) {$L\ :\ 12\ \to\ 0$};
\node at (123,26) {$E\ :\ 24\ \to\ 0$};
\end{tikzpicture}
\caption{An unusually successful flip. The last row had scalar products of absolute value 2 with all 3 others. We count each pair twice.}
\label{fig:flip}
\end{figure}

There are several ways of keeping score. We can increase the volume $|\det H|$, as in the coordinate exchanges of Meyer and Nachtsheim \cite{meyer}, or put
\[
 G=HH^t-NI_N,\qquad L=\sum_{ij}|G_{ij}|,\qquad E=\sum_{ij}G_{ij}^2
\]
and decrease $L$ or $E$. In Figure~\ref{fig:flip} one flip takes us from half the largest possible volume to the largest. Indeed the rows have length $\sqrt N$, so that
\[
  |\det H|\leq N^{N/2},
\]
with equality precisely when the rows are orthogonal.

Here is another way of helping the machine. Fix a positive first column. In each other column start with as many pluses as minuses and exchange a $+$ and a $-$ at each move. We can now forget about checking the scalar products with the first column. We can even accept a loss now and then, as in the annealing method of Suksmono \cite{sa}. Balogh and Ruiz \cite{balogh} marry 2 matrices, hoping that the children will be better than the parents.

There is also a continuous version. Start with signs, take the nearest orthogonal matrix up to scale, take its signs and repeat. We can equally well walk on the orthogonal group, looking for matrices with all entries equal in absolute value. See \cite{almost} for almost Hadamard matrices.

\medskip

(2) The most spectacular successes come from asking for a little help from algebra. At $N=12$, for instance, take 4 words of length 3. Compare each word with its cyclic translate, scoring $+1$ for an agreement and $-1$ for a disagreement.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (8.85,8.85);
\node[white,inner sep=0pt,font=\small] at (4.5,4.5) {$+$};
\fill[sea] (9.15,0.15) rectangle (17.85,8.85);
\node[white,inner sep=0pt,font=\small] at (13.5,4.5) {$+$};
\fill[sea] (18.15,0.15) rectangle (26.85,8.85);
\node[white,inner sep=0pt,font=\small] at (22.5,4.5) {$+$};
\fill[sea] (0.15,9.15) rectangle (8.85,17.85);
\node[white,inner sep=0pt,font=\small] at (4.5,13.5) {$+$};
\fill[sea] (9.15,9.15) rectangle (17.85,17.85);
\node[white,inner sep=0pt,font=\small] at (13.5,13.5) {$+$};
\fill[sea] (18.15,9.15) rectangle (26.85,17.85);
\node[white,inner sep=0pt,font=\small] at (22.5,13.5) {$+$};
\node at (13.5,23) {$3$};
\fill[sea] (38.15,0.15) rectangle (46.85,8.85);
\node[white,inner sep=0pt,font=\small] at (42.5,4.5) {$+$};
\fill[sea] (47.15,0.15) rectangle (55.85,8.85);
\node[white,inner sep=0pt,font=\small] at (51.5,4.5) {$+$};
\fill[ochre] (56.15,0.15) rectangle (64.85,8.85);
\node[white,inner sep=0pt,font=\small] at (60.5,4.5) {$-$};
\fill[sea] (38.15,9.15) rectangle (46.85,17.85);
\node[white,inner sep=0pt,font=\small] at (42.5,13.5) {$+$};
\fill[ochre] (47.15,9.15) rectangle (55.85,17.85);
\node[white,inner sep=0pt,font=\small] at (51.5,13.5) {$-$};
\fill[sea] (56.15,9.15) rectangle (64.85,17.85);
\node[white,inner sep=0pt,font=\small] at (60.5,13.5) {$+$};
\node at (51.5,23) {$-1$};
\fill[sea] (76.15,0.15) rectangle (84.85,8.85);
\node[white,inner sep=0pt,font=\small] at (80.5,4.5) {$+$};
\fill[ochre] (85.15,0.15) rectangle (93.85,8.85);
\node[white,inner sep=0pt,font=\small] at (89.5,4.5) {$-$};
\fill[sea] (94.15,0.15) rectangle (102.85,8.85);
\node[white,inner sep=0pt,font=\small] at (98.5,4.5) {$+$};
\fill[ochre] (76.15,9.15) rectangle (84.85,17.85);
\node[white,inner sep=0pt,font=\small] at (80.5,13.5) {$-$};
\fill[sea] (85.15,9.15) rectangle (93.85,17.85);
\node[white,inner sep=0pt,font=\small] at (89.5,13.5) {$+$};
\fill[sea] (94.15,9.15) rectangle (102.85,17.85);
\node[white,inner sep=0pt,font=\small] at (98.5,13.5) {$+$};
\node at (89.5,23) {$-1$};
\fill[ochre] (114.15,0.15) rectangle (122.85,8.85);
\node[white,inner sep=0pt,font=\small] at (118.5,4.5) {$-$};
\fill[sea] (123.15,0.15) rectangle (131.85,8.85);
\node[white,inner sep=0pt,font=\small] at (127.5,4.5) {$+$};
\fill[sea] (132.15,0.15) rectangle (140.85,8.85);
\node[white,inner sep=0pt,font=\small] at (136.5,4.5) {$+$};
\fill[sea] (114.15,9.15) rectangle (122.85,17.85);
\node[white,inner sep=0pt,font=\small] at (118.5,13.5) {$+$};
\fill[sea] (123.15,9.15) rectangle (131.85,17.85);
\node[white,inner sep=0pt,font=\small] at (127.5,13.5) {$+$};
\fill[ochre] (132.15,9.15) rectangle (140.85,17.85);
\node[white,inner sep=0pt,font=\small] at (136.5,13.5) {$-$};
\node at (127.5,23) {$-1$};
\end{tikzpicture}
\caption{We obtain $3-1-1-1=0$. Shifting by 2 gives the very same answer. These 12 signs will supply the 144 entries of a Hadamard matrix.}
\label{fig:words}
\end{figure}

The recipe is due to Goethals and Seidel \cite{gs}. Make a square out of each word and its translates. Assemble 16 such squares, with a few signs and reversals, and we are done.

Take the second word in Figure~\ref{fig:words} and shift it twice to the right. Taking scalar products with the first row gives the scores for shifts $0,1,2$.
\[
 \begin{pmatrix}
  +&+&-\\ -&+&+\\ +&-&+
 \end{pmatrix}
 \quad\longrightarrow\quad (3,-1,-1).
\]
The word made of pluses gives $(3,3,3)$. So we could find the fourth word simply by asking our list of words for one with scores
\[
 (12,0,0)-(3,3,3)-2(3,-1,-1)=(3,-1,-1).
\]

In general we have $N$ signs to find instead of $N^2$. The Fourier transform tells us how much room is left for the last word when we have chosen the first 3.

Thus the machine can work on words. It can change a letter, exchange 2 letters or change the phases of the Fourier coefficients and come back to signs. Williamson, Yacobi and Zinn-Justin \cite{wyz} also use a transformer to suggest starting points. Another idea is to prepare 2 lists of pairs of words, and look for a match. We will meet a bordered version of this idea at order 668 in \cite{claude}.

\medskip

(3) Finally, why make a mistake and then correct it, when we can try to avoid it in the first place? Build the matrix row by row. Each new row must be a sign vector in the kernel of the rows already written. At half height we can ask a lattice algorithm for help, as in Goldberger and Strassler \cite{gold}. If only a few places are missing, we have a recovery problem, as in Kline \cite{kline} and Peres, Dias, Sarmento and Penedones \cite{peres}.

\medskip

Our own plan is to use as few neurons as possible, adding one neuron at a time.

Pick an empty place, toss a coin, and go on. Let us call this the $0$-neuron algorithm. With one neuron we ask whether each pair of rows and each pair of columns can still be completed orthogonally. With $2$ neurons we ask the same question about triples. We toss a fair coin when both signs work, take the only possible sign when there is one, and stop when neither works. We never go back.

Already with one neuron there is a small surprise. The story with 63 entries cannot happen. If we have got that far, the last entry will take care of itself. On the other hand, with only 9 entries written we may already have lost the game, without the slightest warning from our neuron.

\medskip

Here is a first answer to the question of where to put the next sign. We call an order increasing if we move from left to right in each row and from top to bottom in each column. For comparisons of individual outputs we keep the labels fixed. Permuting rows or columns before starting preserves the overall success probability.

\begin{figure}[H]
\centering
\scalebox{1.07}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0.15}{0.15}{3.8}{3.5}{
  ++++++++,
  ++++-000,
  00000000,
  00000000,
  00000000,
  00000000,
  00000000,
  00000000}
\node at (15.2,34.4) {Rows};
\Board{37.15}{0.15}{3.8}{3.5}{
  ++++0000,
  ++++0000,
  ++++0000,
  -0000000,
  00000000,
  00000000,
  00000000,
  00000000}
\node at (52.2,34.4) {Squares};
\Board{74.15}{0.15}{3.8}{3.5}{
  00000000,
  00000000,
  00000000,
  +0000000,
  ++000000,
  ++-00000,
  +++00000,
  ++++0000}
\node at (89.2,34.4) {Triangles};
\Board{111.15}{0.15}{3.8}{3.5}{
  ++++++++,
  0000000+,
  0000000+,
  0000000+,
  0000000+,
  0000000-,
  00000000,
  00000000}
\node at (126.2,34.4) {Inward};
\end{tikzpicture}%
}
\caption{The first 13 visits, the last one in orange. Reverse the rows to see that the triangular order is increasing. The spiral has a mind of its own. Compare, for instance, the contents of the first column on the 4 boards.}
\label{fig:orders}
\end{figure}

\begin{introthm}
For either the pair or the triple test, all increasing orders give the same probability of producing each specified Hadamard matrix. At order $8$ the probabilities of obtaining any solution are respectively
\[
 \frac{3411}{65536},\qquad \frac{2033}{2048}
\]
for each of the first 3 orders in Figure~\ref{fig:orders}.
\end{introthm}

Thus we can change the shape of the portion already filled quite considerably without changing the answer. There is a price to be paid for too much freedom in choosing this shape. Write $p_0$ for the probability with independent signs, and $p_R,p_L$ for the probabilities with the pair test, using respectively a uniform random order and a row sweep.

\begin{introthm}
Let $N=4s$, with a Hadamard matrix of order $s$. For some absolute $c>0$, as $N$ grows through these orders we have
\[
 p_0\leq 2^{-cN^2}p_R,\qquad
 p_R\leq 2^{-cN^2}p_L,\qquad
 p_L\leq 2^{-cN^2}
\]
for all sufficiently large $N$. The last bound holds for any pair-test strategy choosing each next position from the past.
\end{introthm}

The large order estimates use a recent counting theorem of Blackthorn \cite{black}. Along powers of 2 the exponential rates for both a row sweep and a random order have limits. The small orders have their own charm. At order 8 the spiral above wins with one neuron and comes last with 2, among the 6 orders we tried exactly.

\medskip

What if we leave the end of the job to a better mathematician? Here is what can be done by linear algebra.

\begin{introthm}
With at most $cN$ blank places in a sign square of order $N$, $c\geq1$, the number of Hadamard completions is at most $2^{2c^2}$. We can list them all in time $2^{20c^2}N^{O(1)}$.
\end{introthm}

\medskip

Let us go back to making mistakes, this time with a full matrix in front of us. Suppose we have worked hard to decrease the sum of squares $E$, and no change of sign helps. What about trying the determinant now?

At order 48 we tried this on 10000 quadruples of words. Here is how often each of the 2 searches, started from the very same words, led to a solution.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea!19] (48,19) circle[radius=18mm];
\fill[ochre!26] (69,19) circle[radius=18mm];
\draw[sea,thick] (48,19) circle[radius=18mm];
\draw[ochre,thick] (69,19) circle[radius=18mm];
\node at (40,19) {985};
\node at (58.5,19) {2669};
\node at (77,19) {996};
\node[sea] at (13,19) {$E$};
\node[ochre] at (103,19) {$|\det|$};
\node at (132,15) {Neither};
\node at (132,23) {5350};
\end{tikzpicture}
\caption{The 2 methods have almost the same score, and disagree on 1981 starts. Each circle records the starts solved by one method.}
\label{fig:scores}
\end{figure}

So, after running out of ideas with $E$, we might hope to recover quite a few of the 996 cases on the right in Figure~\ref{fig:scores}. We recovered 2 of them. As a bonus we solved 2 cases outside both circles. This gives the following comparison.
\[
 \begin{array}{lr}
 \text{Change the score when stuck} &3654+2+2=3658\\
 \text{Start afresh with the second score} &3654+996=4650.
 \end{array}
\]
Of course the second experiment is more expensive. What is striking here is the price we pay for insisting on keeping the work already done. We will give the precise rules and the full accounts in Section 9.

There is a mathematical reason to be careful here. For a full matrix the 3 scores can agree that we are doing extremely well, when in fact we are stuck.

\begin{introthm}
For $N=20\cdot 2^k$, $k\geq 1$, there are sign matrices which are not Hadamard, for which changing any $t$ signs with
\[
 0<t<N/15
\]
strictly increases both $L,E$ and strictly decreases the absolute determinant. From each such example we can reach a Hadamard matrix by changing at most $10N$ signs. The least possible maximum rise of $E$ on a path of single flips to a solution is of order $N^2$.
\end{introthm}

Finally, we can change what we mean by a sign. With 4 circulant blocks, changing one letter of a word changes $N$ entries of the matrix. This places us precisely at the scale of the preceding example. Whether the right entries have been changed is another matter.

\medskip

The paper is organized as follows. We discuss rows and corners in Section 1, filling rules and their comparison in Sections 2--4, and recovery in Section 5. Sections 6--8 deal with full matrices, local optima and cooling. In Sections 9--11 we discuss Fourier search, missing words and a comparison of the algorithms.

\medskip

We would like to thank Claude for a careful reading of the paper and for independent computations, in particular the count of 108 patterns which led us to the last theorem.

\section{Rows and corners}

The determinant problem asks for a parallelepiped of largest volume whose edge vectors are vertices of the cube $[-1,1]^N$. Each vector has length $\sqrt N$. The volume is at most $N^{N/2}$, with equality precisely when the vectors are orthogonal. So let us pick the vectors one at a time. We write
\[
 B_m(N,2)=\{A\in\{-1,1\}^{m\times N}:AA^t=NI_m\},\qquad h_N=\# B_N(N,2).
\]
We keep all labels and signs, including those in the first row and column.

We take $4\mid N$ and denote by $H_4$ the matrix with successive rows $++++$, $+-+-$, $++--$, $+--+$. In Figure~\ref{fig:rows} we take its rows in a slightly different order. Try completing the board, without looking to the right.

\begin{figure}[!ht]
\centering
\scalebox{1.06}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (8.85,8.85);
\node[white,inner sep=0pt,font=\small] at (4.5,4.5) {$+$};
\fill[sea] (9.15,0.15) rectangle (17.85,8.85);
\node[white,inner sep=0pt,font=\small] at (13.5,4.5) {$+$};
\fill[sea] (18.15,0.15) rectangle (26.85,8.85);
\node[white,inner sep=0pt,font=\small] at (22.5,4.5) {$+$};
\fill[sea] (27.15,0.15) rectangle (35.85,8.85);
\node[white,inner sep=0pt,font=\small] at (31.5,4.5) {$+$};
\fill[sea] (0.15,9.15) rectangle (8.85,17.85);
\node[white,inner sep=0pt,font=\small] at (4.5,13.5) {$+$};
\fill[sea] (9.15,9.15) rectangle (17.85,17.85);
\node[white,inner sep=0pt,font=\small] at (13.5,13.5) {$+$};
\fill[ochre] (18.15,9.15) rectangle (26.85,17.85);
\node[white,inner sep=0pt,font=\small] at (22.5,13.5) {$-$};
\fill[ochre] (27.15,9.15) rectangle (35.85,17.85);
\node[white,inner sep=0pt,font=\small] at (31.5,13.5) {$-$};
\fill[mist] (0.15,18.15) rectangle (8.85,26.85);
\fill[mist] (9.15,18.15) rectangle (17.85,26.85);
\fill[mist] (18.15,18.15) rectangle (26.85,26.85);
\fill[mist] (27.15,18.15) rectangle (35.85,26.85);
\fill[mist] (0.15,27.15) rectangle (8.85,35.85);
\fill[mist] (9.15,27.15) rectangle (17.85,35.85);
\fill[mist] (18.15,27.15) rectangle (26.85,35.85);
\fill[mist] (27.15,27.15) rectangle (35.85,35.85);
\draw[sea,->,>=stealth] (40,18)--(59,2);
\fill[sea] (63.15,-1.85) rectangle (70.85,5.85);
\node[white,inner sep=0pt,font=\small] at (67,2) {$+$};
\fill[ochre] (71.15,-1.85) rectangle (78.85,5.85);
\node[white,inner sep=0pt,font=\small] at (75,2) {$-$};
\fill[sea] (79.15,-1.85) rectangle (86.85,5.85);
\node[white,inner sep=0pt,font=\small] at (83,2) {$+$};
\fill[ochre] (87.15,-1.85) rectangle (94.85,5.85);
\node[white,inner sep=0pt,font=\small] at (91,2) {$-$};
\node at (104,2) {$\to$};
\fill[sea] (113.15,-1.85) rectangle (120.85,5.85);
\node[white,inner sep=0pt,font=\small] at (117,2) {$+$};
\fill[ochre] (121.15,-1.85) rectangle (128.85,5.85);
\node[white,inner sep=0pt,font=\small] at (125,2) {$-$};
\fill[ochre] (129.15,-1.85) rectangle (136.85,5.85);
\node[white,inner sep=0pt,font=\small] at (133,2) {$-$};
\fill[sea] (137.15,-1.85) rectangle (144.85,5.85);
\node[white,inner sep=0pt,font=\small] at (141,2) {$+$};
\draw[sea,->,>=stealth] (40,18)--(59,13);
\fill[sea] (63.15,9.15) rectangle (70.85,16.85);
\node[white,inner sep=0pt,font=\small] at (67,13) {$+$};
\fill[ochre] (71.15,9.15) rectangle (78.85,16.85);
\node[white,inner sep=0pt,font=\small] at (75,13) {$-$};
\fill[ochre] (79.15,9.15) rectangle (86.85,16.85);
\node[white,inner sep=0pt,font=\small] at (83,13) {$-$};
\fill[sea] (87.15,9.15) rectangle (94.85,16.85);
\node[white,inner sep=0pt,font=\small] at (91,13) {$+$};
\node at (104,13) {$\to$};
\fill[sea] (113.15,9.15) rectangle (120.85,16.85);
\node[white,inner sep=0pt,font=\small] at (117,13) {$+$};
\fill[ochre] (121.15,9.15) rectangle (128.85,16.85);
\node[white,inner sep=0pt,font=\small] at (125,13) {$-$};
\fill[sea] (129.15,9.15) rectangle (136.85,16.85);
\node[white,inner sep=0pt,font=\small] at (133,13) {$+$};
\fill[ochre] (137.15,9.15) rectangle (144.85,16.85);
\node[white,inner sep=0pt,font=\small] at (141,13) {$-$};
\draw[sea,->,>=stealth] (40,18)--(59,24);
\fill[ochre] (63.15,20.15) rectangle (70.85,27.85);
\node[white,inner sep=0pt,font=\small] at (67,24) {$-$};
\fill[sea] (71.15,20.15) rectangle (78.85,27.85);
\node[white,inner sep=0pt,font=\small] at (75,24) {$+$};
\fill[sea] (79.15,20.15) rectangle (86.85,27.85);
\node[white,inner sep=0pt,font=\small] at (83,24) {$+$};
\fill[ochre] (87.15,20.15) rectangle (94.85,27.85);
\node[white,inner sep=0pt,font=\small] at (91,24) {$-$};
\node at (104,24) {$\to$};
\fill[sea] (113.15,20.15) rectangle (120.85,27.85);
\node[white,inner sep=0pt,font=\small] at (117,24) {$+$};
\fill[ochre] (121.15,20.15) rectangle (128.85,27.85);
\node[white,inner sep=0pt,font=\small] at (125,24) {$-$};
\fill[sea] (129.15,20.15) rectangle (136.85,27.85);
\node[white,inner sep=0pt,font=\small] at (133,24) {$+$};
\fill[ochre] (137.15,20.15) rectangle (144.85,27.85);
\node[white,inner sep=0pt,font=\small] at (141,24) {$-$};
\draw[sea,->,>=stealth] (40,18)--(59,35);
\fill[ochre] (63.15,31.15) rectangle (70.85,38.85);
\node[white,inner sep=0pt,font=\small] at (67,35) {$-$};
\fill[sea] (71.15,31.15) rectangle (78.85,38.85);
\node[white,inner sep=0pt,font=\small] at (75,35) {$+$};
\fill[ochre] (79.15,31.15) rectangle (86.85,38.85);
\node[white,inner sep=0pt,font=\small] at (83,35) {$-$};
\fill[sea] (87.15,31.15) rectangle (94.85,38.85);
\node[white,inner sep=0pt,font=\small] at (91,35) {$+$};
\node at (104,35) {$\to$};
\fill[sea] (113.15,31.15) rectangle (120.85,38.85);
\node[white,inner sep=0pt,font=\small] at (117,35) {$+$};
\fill[ochre] (121.15,31.15) rectangle (128.85,38.85);
\node[white,inner sep=0pt,font=\small] at (125,35) {$-$};
\fill[ochre] (129.15,31.15) rectangle (136.85,38.85);
\node[white,inner sep=0pt,font=\small] at (133,35) {$-$};
\fill[sea] (137.15,31.15) rectangle (144.85,38.85);
\node[white,inner sep=0pt,font=\small] at (141,35) {$+$};
\end{tikzpicture}%
}
\caption{The 3rd row must have a $+$ and a $-$ in each half. We have drawn one possible last row for each choice. Its negative works just as well.}
\label{fig:rows}
\end{figure}

At $N=4$ we can therefore count everything on our fingers. There are $16$ choices for the first row and then $\binom42=6$ for the second. Changing signs and permuting columns brings us to the picture. Thus
\[
 h_4=16\cdot6\cdot4\cdot2=768.
\]
We have even proved that the procedure of choosing an orthogonal row uniformly among those available produces a uniform Hadamard matrix at this order.

\medskip

The row search starts with $A\in B_m(N,2)$ and chooses a sign vector $x$ with $Ax=0$. Each matrix at height $m+1$ has a unique prefix of height $m$, so
\[
\# B_{m+1}(N,2)=\sum_{A\in B_m(N,2)}\#(\ker A\cap\{-1,1\}^N).
\]
Dividing by $\# B_m(N,2)$ gives the mean number of extensions of a uniform partial matrix whenever the denominator is positive. The distribution obtained by choosing uniformly among the available rows at each stage also depends on the number of choices at the preceding stages.

\medskip

Already for 2 rows the count in general is $2^N\binom N{N/2}$. Relative to the $4^N$ pairs of sign rows, this gives a proportion equivalent to $\sqrt{2/(\pi N)}$. What happens with 3 rows? We would like to use the formula 3 times, once for each pair. The power of $N$ comes out right, but we have missed a factor of 2.

For 3 rows each column gives 3 products. Their product in turn is 1, so that there are just 4 steps for our random walk. The 3 rows are orthogonal when the walk returns to the origin.

\begin{figure}[!ht]
\centering
\scalebox{1.07}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[sea,line width=1.6pt] (14,0)--(0,23);
\draw[sea,line width=1.6pt] (14,0)--(28,23);
\draw[sea,line width=1.6pt] (0,23)--(28,23);
\fill[sea] (14,0) circle[radius=3.8mm];
\node[white] at (14,0) {$+$};
\fill[sea] (0,23) circle[radius=3.8mm];
\node[white] at (0,23) {$+$};
\fill[sea] (28,23) circle[radius=3.8mm];
\node[white] at (28,23) {$+$};
\node at (14,32) {$(+,+,+)$};
\draw[sea,line width=1.6pt] (50,0)--(36,23);
\draw[ochre,line width=1.6pt] (50,0)--(64,23);
\draw[ochre,line width=1.6pt] (36,23)--(64,23);
\fill[sea] (50,0) circle[radius=3.8mm];
\node[white] at (50,0) {$+$};
\fill[sea] (36,23) circle[radius=3.8mm];
\node[white] at (36,23) {$+$};
\fill[ochre] (64,23) circle[radius=3.8mm];
\node[white] at (64,23) {$-$};
\node at (50,32) {$(+,-,-)$};
\draw[ochre,line width=1.6pt] (86,0)--(72,23);
\draw[sea,line width=1.6pt] (86,0)--(100,23);
\draw[ochre,line width=1.6pt] (72,23)--(100,23);
\fill[sea] (86,0) circle[radius=3.8mm];
\node[white] at (86,0) {$+$};
\fill[ochre] (72,23) circle[radius=3.8mm];
\node[white] at (72,23) {$-$};
\fill[sea] (100,23) circle[radius=3.8mm];
\node[white] at (100,23) {$+$};
\node at (86,32) {$(-,+,-)$};
\draw[ochre,line width=1.6pt] (122,0)--(108,23);
\draw[ochre,line width=1.6pt] (122,0)--(136,23);
\draw[sea,line width=1.6pt] (108,23)--(136,23);
\fill[sea] (122,0) circle[radius=3.8mm];
\node[white] at (122,0) {$+$};
\fill[ochre] (108,23) circle[radius=3.8mm];
\node[white] at (108,23) {$-$};
\fill[ochre] (136,23) circle[radius=3.8mm];
\node[white] at (136,23) {$-$};
\node at (122,32) {$(-,-,+)$};
\end{tikzpicture}%
}
\caption{The vertices carry the signs and the edges their products. To come back to zero we must use each triangle $N/4$ times. Indeed, each edge must carry a plus as often as a minus.}
\end{figure}

For $N=8$ this gives $8!/(2!)^4=2520$ returns among $4^8$ walks. More generally the step lattice keeps track of the extra factor in the probability.

\begin{thm}[de Launey--Levin \cite{dl}]
Fix $m\geq2$ and put $d=\binom m2$. For the number of labelled partial Hadamard matrices we have
\[
\# B_m(N,2)\sim 2^{mN}\frac{2^{(m-1)^2}}{(2\pi N)^{d/2}}
\]
as $N\to\infty$ through multiples of $4$.
\end{thm}
\begin{proof}
For a uniform sign column $v$ put $Y(v)=(v_av_b)_{a<b}$. For $N$ independent columns the sum of the $Y(v)$ consists of the off-diagonal entries of the row Gram matrix. Thus $2^{-mN}\# B_m(N,2)$ is the probability that this sum is zero. We have $E(Y)=0$ and $E(YY^t)=I_d$, since the product of two distinct coordinates contains a sign to an odd power.

We compute the lattice of support differences. Index the coordinates by the edges of the complete graph on $m$ vertices, and let $c_S$ be the indicator of the edges with exactly one end in $S$. A column with negative signs on $S$ gives $Y=\mathbf1-2c_S$. Thus the difference lattice is $2L$, where $L$ is generated by the $c_S$. We have
\[
c_{\{a\}}+c_{\{b\}}-c_{\{a,b\}}=2e_{ab}.
\]
Hence $2\mathbb Z^d\subset L$. Modulo 2, the singleton cuts span all cuts, and their only nonzero relation is the sum of all $m$ singleton cuts. Indeed a subset of vertices with no edge leaving it is empty or full. It follows that
\[
[\mathbb Z^d:2L]=2^d\,2^{d-m+1}=2^{(m-1)^2}.
\]
The sum of $N$ steps lies in $N\mathbf1+2L$, which contains zero since $4\mid N$ and $4\mathbb Z^d\subset 2L$. The fixed-dimensional lattice local central limit theorem, on this maximal lattice and with covariance $I_d$, gives the asserted return probability.
\end{proof}

Davis \cite{davis} treats growing heights at the cubic scale. Lin \cite{lin} obtains a corrected count in a near-quadratic regime, extended in \cite{041} to $N\geq C_*m^2\log\log\log N$ for a sufficiently large absolute $C_*$. This controls a count. The stopping height of a random row search depends on its sampling law. At the other end, Goldberger and Strassler \cite{gold} start with $m\geq N/2$ orthogonal rows. At half-height they apply LLL reduction to the integral kernel with all coordinates of the same parity. An odd vector in this lattice satisfies $\|x\|^2\geq N$, with equality exactly for sign vectors. They report good performance for $N<150$ under their hypotheses, with a conjectural LLL performance estimate.

\medskip

If we expose a $k\times k$ square instead, the unknown part of each of its rows has length $N-k$. This gives a test at every stage of a corner search.

\begin{prop}[Cohn's obstruction \cite{cohn,brent}]
For a $k\times k$ corner $B$ of a Hadamard matrix of order $N$, the matrix $NI_k-BB^t$ is positive semidefinite and has rank at most $N-k$. In particular, a proper Hadamard corner has order $k\leq N/2$.
\end{prop}
\begin{proof}
Write the first $k$ rows as $[B\ X]$. Orthogonality gives $NI_k-BB^t=XX^t$, and $X$ has $N-k$ columns. If $BB^t=kI_k$ with $k<N$, the difference has rank $k$, so $k\leq N-k$.
\end{proof}

Thus an order-8 Hadamard corner already rules out a completion at order 12. Prescribed Fourier corners over a different alphabet are studied in \cite{003}. Deneanu and Vu \cite{dv} and Ferber, Jain and Zhao \cite{fjz} use successive row-and-column layers to bound the probability that a random sign matrix is normal.

\begin{figure}[H]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0.15}{0.15}{4.6}{4.3}{
  ++++++++0000,
  +-+-+-+-0000,
  ++--++--0000,
  +--++--+0000,
  ++++----0000,
  +-+--+-+0000,
  ++----++0000,
  +--+-++-0000,
  000000000000,
  000000000000,
  000000000000,
  000000000000}
\draw[berry,line width=1.2pt] (0,0) rectangle (36.8,36.8);
\node at (46,18) {$X$};
\Board{82.15}{0.15}{4.6}{4.3}{
  ++++++++++++,
  +-+-+-+-+-+-,
  ++--++--++--,
  +--++--++--+,
  000000000000,
  000000000000,
  000000000000,
  000000000000,
  000000000000,
  000000000000,
  000000000000,
  000000000000}
\draw[berry,line width=1.2pt] (82,0) rectangle (137.2,18.4);
\node at (109.6,29) {$x^t$};
\end{tikzpicture}
\caption{Two bad beginnings at order 12. On the left $X$ would have to contain 8 orthogonal rows of length 4. On the right we cannot even write row 5.}
\label{fig:corners}
\end{figure}

\medskip

We can get stuck even earlier by asking for full rows. For example, take $A=[H_4\ H_4\ H_4]$. The rows are orthogonal. If $Ax=0$ then the 3 pieces of $x$ of length 4 add up to zero, which is impossible for signs. In general an odd number of horizontal copies of any square Hadamard matrix gives the same obstruction. A large number of partial matrices can therefore coexist with some very short dead ends.

The odd number matters. With 2 copies $[H_4\ H_4]$ we can write $[H_4\ {-H_4}]$ underneath and go home. With 4 copies the same job is done by $H_4\otimes H_4$.

What went wrong on the right in Figure~\ref{fig:corners} is particularly amusing. One row, then 2 rows, then 3 rows passed the test, and we even found a fourth. Now even the integral kernel, although of dimension 8 over the rationals, has no vector with all entries odd. We would like to detect such mistakes while the signs are still going in.

\section{Pairs and triples}

For a partially filled square $A$ let $C(A)$ count its completions. At any vacant position we have $C(A)=C(A_+)+C(A_-)$, in the obvious notation. Asking which summands are positive would settle the problem. Let us see what we can do with smaller questions.

\begin{defn}
A line is a row or a column. At level $0$ we allow both signs. At levels $1,2$ we require, respectively, that every pair, or every triple, of parallel lines can be completed orthogonally on its own. We use a fair coin among the allowed signs and stop upon encountering an empty choice. At level $0$ we check orthogonality at the end.
\end{defn}

The neurons here are just tests. There is no training. The first one counts agreements and disagreements.

\begin{lem}
If $s$ products in a row pair are known, with sum $u$, the test is
\[
 |u|\leq N-s,
\]
or equivalently at most $N/2$ occurrences of either product. The same holds for columns.
\end{lem}
\begin{proof}
The unresolved products can independently have either sign for this pair. Their sums go from $-(N-s)$ to $N-s$ in steps of $2$, and $u\equiv N-s\bmod 2$.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,2.15) rectangle (7.65,9.65);
\node[white,inner sep=0pt,font=\small] at (3.9,5.9) {$+$};
\fill[sea] (7.95,2.15) rectangle (15.45,9.65);
\node[white,inner sep=0pt,font=\small] at (11.7,5.9) {$+$};
\fill[sea] (15.75,2.15) rectangle (23.25,9.65);
\node[white,inner sep=0pt,font=\small] at (19.5,5.9) {$+$};
\fill[sea] (23.55,2.15) rectangle (31.05,9.65);
\node[white,inner sep=0pt,font=\small] at (27.3,5.9) {$+$};
\fill[sea] (31.35,2.15) rectangle (38.85,9.65);
\node[white,inner sep=0pt,font=\small] at (35.1,5.9) {$+$};
\fill[sea] (39.15,2.15) rectangle (46.65,9.65);
\node[white,inner sep=0pt,font=\small] at (42.9,5.9) {$+$};
\fill[sea] (46.95,2.15) rectangle (54.45,9.65);
\node[white,inner sep=0pt,font=\small] at (50.7,5.9) {$+$};
\fill[sea] (54.75,2.15) rectangle (62.25,9.65);
\node[white,inner sep=0pt,font=\small] at (58.5,5.9) {$+$};
\fill[sea] (0.15,9.95) rectangle (7.65,17.45);
\node[white,inner sep=0pt,font=\small] at (3.9,13.7) {$+$};
\fill[sea] (7.95,9.95) rectangle (15.45,17.45);
\node[white,inner sep=0pt,font=\small] at (11.7,13.7) {$+$};
\fill[ochre] (15.75,9.95) rectangle (23.25,17.45);
\node[white,inner sep=0pt,font=\small] at (19.5,13.7) {$-$};
\fill[sea] (23.55,9.95) rectangle (31.05,17.45);
\node[white,inner sep=0pt,font=\small] at (27.3,13.7) {$+$};
\fill[ochre] (31.35,9.95) rectangle (38.85,17.45);
\node[white,inner sep=0pt,font=\small] at (35.1,13.7) {$-$};
\fill[mist] (39.15,9.95) rectangle (46.65,17.45);
\fill[mist] (46.95,9.95) rectangle (54.45,17.45);
\fill[mist] (54.75,9.95) rectangle (62.25,17.45);
\draw[sea,thick,->,>=stealth] (66,10)--(78,10);
\fill[sea] (82.15,2.15) rectangle (89.65,9.65);
\node[white,inner sep=0pt,font=\small] at (85.9,5.9) {$+$};
\fill[sea] (89.95,2.15) rectangle (97.45,9.65);
\node[white,inner sep=0pt,font=\small] at (93.7,5.9) {$+$};
\fill[sea] (97.75,2.15) rectangle (105.25,9.65);
\node[white,inner sep=0pt,font=\small] at (101.5,5.9) {$+$};
\fill[sea] (105.55,2.15) rectangle (113.05,9.65);
\node[white,inner sep=0pt,font=\small] at (109.3,5.9) {$+$};
\fill[sea] (113.35,2.15) rectangle (120.85,9.65);
\node[white,inner sep=0pt,font=\small] at (117.1,5.9) {$+$};
\fill[sea] (121.15,2.15) rectangle (128.65,9.65);
\node[white,inner sep=0pt,font=\small] at (124.9,5.9) {$+$};
\fill[sea] (128.95,2.15) rectangle (136.45,9.65);
\node[white,inner sep=0pt,font=\small] at (132.7,5.9) {$+$};
\fill[sea] (136.75,2.15) rectangle (144.25,9.65);
\node[white,inner sep=0pt,font=\small] at (140.5,5.9) {$+$};
\fill[sea] (82.15,9.95) rectangle (89.65,17.45);
\node[white,inner sep=0pt,font=\small] at (85.9,13.7) {$+$};
\fill[sea] (89.95,9.95) rectangle (97.45,17.45);
\node[white,inner sep=0pt,font=\small] at (93.7,13.7) {$+$};
\fill[ochre] (97.75,9.95) rectangle (105.25,17.45);
\node[white,inner sep=0pt,font=\small] at (101.5,13.7) {$-$};
\fill[sea] (105.55,9.95) rectangle (113.05,17.45);
\node[white,inner sep=0pt,font=\small] at (109.3,13.7) {$+$};
\fill[ochre] (113.35,9.95) rectangle (120.85,17.45);
\node[white,inner sep=0pt,font=\small] at (117.1,13.7) {$-$};
\fill[sea] (121.15,9.95) rectangle (128.65,17.45);
\node[white,inner sep=0pt,font=\small] at (124.9,13.7) {$+$};
\fill[ochre] (128.95,9.95) rectangle (136.45,17.45);
\node[white,inner sep=0pt,font=\small] at (132.7,13.7) {$-$};
\fill[ochre] (136.75,9.95) rectangle (144.25,17.45);
\node[white,inner sep=0pt,font=\small] at (140.5,13.7) {$-$};
\node at (31,23) {3 agreements};
\node at (113,23) {4 agreements};
\end{tikzpicture}
\caption{We can still put the last agreement in any of 3 places. If we put it in the first available place, as on the right, the other 2 signs are forced.}
\label{fig:injustice}
\end{figure}

Notice a minor injustice in Figure~\ref{fig:injustice}. The 3 possible endings $+--,-+-,--+$ have probabilities $1/2,1/4,1/4$ if we use just this pair. A fair coin need not give a fair sample. In order to give the endings equal chances we would have to know how many of them start with each sign.

\medskip

We can already answer part of the question about the last entry. If the pair rule gets stuck, this must happen before the very last place.

\begin{prop}
A square with just one vacant place passing all pair tests can be completed.
\end{prop}
\begin{proof}
The $N-1$ complete rows $R_i$ are orthogonal. Their orthogonal complement is spanned by a sign row $w$, since the projection onto it has diagonal $1/N$. Let $x$ be the remaining row padded with a zero. The test and parity give $|\langle x,R_i\rangle|=1$. Parseval gives
\[
 |\langle x,w\rangle|^2=N(N-1)-(N-1)=(N-1)^2 .
\]
Thus $x$ agrees with $w$ or $-w$ wherever it is filled.
\end{proof}

In particular, at order 8 a machine reporting failure after writing the 63rd sign by this rule needs repairing.

\medskip

Consider now 3 rows. Up to changing the sign of a column, the possible columns are
\[
 \begin{pmatrix}1\\1\\1\end{pmatrix},\quad
 \begin{pmatrix}1\\1\\-1\end{pmatrix},\quad
 \begin{pmatrix}1\\-1\\1\end{pmatrix},\quad
 \begin{pmatrix}1\\-1\\-1\end{pmatrix}.
\]
Each partially filled column allows 1, 2 or 4 of these types. Say that a column requires a type if this is its only possibility.

Call them $A,B,C,D$ in this order. A column beginning with $++$ allows $A,B$. A column ending in $+-$ allows $B,C$. Imagine that the 4 types each have $N/4$ seats. Every column has to find a seat, as in Figure~\ref{fig:seats}.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.25,7.25);
\node[white,inner sep=0pt,font=\small] at (3.7,3.7) {$+$};
\fill[sea] (7.55,0.15) rectangle (14.65,7.25);
\node[white,inner sep=0pt,font=\small] at (11.1,3.7) {$+$};
\fill[sea] (14.95,0.15) rectangle (22.05,7.25);
\node[white,inner sep=0pt,font=\small] at (18.5,3.7) {$+$};
\fill[mist] (22.35,0.15) rectangle (29.45,7.25);
\fill[mist] (29.75,0.15) rectangle (36.85,7.25);
\fill[mist] (37.15,0.15) rectangle (44.25,7.25);
\fill[mist] (44.55,0.15) rectangle (51.65,7.25);
\fill[mist] (51.95,0.15) rectangle (59.05,7.25);
\fill[sea] (0.15,7.55) rectangle (7.25,14.65);
\node[white,inner sep=0pt,font=\small] at (3.7,11.1) {$+$};
\fill[sea] (7.55,7.55) rectangle (14.65,14.65);
\node[white,inner sep=0pt,font=\small] at (11.1,11.1) {$+$};
\fill[sea] (14.95,7.55) rectangle (22.05,14.65);
\node[white,inner sep=0pt,font=\small] at (18.5,11.1) {$+$};
\fill[mist] (22.35,7.55) rectangle (29.45,14.65);
\fill[mist] (29.75,7.55) rectangle (36.85,14.65);
\fill[mist] (37.15,7.55) rectangle (44.25,14.65);
\fill[mist] (44.55,7.55) rectangle (51.65,14.65);
\fill[mist] (51.95,7.55) rectangle (59.05,14.65);
\fill[sea] (0.15,14.95) rectangle (7.25,22.05);
\node[white,inner sep=0pt,font=\small] at (3.7,18.5) {$+$};
\fill[sea] (7.55,14.95) rectangle (14.65,22.05);
\node[white,inner sep=0pt,font=\small] at (11.1,18.5) {$+$};
\fill[sea] (14.95,14.95) rectangle (22.05,22.05);
\node[white,inner sep=0pt,font=\small] at (18.5,18.5) {$+$};
\fill[mist] (22.35,14.95) rectangle (29.45,22.05);
\fill[mist] (29.75,14.95) rectangle (36.85,22.05);
\fill[mist] (37.15,14.95) rectangle (44.25,22.05);
\fill[mist] (44.55,14.95) rectangle (51.65,22.05);
\fill[mist] (51.95,14.95) rectangle (59.05,22.05);
\fill[sea] (82.15,0.15) rectangle (89.25,7.25);
\node[white,inner sep=0pt,font=\small] at (85.7,3.7) {$+$};
\fill[sea] (89.55,0.15) rectangle (96.65,7.25);
\node[white,inner sep=0pt,font=\small] at (93.1,3.7) {$+$};
\fill[sea] (96.95,0.15) rectangle (104.05,7.25);
\node[white,inner sep=0pt,font=\small] at (100.5,3.7) {$+$};
\fill[sea] (104.35,0.15) rectangle (111.45,7.25);
\node[white,inner sep=0pt,font=\small] at (107.9,3.7) {$+$};
\fill[sea] (111.75,0.15) rectangle (118.85,7.25);
\node[white,inner sep=0pt,font=\small] at (115.3,3.7) {$+$};
\fill[sea] (119.15,0.15) rectangle (126.25,7.25);
\node[white,inner sep=0pt,font=\small] at (122.7,3.7) {$+$};
\fill[sea] (126.55,0.15) rectangle (133.65,7.25);
\node[white,inner sep=0pt,font=\small] at (130.1,3.7) {$+$};
\fill[sea] (133.95,0.15) rectangle (141.05,7.25);
\node[white,inner sep=0pt,font=\small] at (137.5,3.7) {$+$};
\fill[sea] (82.15,7.55) rectangle (89.25,14.65);
\node[white,inner sep=0pt,font=\small] at (85.7,11.1) {$+$};
\fill[sea] (89.55,7.55) rectangle (96.65,14.65);
\node[white,inner sep=0pt,font=\small] at (93.1,11.1) {$+$};
\fill[sea] (96.95,7.55) rectangle (104.05,14.65);
\node[white,inner sep=0pt,font=\small] at (100.5,11.1) {$+$};
\fill[sea] (104.35,7.55) rectangle (111.45,14.65);
\node[white,inner sep=0pt,font=\small] at (107.9,11.1) {$+$};
\fill[ochre] (111.75,7.55) rectangle (118.85,14.65);
\node[white,inner sep=0pt,font=\small] at (115.3,11.1) {$-$};
\fill[ochre] (119.15,7.55) rectangle (126.25,14.65);
\node[white,inner sep=0pt,font=\small] at (122.7,11.1) {$-$};
\fill[ochre] (126.55,7.55) rectangle (133.65,14.65);
\node[white,inner sep=0pt,font=\small] at (130.1,11.1) {$-$};
\fill[ochre] (133.95,7.55) rectangle (141.05,14.65);
\node[white,inner sep=0pt,font=\small] at (137.5,11.1) {$-$};
\fill[sea] (82.15,14.95) rectangle (89.25,22.05);
\node[white,inner sep=0pt,font=\small] at (85.7,18.5) {$+$};
\fill[sea] (89.55,14.95) rectangle (96.65,22.05);
\node[white,inner sep=0pt,font=\small] at (93.1,18.5) {$+$};
\fill[ochre] (96.95,14.95) rectangle (104.05,22.05);
\node[white,inner sep=0pt,font=\small] at (100.5,18.5) {$-$};
\fill[ochre] (104.35,14.95) rectangle (111.45,22.05);
\node[white,inner sep=0pt,font=\small] at (107.9,18.5) {$-$};
\fill[sea] (111.75,14.95) rectangle (118.85,22.05);
\node[white,inner sep=0pt,font=\small] at (115.3,18.5) {$+$};
\fill[sea] (119.15,14.95) rectangle (126.25,22.05);
\node[white,inner sep=0pt,font=\small] at (122.7,18.5) {$+$};
\fill[ochre] (126.55,14.95) rectangle (133.65,22.05);
\node[white,inner sep=0pt,font=\small] at (130.1,18.5) {$-$};
\fill[ochre] (133.95,14.95) rectangle (141.05,22.05);
\node[white,inner sep=0pt,font=\small] at (137.5,18.5) {$-$};
\fill[sea] (82,23) rectangle (96.4,24.3);
\node[sea] at (89.4,29) {$A$};
\fill[ochre] (96.8,23) rectangle (111.2,24.3);
\node[ochre] at (104.2,29) {$B$};
\fill[fern] (111.6,23) rectangle (126,24.3);
\node[fern] at (119,29) {$C$};
\fill[berry] (126.4,23) rectangle (140.8,24.3);
\node[berry] at (133.8,29) {$D$};
\node[berry] at (11,28) {$A\ A\ A$};
\end{tikzpicture}
\caption{At order 8 there are only 2 seats for $A$. On the right we have seated everybody, after changing the 3rd sign in the last row on the left.}
\label{fig:seats}
\end{figure}

\begin{prop}
Three rows can be completed orthogonally precisely when all their pair tests pass and, for each type $a$,
\[
 \#\{\text{columns requiring }a\}\ \leq\ N/4\ \leq\
 \#\{\text{columns allowing }a\}.
\]
The same criterion applies to $3$ columns after transposing.
\end{prop}
\begin{proof}
Writing down the 3 scalar products and the total count gives the system with coefficient matrix $H_4$ up to permutations. Thus we need $N/4$ copies of each type. By Hall's marriage theorem, with $N/4$ places of each type, the number of columns confined to a set of $j$ types must be at most $jN/4$, and these inequalities suffice. The cases $j=1,3$ give the displayed tests. Any 2 types specify a common value of exactly one pair product. A column is confined to these 2 types precisely when it already specifies this product. This takes care of $j=2$.
\end{proof}

For instance, take 3 rows at order 8 and start them all with $+++$. Every pair passes, but 3 copies of the first type are already too many. Conversely, an order-8 Hadamard corner at order 12 passes every triple test. Any 3 of its rows have 2 columns of each type, and adding one of each gives the required 12. A triple involving blank lines has fewer prescriptions, and the same argument works after transposition. Yet the corner rank test rules out a solution.

To check the seat count directly, denote the multiplicities by $a,b,c,d$. The first 2 rows give $a+b=c+d$, the first and last give $a+c=b+d$, and the other 2 give $a+d=b+c$. Thus $a=b=c=d$. This little calculation explains why such a weak test can be so much better than the pair test.

\medskip

What happens much earlier in a random filling? The discrepancy between local and global tests is already visible there. The zero-neuron rule gives a uniform sign matrix even for an adaptive order. Indeed we can first sample the whole array and uncover the requested entries. Each concealed sign remains fair.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.90,x=1mm,y=-1mm,font=\small]
\Board{5.15}{0.15}{2.5}{2.2}{
  000000000000-0+0,
  0++00000000000+0,
  0000000+000000+0,
  000000-000+00000,
  0-0+-0000--00-0+,
  0000000-00000+0-,
  0-0000+-00000000,
  00-00000--000+00,
  00000000+0++0000,
  00-00+000+00000+,
  -0000-0+00000-00,
  -0000000000000+0,
  0--000-0--00+-00,
  0-00+000000++000,
  +00+000-00-000+-,
  0+00-+00+++000+-}
\node at (25,44) {$1/4$};
\Board{55.15}{0.15}{2.5}{2.2}{
  ++00-0000++0-++0,
  0++0000+0++0+-+0,
  0-+000-++00000+-,
  +-0000-00-+0000+,
  +-0+-0000--+0-0+,
  0+000+0-+0-00+0-,
  0--0+-+-+0++0000,
  +0-000+---00-+0+,
  0-000+-0+0++0-00,
  +0-00+-0-+00000+,
  -+000--+00000-00,
  -000+00+00-0-++0,
  ----00-0--00+-+0,
  +-+0+0000-0++0-+,
  +0-+00+-00-0+0+-,
  0+00-++0+++0-0+-}
\node at (75,44) {$1/2$};
\Board{105.15}{0.15}{2.5}{2.2}{
  ++00-0--0+++-++0,
  +++0000+-++0+-+0,
  +-+0+0-++000+0+-,
  +-0000-00-+0--0+,
  +-0+-000---++-0+,
  0++-0+0-+--+++0-,
  +--0+-+-+0++00+0,
  +0--0++------+-+,
  +-000+--+-++0-+0,
  +0-0-+---++000++,
  -++00--++--+---0,
  ----+00+-0---+++,
  ----00----+0+-++,
  +-+0+-++---++--+,
  +0-+0-+-++-0+++-,
  ++++-++-+++--++-}
\node at (125,44) {$3/4$};
\end{tikzpicture}
\caption{Three stages of the same random filling, illustrated on a small board. The blank squares are grey. We have made no corrections.}
\end{figure}

Let us put a fixed positive fraction of the signs on the board. There are 2 questions. Will the machine ring the alarm? Would a mathematician with the list of all solutions ring the alarm? In large dimensions we can answer both.

\begin{thm}
Fix $0<\alpha<1$ and fill $t=[\alpha N^2]$ uniformly chosen places with independent fair signs. With probability tending to $1$, every triple of parallel lines can be completed, while the square has no completion. For the latter assertion alone it suffices to take $t\gg N^2/\log N$, with the ratio tending to infinity.
\end{thm}
\begin{proof}
For a fixed mask the expected number of completions is $h_N2^{-t}$. We use Blackthorn's bound \cite{black}
\[
 \log\max(1,h_N)=O(N^2/\log N).
\]
This gives the assertion about the square by Markov's inequality. For an elementary version with $\alpha>1/2$, observe that a $d$-dimensional subspace contains at most $2^d$ sign vectors, by projection onto $d$ suitable coordinates. Adding orthogonal rows gives $h_N\leq 2^{N(N+1)/2}$.

For the local assertion first retain each place independently with probability $\alpha$. A given product is prescribed with a given sign with probability $\alpha^2/2$. For a fixed triple and type the probability of requiring it is $\alpha^3/4$. The probability of allowing it is at least
\[
 1/4+3(1-\alpha)^3/4
\]
by considering the original type before erasure and the case of 3 erasures. These numbers are strictly on the safe sides of their respective thresholds. For each test the indicators along the line are independent. The usual binomial tail bound gives failure probability at most $e^{-c_\alpha N}$ for a test, and we have $O(N^3)$ tests. Conditioning on exactly $t$ retained entries costs a factor $O_\alpha(N)$ by Stirling's formula.
\end{proof}

All these tests are preserved by erasing entries. Thus under a uniform visiting order we can give all 3 rules the same proposed signs. With high probability they still agree at any fixed density less than 1. In particular, they can make almost all their decisions after the last solution has disappeared.

At $\alpha=9/10$ the typical fraction of places already exhibiting a given product is only $0.405$. Our machine is still waiting for $0.5$.

\section{Visiting orders}

There is an advantage to studying the process backwards. Take a solution $H$ and ask how many times we would have needed luck to construct it.

\begin{prop}
For a fixed order $\sigma$ let $f_l(H,\sigma)$ count the forced entries on the path to $H$ at level $l$. The success probability is
\[
 p_l(\sigma)=2^{-N^2}\sum_{H\in B_N(N,2)}2^{f_l(H,\sigma)}.
\]
In particular strengthening the test from level $0$ to $1$ to $2$ can only increase success for a given order.
\end{prop}
\begin{proof}
The correct sign always passes. Each unforced position costs a factor $1/2$, and the paths ending in different matrices are disjoint. A forced correct sign stays forced under a stronger necessary test.
\end{proof}

We may also stop at time $t$ and sum over the distinct prefixes having a completion, replacing $N^2$ by $t$. This distinction between prefixes and full matrices will be useful below.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[scale=.88,x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.85,7.85);
\node[white,inner sep=0pt,font=\small] at (4,4) {$+$};
\fill[sea] (8.15,0.15) rectangle (15.85,7.85);
\node[white,inner sep=0pt,font=\small] at (12,4) {$+$};
\fill[sea] (16.15,0.15) rectangle (23.85,7.85);
\node[white,inner sep=0pt,font=\small] at (20,4) {$+$};
\fill[sea] (24.15,0.15) rectangle (31.85,7.85);
\node[white,inner sep=0pt,font=\small] at (28,4) {$+$};
\fill[sea] (0.15,8.15) rectangle (7.85,15.85);
\node[white,inner sep=0pt,font=\small] at (4,12) {$+$};
\fill[ochre] (8.15,8.15) rectangle (15.85,15.85);
\node[white,inner sep=0pt,font=\small] at (12,12) {$-$};
\fill[sea] (16.15,8.15) rectangle (23.85,15.85);
\node[white,inner sep=0pt,font=\small] at (20,12) {$+$};
\fill[ochre] (24.15,8.15) rectangle (31.85,15.85);
\node[white,inner sep=0pt,font=\small] at (28,12) {$-$};
\fill[sea] (0.15,16.15) rectangle (7.85,23.85);
\node[white,inner sep=0pt,font=\small] at (4,20) {$+$};
\fill[sea] (8.15,16.15) rectangle (15.85,23.85);
\node[white,inner sep=0pt,font=\small] at (12,20) {$+$};
\fill[ochre] (16.15,16.15) rectangle (23.85,23.85);
\node[white,inner sep=0pt,font=\small] at (20,20) {$-$};
\fill[ochre] (24.15,16.15) rectangle (31.85,23.85);
\node[white,inner sep=0pt,font=\small] at (28,20) {$-$};
\fill[sea] (0.15,24.15) rectangle (7.85,31.85);
\node[white,inner sep=0pt,font=\small] at (4,28) {$+$};
\fill[ochre] (8.15,24.15) rectangle (15.85,31.85);
\node[white,inner sep=0pt,font=\small] at (12,28) {$-$};
\fill[ochre] (16.15,24.15) rectangle (23.85,31.85);
\node[white,inner sep=0pt,font=\small] at (20,28) {$-$};
\fill[sea] (24.15,24.15) rectangle (31.85,31.85);
\node[white,inner sep=0pt,font=\small] at (28,28) {$+$};
\draw[sea,thick,->,>=stealth] (39,16)--(56,16);
\fill[mist] (63.15,0.15) rectangle (70.85,7.85);
\fill[mist] (71.15,0.15) rectangle (78.85,7.85);
\fill[mist] (79.15,0.15) rectangle (86.85,7.85);
\fill[mist] (87.15,0.15) rectangle (94.85,7.85);
\fill[mist] (63.15,8.15) rectangle (70.85,15.85);
\fill[mist] (71.15,8.15) rectangle (78.85,15.85);
\fill[mist] (79.15,8.15) rectangle (86.85,15.85);
\fill[sea] (87.15,8.15) rectangle (94.85,15.85);
\fill[mist] (63.15,16.15) rectangle (70.85,23.85);
\fill[mist] (71.15,16.15) rectangle (78.85,23.85);
\fill[berry] (79.15,16.15) rectangle (86.85,23.85);
\fill[berry] (87.15,16.15) rectangle (94.85,23.85);
\fill[mist] (63.15,24.15) rectangle (70.85,31.85);
\fill[ochre] (71.15,24.15) rectangle (78.85,31.85);
\fill[berry] (79.15,24.15) rectangle (86.85,31.85);
\fill[berry] (87.15,24.15) rectangle (94.85,31.85);
\fill[mist] (108,1) rectangle (114,7);
\node[right] at (117,4) {coin};
\fill[sea] (108,9) rectangle (114,15);
\node[right] at (117,12) {row};
\fill[ochre] (108,17) rectangle (114,23);
\node[right] at (117,20) {column};
\fill[berry] (108,25) rectangle (114,31);
\node[right] at (117,28) {both};
\end{tikzpicture}
\caption{The board on the left and its instructions for a row sweep with pairs. The grey cells require coins. We can make as many trials as we wish without tossing a coin at the other cells.}
\label{fig:coins}
\end{figure}

For example, the board in Figure~\ref{fig:coins} costs 9 coins. Its chance of appearing is $2^{-9}$, compared with $2^{-16}$ for a machine with no neurons. Each of the 7 colored cells has doubled our chances. Could a machine which chooses its next cell after looking at the board dispense with almost all the coins?

\begin{thm}
Suppose the next position is chosen by any rule depending on the past, possibly with auxiliary randomness independent of future coins. At levels $1$ and $2$ the respective success probabilities are at most
\[
 h_N2^{-N^2/4},\qquad h_N2^{-N^2/16}
\]
for every order $N$ divisible by $4$.
\end{thm}
\begin{proof}
Put $r=N/2$ or $N/4$, respectively. A cell with fewer than $r$ earlier entries in both its row and its column is free on every solution path. For pairs this follows by counting products. For triples consider the affected row together with 2 others. At most $N/4$ columns can require any particular type after the choice. At most $N/2$ columns can exclude this type by the product of the other 2 rows, and at most $N/4$ further columns can exclude it using the affected row. This proves the claim, also for columns.

Mark a line on receiving its $r$-th entry. Stop marking as soon as $r$ rows or $r$ columns have been marked, breaking ties in either order. Charge each newly marked line for its first $r$ entries, omitting intersections with previously marked lines of the opposite kind. Every charged entry was free when written, and none is charged twice. If the totals are $r$ and $s$ the charge is at least $r(r+s)-rs=r^2$.

Fix the auxiliary randomness. For each final matrix the successive positions are determined along its path, so the preceding product argument gives probability at most $2^{-r^2}$. Summing and averaging proves the assertion.
\end{proof}

Together with \cite{black} this rules out a cure by clever scheduling alone.

\medskip

Here is a small puzzle. Pause the machines in Figure~\ref{fig:pause} when they reach the red square. All 3 have visited its left and upper neighbors, but the first machine knows more about the first row than the second. Can it make better use of this information?

Suppose for instance that rows 1 and 4 agree in the first 4 columns. All 3 machines can see this. They can also see the sign in row 1 above the red square. Thus all 3 will put the opposite sign in the red square, whatever they may know about the end of row 1.

\begin{figure}[!ht]
\centering
\scalebox{1.1}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{4.65}{0.15}{5.125}{4.825}{
  BBBB+BBB,
  BBBB+BBB,
  BBBB+BBB,
  ++++R000,
  00000000,
  00000000,
  00000000,
  00000000}
\node at (25,45) {Rows};
\Board{54.65}{0.15}{5.125}{4.825}{
  BBBB+000,
  BBBB+000,
  BBBB+000,
  ++++R000,
  00000000,
  00000000,
  00000000,
  00000000}
\node at (75,45) {Squares};
\Board{104.65}{0.15}{5.125}{4.825}{
  BBBB+BB0,
  BBBB+B00,
  BBBB+000,
  ++++R000,
  BBBB0000,
  BBB00000,
  BB000000,
  B0000000}
\node at (125,45) {Triangles};
\end{tikzpicture}%
}
\caption{We are about to write entry $(4,5)$. Dark blue marks the earlier entries of its row and column. The other information varies. We have reversed the rows for the triangle.}
\label{fig:pause}
\end{figure}

\begin{thm}
For a fixed Hadamard matrix $H$, the set of forced cells is the same for all orders increasing along rows and columns, at either level $1$ or level $2$.
\end{thm}
\begin{proof}
At $(i,j)$, to test a pair involving row $i$ we need only rows above it. For such a row all entries through column $j$ are available, and these are all that matter. For triples with both partners above $i$ we must also take account of later columns where these partners may already be filled.

To see precisely what is needed, suppose first that both partners are above $i$. Use their full entries from $H$. These split the columns into 2 classes of size $N/2$ according to their product. Within each class the products of row $i$ with the first partner have to split equally. Thus the wrong sign is impossible if the corresponding type has already occurred $N/4$ times before $j$. This obstruction uses only the known prefix. Otherwise some later column of the same class has the opposite product to the true one at $j$. Changing the sign of row $i$ at these 2 columns preserves orthogonality of the triple. This proves independence of the unrevealed part of the partners.

If both partners are below $i$, neither is known in column $j$. Change all 3 signs in that column of $H$. If just one partner is above $i$, a failure of that pair suffices. Suppose the wrong sign passes this pair. To change the chosen sign while retaining orthogonality of this pair we can exchange the products at $j$ and at a later column with opposite product. In both columns the lower partner is blank. Normalize the 3 entries in each column by the entry of the upper partner, interchange the 2 normalized triples and undo the normalization. This gives the desired completion. The identical argument for columns proves the result.
\end{proof}

A diagonal sweep from the lower left becomes increasing upon reversing the rows. A square sweep works too, by ordering the cells according to $\max(i,j)$ and using row order for ties. A snake, which reverses every other row, does something different.

Notice what this says, and how little we needed to assume about a failed search. Along an actual solution we can couple all the increasing orders by writing a proposed coin at each site in advance. If one machine produces that solution, so do all the others. If all fail, the 3 machines can be left with very different amounts of work on their hands.

\medskip

We now put the cells in a bag and take them out in random order. For this part of the discussion we use the pair test. We start with the answer, and spend a little time understanding the rather peculiar constants in it.

\begin{thm}
Let $p_R$ be the success probability of the pair rule with a uniform order, $p_L$ that with a row sweep, and $p_0=h_N2^{-N^2}$. We have
\[
 p_R\leq p_0(4/3)^{N^2/2}\,2^{O(N\log N)} .
\]
When $N=4s$ and a Hadamard matrix of order $s$ exists, we also have
\[
 p_R\geq 2^{-N^2}\left(\frac43\sqrt{\frac23}\right)^{N^2/4},
 \qquad p_L\geq 2^{-9N^2/16}
\]
for the same rule.
\end{thm}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (9.85,9.85);
\node[white,inner sep=0pt,font=\small] at (5,5) {$+$};
\fill[sea] (10.15,0.15) rectangle (19.85,9.85);
\node[white,inner sep=0pt,font=\small] at (15,5) {$+$};
\fill[sea] (20.15,0.15) rectangle (29.85,9.85);
\node[white,inner sep=0pt,font=\small] at (25,5) {$+$};
\fill[sea] (30.15,0.15) rectangle (39.85,9.85);
\node[white,inner sep=0pt,font=\small] at (35,5) {$+$};
\fill[sea] (40.15,0.15) rectangle (49.85,9.85);
\node[white,inner sep=0pt,font=\small] at (45,5) {$+$};
\fill[sea] (50.15,0.15) rectangle (59.85,9.85);
\node[white,inner sep=0pt,font=\small] at (55,5) {$+$};
\fill[sea] (60.15,0.15) rectangle (69.85,9.85);
\node[white,inner sep=0pt,font=\small] at (65,5) {$+$};
\fill[sea] (70.15,0.15) rectangle (79.85,9.85);
\node[white,inner sep=0pt,font=\small] at (75,5) {$+$};
\fill[sea] (0.15,10.15) rectangle (9.85,19.85);
\node[white,inner sep=0pt,font=\small] at (5,15) {$+$};
\fill[ochre] (10.15,10.15) rectangle (19.85,19.85);
\node[white,inner sep=0pt,font=\small] at (15,15) {$-$};
\fill[ochre] (20.15,10.15) rectangle (29.85,19.85);
\node[white,inner sep=0pt,font=\small] at (25,15) {$-$};
\fill[ochre] (30.15,10.15) rectangle (39.85,19.85);
\node[white,inner sep=0pt,font=\small] at (35,15) {$-$};
\fill[ochre] (40.15,10.15) rectangle (49.85,19.85);
\node[white,inner sep=0pt,font=\small] at (45,15) {$-$};
\fill[sea] (50.15,10.15) rectangle (59.85,19.85);
\node[white,inner sep=0pt,font=\small] at (55,15) {$+$};
\fill[sea] (60.15,10.15) rectangle (69.85,19.85);
\node[white,inner sep=0pt,font=\small] at (65,15) {$+$};
\fill[sea] (70.15,10.15) rectangle (79.85,19.85);
\node[white,inner sep=0pt,font=\small] at (75,15) {$+$};
\draw[berry,line width=1.2pt] (50,0) rectangle (80,20);
\node at (65,26) {$D=3$};
\node at (112,6) {$+\ -\ -\ -\ -\ \color{berry}{+\ +\ +}$};
\node at (112,16) {products};
\end{tikzpicture}
\caption{Two rows of a target matrix, in the order of the visits to the first row. All 4 disagreements are used up before the red rectangle. Only in this final run can the second row help us.}
\end{figure}

\begin{proof}
Fix $H$ and give the cells independent uniform priorities in $[0,1]$, smaller first. For row $i$ let $D_i$ be the longest terminal segment in its own visiting order on which its products with some other row are constant. If a pair forces a sign, all $N/2$ occurrences of the opposite product are already present. The cell and all following cells of its row therefore belong to such a segment. Counting column forces in the same way gives
\[
 f_1\leq \sum_i D_i+\sum_j D'_j .
\]
The $D_i$ are independent from row to row, as are the $D'_j$ from column to column. We use Cauchy--Schwarz between the 2 families.

Put $r=N/2$. For a specified partner and product the probability that the last $l$ places belong to the prescribed half is $\binom{N-l}{r}/\binom Nr$. Thus
\[
 E(4^{D_i})\leq \frac{2(N-1)}{\binom Nr}\sum_{l=0}^r 4^l\binom{N-l}{r}
 \leq \frac{2(N-1)4^{N-r}}{\binom Nr}(1-1/4)^{-r-1}.
\]
Indeed the last sum after reversal is bounded using $\sum_{u\geq 0}\binom{r+u}r4^{-u}=(1-1/4)^{-r-1}$. Since $\binom Nr\geq 2^N/(N+1)$, the bound is $O(N^2)(4/3)^r$. It applies to columns as well. This gives the asserted upper estimate for $E(2^{f_1})$ and hence for $p_R/p_0$ when $p_0>0$.

The use of 4 instead of 2 in this moment calculation is precisely the cost of Cauchy--Schwarz. Indeed $2^{\sum D_i}$ and $2^{\sum D'_j}$ are functions of the same priorities.

For both lower bounds choose a Hadamard matrix $K$ of order $s$ and use the solution
\[
 H_{(a,b,u),(c,d,v)}=(-1)^{ad+bc}K_{uv},\qquad a,b,c,d\in\{0,1\}.
\]
Use lexicographic order on the indices. Pair the rows by toggling $b$ and the columns by toggling $d$. Paired rows agree on the left half and disagree on the right. Paired columns agree on the top half and disagree on the bottom.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (10.85,10.85);
\node[white,inner sep=0pt,font=\small] at (5.5,5.5) {$+$};
\fill[sea] (11.15,0.15) rectangle (21.85,10.85);
\node[white,inner sep=0pt,font=\small] at (16.5,5.5) {$+$};
\fill[sea] (22.15,0.15) rectangle (32.85,10.85);
\node[white,inner sep=0pt,font=\small] at (27.5,5.5) {$+$};
\fill[sea] (33.15,0.15) rectangle (43.85,10.85);
\node[white,inner sep=0pt,font=\small] at (38.5,5.5) {$+$};
\fill[sea] (0.15,11.15) rectangle (10.85,21.85);
\node[white,inner sep=0pt,font=\small] at (5.5,16.5) {$+$};
\fill[sea] (11.15,11.15) rectangle (21.85,21.85);
\node[white,inner sep=0pt,font=\small] at (16.5,16.5) {$+$};
\fill[ochre] (22.15,11.15) rectangle (32.85,21.85);
\node[white,inner sep=0pt,font=\small] at (27.5,16.5) {$-$};
\fill[ochre] (33.15,11.15) rectangle (43.85,21.85);
\node[white,inner sep=0pt,font=\small] at (38.5,16.5) {$-$};
\fill[sea] (0.15,22.15) rectangle (10.85,32.85);
\node[white,inner sep=0pt,font=\small] at (5.5,27.5) {$+$};
\fill[ochre] (11.15,22.15) rectangle (21.85,32.85);
\node[white,inner sep=0pt,font=\small] at (16.5,27.5) {$-$};
\fill[sea] (22.15,22.15) rectangle (32.85,32.85);
\node[white,inner sep=0pt,font=\small] at (27.5,27.5) {$+$};
\fill[ochre] (33.15,22.15) rectangle (43.85,32.85);
\node[white,inner sep=0pt,font=\small] at (38.5,27.5) {$-$};
\fill[sea] (0.15,33.15) rectangle (10.85,43.85);
\node[white,inner sep=0pt,font=\small] at (5.5,38.5) {$+$};
\fill[ochre] (11.15,33.15) rectangle (21.85,43.85);
\node[white,inner sep=0pt,font=\small] at (16.5,38.5) {$-$};
\fill[ochre] (22.15,33.15) rectangle (32.85,43.85);
\node[white,inner sep=0pt,font=\small] at (27.5,38.5) {$-$};
\fill[sea] (33.15,33.15) rectangle (43.85,43.85);
\node[white,inner sep=0pt,font=\small] at (38.5,38.5) {$+$};
\Board{78.15}{0.15}{11}{10.7}{
  0000,
  00++,
  0-0-,
  0-+R}
\draw[white,very thick] (22,0)--(22,44);
\draw[white,very thick] (0,22)--(44,22);
\draw[white,very thick] (100,0)--(100,44);
\draw[white,very thick] (78,22)--(122,22);
\draw[sea,thick,->,>=stealth] (50,22)--(72,22);
\end{tikzpicture}
\caption{The $4\times4$ pattern. Replace each sign by a signed copy of $K$. On the right each grey block costs at most $s^2$ coins. The other blocks are taken care of by row pairs in blue, column pairs in orange, or both.}
\label{fig:blocks}
\end{figure}

For a row sweep divide the array into 4 equal squares as in Figure~\ref{fig:blocks}. We need at most $r^2$ fair choices in the upper left. In the upper right the second member of each row pair is forced at each position. In the lower left the same holds for column pairs. In the lower right, on each $2\times 2$ rectangle of partners, only the first entry can be free. Indeed when the second member in a pair is reached the whole agreeing half is known for both lines. The total is at most
\[
 r^2+2\cdot r^2/2+r^2/4=9N^2/16 .
\]

For random order require all priorities in the upper left to be at most $x$. This costs $x^{r^2}$. In the upper right, for each vertical pair of partners, the later entry is forced whenever its priority exceeds $x$. The same holds for the horizontal pairs in the lower left. We have $r^2$ disjoint pairs, with independent events of probability $1-x^2$. Counting only these forces gives
\[
 E(2^{f_1})\geq x^{r^2}(2-x^2)^{r^2}.
\]
Use $x=\sqrt{2/3}$ and keep this one solution in the probability formula.
\end{proof}

In base 2 the upper exponent for $p_R$ from Blackthorn's theorem is $-1+\frac12\log_2(4/3)+o(1)$ in units of $N^2$, which is less than $-9/16$. The factor $\frac43\sqrt{2/3}$ is strictly larger than 1. This gives both exponential separations. For any fixed $H$, the union bound gives $P(\max_i D_i\geq l)\leq 2N^2 2^{-l}$, and similarly for columns. Typically there are only $O(N\log N)$ forces on this path. The exponential gain in its average weight can therefore come from rare orders.

In other words, to understand the average we must look at some rather improbable deals from our bag.

\medskip

At powers of 2 the directed sweep admits a further improvement. We can use all the binary digits in place of the first 2.

\begin{figure}[!ht]
\centering
\scalebox{1.1}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{3.65}{0.15}{10.75}{10.45}{
  0000,
  00++,
  0-0R,
  0-RR}
\node at (25,47) {9 coins};
\Board{53.65}{0.15}{5.375}{5.075}{
  00000000,
  0000++++,
  000000++,
  0000++++,
  0-0-0-0R,
  0-0-+R+R,
  0---0-RR,
  0---RRRR}
\node at (75,47) {31 coins};
\Board{103.65}{0.15}{2.6875}{2.3875}{
  0000000000000000,
  00000000++++++++,
  000000000000++++,
  00000000++++++++,
  00000000000000++,
  00000000++++++++,
  000000000000++++,
  00000000++++++++,
  0-0-0-0-0-0-0-0R,
  0-0-0-0-+R+R+R+R,
  0-0-0-0-0-0-+R+R,
  0-0-0-0-+R+R+R+R,
  0---0---0---0-RR,
  0---0---+RRR+RRR,
  0-------0---RRRR,
  0-------RRRRRRRR}
\node at (125,47) {117 coins};
\end{tikzpicture}%
}
\caption{Free choices on 3 bit-reversed Walsh matrices. The upper left quarter is grey. As in Figure~\ref{fig:coins}, blue and orange indicate the row and column tests, and red means that either test will do. The pattern that keeps reappearing to its right and below it is made by the successive binary digits.}
\label{fig:bits}
\end{figure}

\begin{prop}
Let $N=2^k$. For a row sweep at level $1$ the number of free choices on the bit-reversed Walsh matrix is
\[
 \frac{4N^2+6k+5}{9},
\]
so the negative of this number is a lower bound for $\log_2 p_L$.
\end{prop}
\begin{proof}
Write the indices from $0$ to $N-1$ in binary, most significant bit first, and take $H_{ij}=(-1)^{\sum_{l=1}^k i_{k+1-l}j_l}$. Let $a,b$ count the initial ones of $i,j$ respectively, with $k$ for $N-1$.

There is a row force at $(i,j)$ precisely when some earlier row has constant product with row $i$ on the entire suffix from $j$ onwards. Indeed this means that the other product has already occurred $N/2$ times.

If $i$ has a one among its last $b$ digits, toggle that digit to zero. This gives such an earlier row. Conversely the suffix contains the whole final block of length $2^{k-b-1}$ when $b<k$, and also the first index $j$ with its next digit zero. A character constant on this suffix must therefore involve only the first $b$ digits. Hence the earlier row must agree with $i$ outside the last $b$ digits. This also holds trivially for $b=k$. The column calculation is symmetric.

A free position thus requires $b$ terminal zeros in $i$ and $a$ in $j$. For $a+b=d<k$ there are $4^{k-d-1}$ choices per pair $(a,b)$, for $d=k$ there is one, and for $d>k$ there are none. Summing $\sum_{d=0}^{k-1}(d+1)4^{k-d-1}+k+1$ proves the formula.
\end{proof}

For example with $k=3$, $i=4$ and $j=6$, we have $i=100$ and $j=110$ in binary. The numbers of initial ones are $a=1,b=2$. We need 2 zeros at the end of $i$ and one at the end of $j$, so we toss a coin. Move one step to the right. Now $b=3$ and the earlier row $000$ will do the job for us.

\medskip

How far can we push this calculation by choosing a better target matrix? A binary tree gives an obstruction which applies to every target.

\begin{thm}
For any Hadamard matrix of order $N$ the pair rule in a row sweep needs at least $5N^2/12$ free choices. In particular along powers of $2$ we have
\[
 \frac5{12}-o(1)\leq -\frac{\log_2 p_L}{N^2}\leq \frac49+o(1)
\]
as $N$ tends to infinity.
\end{thm}
\begin{proof}
Put $r=N/2$. In the top $r$ rows no column pair can yet force a choice. On restricting these rows to the last $l$ columns, identify rows which coincide up to sign. In column $N-l+1$ precisely the first row in each class is free, by the suffix criterion in the preceding proof.

Read the columns from the right. At $l=1$ there is one class, which splits into at most 2 classes at each step. The final classes are singletons. Suppressing steps without a split gives a binary tree with $r$ leaves. For an internal vertex $v$ let $h_v$ be its number of leaves and $l_v$ the last suffix length before it splits. Its $h_v$ rows agree up to sign on $l_v$ columns. This rectangle has squared operator norm $h_v l_v$, hence $l_v\leq N/h_v$.

The total number of forces in the top half is $\sum_v l_v$. Indeed at length $l$ the number of rows minus the number of classes counts the internal vertices still to split. For a binary tree with $r$ leaves we have
\[
 \sum_v\frac1{h_v}\leq\frac13\left(r-\frac1r\right).
\]
This follows by induction from $4/(a+b)\leq 1/a+1/b$ for the 2 subtree sizes $a,b$. Thus the top half has at least $rN-Nr/3=N^2/3$ free cells. The same holds for the left half, by the column calculation. Subtracting the overlap of size $N^2/4$ proves the first assertion. Sum the path probabilities and apply \cite{black} for the second.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[sea!65,thick] (70,0)--(35,13);
\draw[sea!65,thick] (70,0)--(105,13);
\draw[sea!65,thick] (35,13)--(17.5,26);
\draw[sea!65,thick] (35,13)--(52.5,26);
\draw[sea!65,thick] (105,13)--(87.5,26);
\draw[sea!65,thick] (105,13)--(122.5,26);
\draw[sea!65,thick] (17.5,26)--(8.75,39);
\draw[sea!65,thick] (17.5,26)--(26.25,39);
\draw[sea!65,thick] (52.5,26)--(43.75,39);
\draw[sea!65,thick] (52.5,26)--(61.25,39);
\draw[sea!65,thick] (87.5,26)--(78.75,39);
\draw[sea!65,thick] (87.5,26)--(96.25,39);
\draw[sea!65,thick] (122.5,26)--(113.75,39);
\draw[sea!65,thick] (122.5,26)--(131.25,39);
\fill[sea] (70,0) circle[radius=4.1mm];
\node[white] at (70,0) {$8$};
\fill[sea] (35,13) circle[radius=4.1mm];
\node[white] at (35,13) {$4$};
\fill[sea] (105,13) circle[radius=4.1mm];
\node[white] at (105,13) {$4$};
\fill[sea] (17.5,26) circle[radius=4.1mm];
\node[white] at (17.5,26) {$2$};
\fill[sea] (52.5,26) circle[radius=4.1mm];
\node[white] at (52.5,26) {$2$};
\fill[sea] (87.5,26) circle[radius=4.1mm];
\node[white] at (87.5,26) {$2$};
\fill[sea] (122.5,26) circle[radius=4.1mm];
\node[white] at (122.5,26) {$2$};
\fill[ochre] (8.75,39) circle[radius=4.1mm];
\node[white] at (8.75,39) {$1$};
\fill[ochre] (26.25,39) circle[radius=4.1mm];
\node[white] at (26.25,39) {$1$};
\fill[ochre] (43.75,39) circle[radius=4.1mm];
\node[white] at (43.75,39) {$1$};
\fill[ochre] (61.25,39) circle[radius=4.1mm];
\node[white] at (61.25,39) {$1$};
\fill[ochre] (78.75,39) circle[radius=4.1mm];
\node[white] at (78.75,39) {$1$};
\fill[ochre] (96.25,39) circle[radius=4.1mm];
\node[white] at (96.25,39) {$1$};
\fill[ochre] (113.75,39) circle[radius=4.1mm];
\node[white] at (113.75,39) {$1$};
\fill[ochre] (131.25,39) circle[radius=4.1mm];
\node[white] at (131.25,39) {$1$};
\end{tikzpicture}
\caption{An example with 8 rows. The number in each disc is the number of rows still together. The 7 blue discs contribute at most $N(1/8+2/4+4/2)$ forces. This is just the tree estimate with equality.}
\end{figure}

\medskip

We have left the lower right quarter entirely to its own devices. Counting a few of its grey cells brings us considerably closer to the answer.

\begin{thm}
The number of free choices in any row sweep with pairs is at least
\[
 \left(\frac16+\frac{\pi^2}{36}-o(1)\right)N^2
\]
as $N$ tends to infinity.
\end{thm}
\begin{proof}
Suppose $h$ rows agree up to sign on $l$ columns. If $h$ is odd and bigger than 1, make them agree and add them. On the other columns the sum is odd, so
\[
 hN\geq h^2 l+N-l,\qquad l\leq N/(h+1).
\]
Together with $hl\leq N$ this bounds the class size by $q_l=\max(1,2[N/(2l)])$.

Let $v_j$ be the length of the longest suffix on which column $j$ agrees up to sign with an earlier column, or 0 if there is none. The tree argument for the first $t$ columns gives $\sum_{j\leq t}v_j\leq Nt/3$. In column $j$ the bottom $v_j$ cells are forced by columns. In the remaining $N-v_j$ cells the first row of each class on the last $l=N-j+1$ columns is free. We get at least $(N-v_j)/q_l$ such cells.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[mist] (0,0) rectangle (9,32);
\fill[ochre] (0,32) rectangle (9,32);
\node at (4.5,37) {$1$};
\fill[mist] (9,0) rectangle (18,32);
\fill[ochre] (9,16) rectangle (18,32);
\node at (13.5,37) {$1$};
\fill[mist] (18,0) rectangle (27,32);
\fill[ochre] (18,24) rectangle (27,32);
\node at (22.5,37) {$1$};
\fill[mist] (27,0) rectangle (36,32);
\fill[ochre] (27,16) rectangle (36,32);
\node at (31.5,37) {$1$};
\fill[mist] (36,0) rectangle (45,32);
\fill[ochre] (36,28) rectangle (45,32);
\node at (40.5,37) {$1$};
\fill[mist] (45,0) rectangle (54,32);
\fill[ochre] (45,16) rectangle (54,32);
\node at (49.5,37) {$1$};
\fill[mist] (54,0) rectangle (63,32);
\fill[ochre] (54,24) rectangle (63,32);
\node at (58.5,37) {$1$};
\fill[mist] (63,0) rectangle (72,32);
\fill[ochre] (63,16) rectangle (72,32);
\node at (67.5,37) {$1$};
\fill[mist] (72,0) rectangle (81,32);
\fill[ochre] (72,30) rectangle (81,32);
\node at (76.5,37) {$2$};
\fill[mist] (81,0) rectangle (90,32);
\fill[ochre] (81,16) rectangle (90,32);
\node at (85.5,37) {$2$};
\fill[mist] (90,0) rectangle (99,32);
\fill[ochre] (90,24) rectangle (99,32);
\node at (94.5,37) {$2$};
\fill[mist] (99,0) rectangle (108,32);
\fill[ochre] (99,16) rectangle (108,32);
\node at (103.5,37) {$2$};
\fill[mist] (108,0) rectangle (117,32);
\fill[ochre] (108,28) rectangle (117,32);
\node at (112.5,37) {$4$};
\fill[mist] (117,0) rectangle (126,32);
\fill[ochre] (117,16) rectangle (126,32);
\node at (121.5,37) {$4$};
\fill[mist] (126,0) rectangle (135,32);
\fill[ochre] (126,24) rectangle (135,32);
\node at (130.5,37) {$8$};
\fill[mist] (135,0) rectangle (144,32);
\fill[ochre] (135,16) rectangle (144,32);
\node at (139.5,37) {$16$};
\end{tikzpicture}
\caption{At $N=16$ the orange strips are the column forces for the bit-reversed example. Below each column we have written the cap $q_l$ on a row class.}
\label{fig:caps}
\end{figure}

As illustrated in Figure~\ref{fig:caps}, the weights $1/q_{N-j+1}$ decrease with $j$. By summation by parts the weighted sum of the $v_j$ is at most that for the constant sequence $N/3$. Our lower bound divided by $N^2$ therefore has limit
\[
 \lim_{N\to\infty}\frac{2}{3N}\sum_{l=1}^N\frac1{q_l}
 =\frac23\left(\frac12+\frac14\sum_{m\geq1}\frac1{m^2(m+1)}\right)
 =\frac16+\frac{\pi^2}{36}.
\]
Indeed $[N/(2l)]=m$ on an interval of relative length tending to $1/(2m(m+1))$, and the tail is uniformly small.
\end{proof}
This gives $0.44082\ldots$ against $0.44444\ldots$ for the bit-reversed example.

\medskip

At the first few orders the coin counts in Figure~\ref{fig:bits} give the exact answer. We include the calculation, since it is a way of proving optimality without classifying any matrices.

\begin{prop}
For a row sweep with pairs the least number of coins on a successful path is $9,31,117$ at $N=4,8,16$, respectively.
\end{prop}
\begin{proof}
At these orders the numbers $q_l$ are all powers of 2. Rounding up our column estimate gives the lower bound
\[
 B-\sum_j[v_j/q_{N-j+1}],\qquad B=\sum_l N/q_l.
\]
Put $F_q(v)=[v/q]-[v/(2q)]$ for $q=1,2,4,\ldots,N/2$. This is an increasing function in the weak sense. By telescoping, $F_q(v_j)$ contributes once for each $j$ with $q_{N-j+1}\leq q$, that is, for $j\leq N-N/(2q)$.

Use the column tree on this prefix. Circle the earliest column in each of the 2 children of a split. The earlier of the circled columns represents the parent. The later one, say $j$, meets an earlier column in the other child, but none in its own. Thus $v_j$ is exactly the last common suffix length at this split. This accounts once for every column except the very first, which has $v_1=0$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0,0) rectangle (48,5);
\node at (-6,2.5) {$1$};
\node[right] at (52,2.5) {8 columns};
\fill[fern] (0,8) rectangle (72,13);
\node at (-6,10.5) {$2$};
\node[right] at (76,10.5) {12 columns};
\fill[ochre] (0,16) rectangle (84,21);
\node at (-6,18.5) {$4$};
\node[right] at (88,18.5) {14 columns};
\fill[berry] (0,24) rectangle (90,29);
\node at (-6,26.5) {$8$};
\node[right] at (94,26.5) {15 columns};
\end{tikzpicture}
\caption{The 4 prefixes for order 16. The last column needs no correction, since $[v_{16}/16]=0$.}
\end{figure}

As a check, take $q=1$ at order 8. For the first 4 columns a balanced tree has one split with cap 2 and 2 splits with cap 4, contributing at most $1+2+2=5$. The other tree shape gives at most $1+1+2=4$.

For $h$ leaves a split has common length at most $L_h=[N/(h+(h\bmod2))]$. Thus the sum of $F_q$ over the tree is bounded by the numbers
\[
 D_q(1)=0,\qquad D_q(h)=F_q(L_h)+\max_{1\leq a<h}\big(D_q(a)+D_q(h-a)\big)
\]
for $h\geq2$. With $h=N-N/(2q)$ this gives, in increasing order of $q$,
\[
 11-1-1=9,\quad 43-5-4-3=31,\quad 171-21-16-10-7=117.
\]
The bit-reversed examples attain all 3 bounds.
\end{proof}
At order 32 the cap for $l=5$ is 6. This is where the convenient telescoping by powers of 2 breaks down.

\medskip

Does the rate of decay itself settle down? The game is that we are allowed to double the size of the board as often as we please. The useful observation is that we can also double a piece of good luck.

\begin{thm}
Along $N=2^k$ the limit $\lambda_L=\lim -N^{-2}\log_2 p_L$ exists and satisfies
\[
 \frac16+\frac{\pi^2}{36}\leq\lambda_L\leq\frac49 .
\]
Existence also holds for a row sweep with triples, and for the best visiting strategy, fixed or adaptive, with either test.
\end{thm}
\begin{proof}
Let $m_n$ be the smallest number of coins on a solution path at order $n$, minimizing over the target and, in the last case, over the order too. Replace each sign of a target $H$ by that sign times a Hadamard matrix $K$ of order $s$. Visit whole blocks in the original order, and go by rows inside a block.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,3.15) rectangle (10.85,13.85);
\node[white,inner sep=0pt,font=\small] at (5.5,8.5) {$+$};
\fill[sea] (11.15,3.15) rectangle (21.85,13.85);
\node[white,inner sep=0pt,font=\small] at (16.5,8.5) {$+$};
\fill[sea] (22.15,3.15) rectangle (32.85,13.85);
\node[white,inner sep=0pt,font=\small] at (27.5,8.5) {$+$};
\fill[sea] (33.15,3.15) rectangle (43.85,13.85);
\node[white,inner sep=0pt,font=\small] at (38.5,8.5) {$+$};
\fill[sea] (0.15,14.15) rectangle (10.85,24.85);
\node[white,inner sep=0pt,font=\small] at (5.5,19.5) {$+$};
\fill[ochre] (11.15,14.15) rectangle (21.85,24.85);
\node[white,inner sep=0pt,font=\small] at (16.5,19.5) {$-$};
\fill[sea] (22.15,14.15) rectangle (32.85,24.85);
\node[white,inner sep=0pt,font=\small] at (27.5,19.5) {$+$};
\fill[ochre] (33.15,14.15) rectangle (43.85,24.85);
\node[white,inner sep=0pt,font=\small] at (38.5,19.5) {$-$};
\fill[sea] (0.15,25.15) rectangle (10.85,35.85);
\node[white,inner sep=0pt,font=\small] at (5.5,30.5) {$+$};
\fill[sea] (11.15,25.15) rectangle (21.85,35.85);
\node[white,inner sep=0pt,font=\small] at (16.5,30.5) {$+$};
\fill[ochre] (22.15,25.15) rectangle (32.85,35.85);
\node[white,inner sep=0pt,font=\small] at (27.5,30.5) {$-$};
\fill[ochre] (33.15,25.15) rectangle (43.85,35.85);
\node[white,inner sep=0pt,font=\small] at (38.5,30.5) {$-$};
\fill[sea] (0.15,36.15) rectangle (10.85,46.85);
\node[white,inner sep=0pt,font=\small] at (5.5,41.5) {$+$};
\fill[ochre] (11.15,36.15) rectangle (21.85,46.85);
\node[white,inner sep=0pt,font=\small] at (16.5,41.5) {$-$};
\fill[ochre] (22.15,36.15) rectangle (32.85,46.85);
\node[white,inner sep=0pt,font=\small] at (27.5,41.5) {$-$};
\fill[sea] (33.15,36.15) rectangle (43.85,46.85);
\node[white,inner sep=0pt,font=\small] at (38.5,41.5) {$+$};
\draw[berry,line width=1.2pt] (33,14) rectangle (44,25);
\fill[sea] (79.15,3.15) rectangle (84.35,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,5.75) {$+$};
\fill[sea] (84.65,3.15) rectangle (89.85,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,5.75) {$+$};
\fill[sea] (90.15,3.15) rectangle (95.35,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,5.75) {$+$};
\fill[sea] (95.65,3.15) rectangle (100.85,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,5.75) {$+$};
\fill[sea] (101.15,3.15) rectangle (106.35,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,5.75) {$+$};
\fill[sea] (106.65,3.15) rectangle (111.85,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,5.75) {$+$};
\fill[sea] (112.15,3.15) rectangle (117.35,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,5.75) {$+$};
\fill[sea] (117.65,3.15) rectangle (122.85,8.35);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,5.75) {$+$};
\fill[sea] (79.15,8.65) rectangle (84.35,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,11.25) {$+$};
\fill[ochre] (84.65,8.65) rectangle (89.85,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,11.25) {$-$};
\fill[sea] (90.15,8.65) rectangle (95.35,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,11.25) {$+$};
\fill[ochre] (95.65,8.65) rectangle (100.85,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,11.25) {$-$};
\fill[sea] (101.15,8.65) rectangle (106.35,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,11.25) {$+$};
\fill[ochre] (106.65,8.65) rectangle (111.85,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,11.25) {$-$};
\fill[sea] (112.15,8.65) rectangle (117.35,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,11.25) {$+$};
\fill[ochre] (117.65,8.65) rectangle (122.85,13.85);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,11.25) {$-$};
\fill[sea] (79.15,14.15) rectangle (84.35,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,16.75) {$+$};
\fill[sea] (84.65,14.15) rectangle (89.85,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,16.75) {$+$};
\fill[ochre] (90.15,14.15) rectangle (95.35,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,16.75) {$-$};
\fill[ochre] (95.65,14.15) rectangle (100.85,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,16.75) {$-$};
\fill[sea] (101.15,14.15) rectangle (106.35,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,16.75) {$+$};
\fill[sea] (106.65,14.15) rectangle (111.85,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,16.75) {$+$};
\fill[ochre] (112.15,14.15) rectangle (117.35,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,16.75) {$-$};
\fill[ochre] (117.65,14.15) rectangle (122.85,19.35);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,16.75) {$-$};
\fill[sea] (79.15,19.65) rectangle (84.35,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,22.25) {$+$};
\fill[ochre] (84.65,19.65) rectangle (89.85,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,22.25) {$-$};
\fill[ochre] (90.15,19.65) rectangle (95.35,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,22.25) {$-$};
\fill[sea] (95.65,19.65) rectangle (100.85,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,22.25) {$+$};
\fill[sea] (101.15,19.65) rectangle (106.35,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,22.25) {$+$};
\fill[ochre] (106.65,19.65) rectangle (111.85,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,22.25) {$-$};
\fill[ochre] (112.15,19.65) rectangle (117.35,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,22.25) {$-$};
\fill[sea] (117.65,19.65) rectangle (122.85,24.85);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,22.25) {$+$};
\fill[sea] (79.15,25.15) rectangle (84.35,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,27.75) {$+$};
\fill[sea] (84.65,25.15) rectangle (89.85,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,27.75) {$+$};
\fill[sea] (90.15,25.15) rectangle (95.35,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,27.75) {$+$};
\fill[sea] (95.65,25.15) rectangle (100.85,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,27.75) {$+$};
\fill[ochre] (101.15,25.15) rectangle (106.35,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,27.75) {$-$};
\fill[ochre] (106.65,25.15) rectangle (111.85,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,27.75) {$-$};
\fill[ochre] (112.15,25.15) rectangle (117.35,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,27.75) {$-$};
\fill[ochre] (117.65,25.15) rectangle (122.85,30.35);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,27.75) {$-$};
\fill[sea] (79.15,30.65) rectangle (84.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,33.25) {$+$};
\fill[ochre] (84.65,30.65) rectangle (89.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,33.25) {$-$};
\fill[sea] (90.15,30.65) rectangle (95.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,33.25) {$+$};
\fill[ochre] (95.65,30.65) rectangle (100.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,33.25) {$-$};
\fill[ochre] (101.15,30.65) rectangle (106.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,33.25) {$-$};
\fill[sea] (106.65,30.65) rectangle (111.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,33.25) {$+$};
\fill[ochre] (112.15,30.65) rectangle (117.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,33.25) {$-$};
\fill[sea] (117.65,30.65) rectangle (122.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,33.25) {$+$};
\fill[sea] (79.15,36.15) rectangle (84.35,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,38.75) {$+$};
\fill[sea] (84.65,36.15) rectangle (89.85,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,38.75) {$+$};
\fill[ochre] (90.15,36.15) rectangle (95.35,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,38.75) {$-$};
\fill[ochre] (95.65,36.15) rectangle (100.85,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,38.75) {$-$};
\fill[ochre] (101.15,36.15) rectangle (106.35,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,38.75) {$-$};
\fill[ochre] (106.65,36.15) rectangle (111.85,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,38.75) {$-$};
\fill[sea] (112.15,36.15) rectangle (117.35,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,38.75) {$+$};
\fill[sea] (117.65,36.15) rectangle (122.85,41.35);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,38.75) {$+$};
\fill[sea] (79.15,41.65) rectangle (84.35,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,44.25) {$+$};
\fill[ochre] (84.65,41.65) rectangle (89.85,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (87.25,44.25) {$-$};
\fill[ochre] (90.15,41.65) rectangle (95.35,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (92.75,44.25) {$-$};
\fill[sea] (95.65,41.65) rectangle (100.85,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (98.25,44.25) {$+$};
\fill[ochre] (101.15,41.65) rectangle (106.35,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (103.75,44.25) {$-$};
\fill[sea] (106.65,41.65) rectangle (111.85,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,44.25) {$+$};
\fill[sea] (112.15,41.65) rectangle (117.35,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (114.75,44.25) {$+$};
\fill[ochre] (117.65,41.65) rectangle (122.85,46.85);
\node[white,inner sep=0pt,font=\footnotesize] at (120.25,44.25) {$-$};
\draw[berry,line width=1.2pt] (112,14) rectangle (123,25);
\draw[sea,thick,->,>=stealth] (49,20)--(73,20);
\end{tikzpicture}
\caption{One forced choice becomes 4. For a pair of rows we compare the first copies with one another, then the second copies.}
\end{figure}

For a row witness take the same internal row of $K$ on all the witnessing lines. Each old column then gives $s$ copies up to an overall sign, so every count in the pair and triple criteria is multiplied by $s$. A wrong sign violated an inequality which was tight just before the choice. It still violates it in any one copy. Extra entries in the block can only strengthen the tests. The argument for columns is identical. The block order for a row sweep is increasing, so we can return to the ordinary sweep.

Thus $m_{ns}\leq s^2m_n$. Along powers of 2 the ratios $m_n/n^2$ decrease to their infimum. The probability $p$ in question satisfies
\[
 2^{-m_n}\leq p\leq h_n2^{-m_n}.
\]
Indeed a best path gives the lower bound even with a fixed order. For the upper bound freeze the scheduling randomness and sum over targets. Blackthorn's count \cite{black} gives the limit and the preceding estimates give the stated bounds.
\end{proof}

\medskip

For the random order there is a difficulty. Demanding that every $s\times s$ block be visited in one piece would cost a fortune in probability. Let us see what we really have to demand.

\begin{thm}
For the pair test and a uniformly random visiting order the limit
\[
 \lambda_R=\lim_{k\to\infty}-N^{-2}\log_2 p_R,\qquad N=2^k ,
\]
exists. In particular $\lambda_L<\lambda_R<1$.
\end{thm}
\begin{proof}
Give the entries of a fixed target $H$ of order $n$ independent uniform priorities in $[0,1]$, smaller first. Write $f$ for the number of forced signs and put
\[
 Z(H)=E(2^f),\qquad z_n=n^{-2}\log_2\max_H Z(H).
\]
Since $p_R=2^{-n^2}\sum_H Z(H)$, it suffices by \cite{black} to show that $z_n$ converges. Our task is to keep nearly all the forces while remembering very little about the order.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.85,7.85);
\node[white,inner sep=0pt,font=\small] at (4,4) {$+$};
\fill[sea] (8.15,0.15) rectangle (15.85,7.85);
\node[white,inner sep=0pt,font=\small] at (12,4) {$+$};
\fill[sea] (16.15,0.15) rectangle (23.85,7.85);
\node[white,inner sep=0pt,font=\small] at (20,4) {$+$};
\fill[sea] (24.15,0.15) rectangle (31.85,7.85);
\node[white,inner sep=0pt,font=\small] at (28,4) {$+$};
\fill[sea] (32.15,0.15) rectangle (39.85,7.85);
\node[white,inner sep=0pt,font=\small] at (36,4) {$+$};
\fill[sea] (40.15,0.15) rectangle (47.85,7.85);
\node[white,inner sep=0pt,font=\small] at (44,4) {$+$};
\fill[sea] (48.15,0.15) rectangle (55.85,7.85);
\node[white,inner sep=0pt,font=\small] at (52,4) {$+$};
\fill[sea] (56.15,0.15) rectangle (63.85,7.85);
\node[white,inner sep=0pt,font=\small] at (60,4) {$+$};
\fill[ochre] (0.15,8.15) rectangle (7.85,15.85);
\node[white,inner sep=0pt,font=\small] at (4,12) {$-$};
\fill[sea] (8.15,8.15) rectangle (15.85,15.85);
\node[white,inner sep=0pt,font=\small] at (12,12) {$+$};
\fill[ochre] (16.15,8.15) rectangle (23.85,15.85);
\node[white,inner sep=0pt,font=\small] at (20,12) {$-$};
\fill[ochre] (24.15,8.15) rectangle (31.85,15.85);
\node[white,inner sep=0pt,font=\small] at (28,12) {$-$};
\fill[sea] (32.15,8.15) rectangle (39.85,15.85);
\node[white,inner sep=0pt,font=\small] at (36,12) {$+$};
\fill[ochre] (40.15,8.15) rectangle (47.85,15.85);
\node[white,inner sep=0pt,font=\small] at (44,12) {$-$};
\fill[sea] (48.15,8.15) rectangle (55.85,15.85);
\node[white,inner sep=0pt,font=\small] at (52,12) {$+$};
\fill[sea] (56.15,8.15) rectangle (63.85,15.85);
\node[white,inner sep=0pt,font=\small] at (60,12) {$+$};
\node at (32,22) {two target rows};
\fill[sea!25] (80.2,0.2) rectangle (87.8,7.8);
\node[black] at (84,4) {$.21$};
\fill[mist] (88.2,0.2) rectangle (95.8,7.8);
\node[black] at (92,4) {$.14$};
\fill[sea!25] (96.2,0.2) rectangle (103.8,7.8);
\node[black] at (100,4) {$.50$};
\fill[sea!25] (104.2,0.2) rectangle (111.8,7.8);
\node[black] at (108,4) {$.43$};
\fill[berry] (112.2,0.2) rectangle (119.8,7.8);
\node[white] at (116,4) {$.81$};
\fill[sea!25] (120.2,0.2) rectangle (127.8,7.8);
\node[black] at (124,4) {$.49$};
\fill[berry] (128.2,0.2) rectangle (135.8,7.8);
\node[white] at (132,4) {$.92$};
\fill[mist] (136.2,0.2) rectangle (143.8,7.8);
\node[black] at (140,4) {$.34$};
\fill[sea!25] (80.2,8.2) rectangle (87.8,15.8);
\node[black] at (84,12) {$.12$};
\fill[mist] (88.2,8.2) rectangle (95.8,15.8);
\node[black] at (92,12) {$.37$};
\fill[sea!25] (96.2,8.2) rectangle (103.8,15.8);
\node[black] at (100,12) {$.32$};
\fill[sea!25] (104.2,8.2) rectangle (111.8,15.8);
\node[black] at (108,12) {$.24$};
\fill[mist] (112.2,8.2) rectangle (119.8,15.8);
\node[black] at (116,12) {$.71$};
\fill[sea!25] (120.2,8.2) rectangle (127.8,15.8);
\node[black] at (124,12) {$.31$};
\fill[mist] (128.2,8.2) rectangle (135.8,15.8);
\node[black] at (132,12) {$.62$};
\fill[mist] (136.2,8.2) rectangle (143.8,15.8);
\node[black] at (140,12) {$.47$};
\node at (112,22) {priorities};
\end{tikzpicture}
\caption{All disagreements are settled by time $0.5$. The 2 red entries of the first row come later and their partners are already there. To certify these forces we need only a deadline and 2 comparisons.}
\label{fig:priorities}
\end{figure}

In Figure~\ref{fig:priorities} we have 4 disagreements, in columns $1,3,4,6$. After time $0.50$ another disagreement is forbidden. When we arrive in the first row at times $0.81$ and $0.92$, the signs underneath are already on the board, since
\[
 0.71<0.81,\qquad 0.62<0.92.
\]
We can forget, for example, which of the visits at $0.12$ and $0.14$ came first. We would like to throw away almost all the information in this fashion.

Fix $0<\delta<1$ and let $r=\lceil\delta n\rceil$. For each row $i$ write down all partners agreeing with it up to sign on its last $r$ visits, recording the product $s=\pm1$ there. By the rectangle bound there are at most $1/\delta$ partners. For each such partner record a deadline $T$, the last priority in either row among positions with product $-s$, rounded up to a multiple of $1/n$. Do the same for columns.

There are at most $n^{O_\delta(n)}$ possible records $R$. Given a record, impose only the condition $A_R$ that all the indicated opposite products are settled by their deadlines. Count once, in $g_R$, each site of product $s$ visited after its deadline with its partner already present, for at least one recorded pair. On $A_R$ these are genuine forces, even if the actual record differs from $R$. Put
\[
 Z_R(H)=E\big(\mathbf1_{A_R}2^{g_R}\big).
\]

We first check what rounding has cost. For the actual record omit the last $r$ visits of each row and column. Every remaining row force has a recorded witness, since the product must be constant from that visit to the end of the row. Similarly for columns. We can have missed a force only if its priority falls in a recorded interval $(T-1/n,T]$ for its row or column.

For a \emph{fixed} record these events are independent from site to site and have probability at most $2/(\delta n)$. The chance that some record loses more than $\delta n^2$ sites in this way is bounded by
\[
 n^{O_\delta(n)}2^{n^2}\left(\frac2{\delta n}\right)^{\delta n^2}=o(2^{-n^2}).
\]
Even with weight $2^{n^2}$ this costs $o(1)$. Off this exceptional set use the actual record, then sum over all records. We obtain
\[
 Z(H)\leq o(1)+2^{2rn+\delta n^2}n^{O_\delta(n)}\max_R Z_R(H).
\]

\begin{figure}[!ht]
\centering
\scalebox{1.075}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0.15}{0.15}{4}{3.7}{
  +0+0+0+0,
  00000000,
  +0+0+0+0,
  00000000,
  +0+0+0+0,
  00000000,
  +0+0+0+0,
  00000000}
\draw[white,thick] (8,0)--(8,32);
\draw[white,thick] (0,8)--(32,8);
\draw[white,thick] (16,0)--(16,32);
\draw[white,thick] (0,16)--(32,16);
\draw[white,thick] (24,0)--(24,32);
\draw[white,thick] (0,24)--(32,24);
\node at (16,37) {$(1,1)$};
\Board{37.15}{0.15}{4}{3.7}{
  0-0-0-0-,
  00000000,
  0-0-0-0-,
  00000000,
  0-0-0-0-,
  00000000,
  0-0-0-0-,
  00000000}
\draw[white,thick] (45,0)--(45,32);
\draw[white,thick] (37,8)--(69,8);
\draw[white,thick] (53,0)--(53,32);
\draw[white,thick] (37,16)--(69,16);
\draw[white,thick] (61,0)--(61,32);
\draw[white,thick] (37,24)--(69,24);
\node at (53,37) {$(1,2)$};
\Board{74.15}{0.15}{4}{3.7}{
  00000000,
  G0G0G0G0,
  00000000,
  G0G0G0G0,
  00000000,
  G0G0G0G0,
  00000000,
  G0G0G0G0}
\draw[white,thick] (82,0)--(82,32);
\draw[white,thick] (74,8)--(106,8);
\draw[white,thick] (90,0)--(90,32);
\draw[white,thick] (74,16)--(106,16);
\draw[white,thick] (98,0)--(98,32);
\draw[white,thick] (74,24)--(106,24);
\node at (90,37) {$(2,1)$};
\Board{111.15}{0.15}{4}{3.7}{
  00000000,
  0R0R0R0R,
  00000000,
  0R0R0R0R,
  00000000,
  0R0R0R0R,
  00000000,
  0R0R0R0R}
\draw[white,thick] (119,0)--(119,32);
\draw[white,thick] (111,8)--(143,8);
\draw[white,thick] (127,0)--(127,32);
\draw[white,thick] (111,16)--(143,16);
\draw[white,thick] (135,0)--(135,32);
\draw[white,thick] (111,24)--(143,24);
\node at (127,37) {$(2,2)$};
\end{tikzpicture}%
}
\caption{Four independent boards inside one tensor product. We give them all the same deadlines. No requirement is made on how the 4 orders are interlaced.}
\end{figure}

Take a Hadamard matrix $K$ of order $m$. In $H\otimes K$ the $m^2$ positions inside the blocks give $m^2$ independent boards of order $n$. Impose $A_R$ on each of them, using the very same record.

In board $(u,v)$ a force certified by rows $i,i'$ lifts to rows $(i,u),(i',u)$. Indeed all opposite products are settled in every board $(u,v')$ by the common deadline. The comparison at the chosen site is internal to $(u,v)$. The columns work in exactly the same way. Hence
\[
 Z(H\otimes K)\geq Z_R(H)^{m^2},\qquad
 z_{nm}\geq z_n-3\delta-o_\delta(1)
\]
using a maximizing $H$ and record. Since $Z(H)\geq1$, we can absorb the additive $o(1)$ before taking logarithms. The error is uniform in $m$. Take $n$ along powers of 2 approaching the upper limit. All subsequent powers are multiples of $n$, so the lower limit is within $3\delta$ of it. Let $\delta$ decrease to zero. The strict inequalities follow from the exponential separations.
\end{proof}

\begin{question}
What are the values of $\lambda_L$ and $\lambda_R$? Which visiting orders maximize the probability at level 1?
\end{question}

\section{When was the mistake made?}

For a run write $V$ for the last number of entries at which a completion exists, setting $V=N^2$ on success. Write $T$ for the number filled when the algorithm stops. On a failure $V+1$ is the first wrong turn in the sense of the introduction. We have $V\leq T$, and the difference can be substantial. We can compute the law of $V$ without ever visiting an incompletable array.

\begin{prop}
Suppose every prefix of the visiting order is connected when the positions are viewed as edges between their incident rows and columns, ignoring isolated vertices. List the Hadamard matrices with first row and column positive, and normalize each one again by making an entry positive whenever it introduces a new vertex. Then
\[
 P(V\geq t)=\sum_{A}2^{-d(A)},
\]
where the sum is over distinct normalized prefixes of length $t$, and $d(A)$ counts the free choices in $A$ which introduced no vertex.
\end{prop}
\begin{proof}
The edges introducing vertices form a tree on the vertices seen so far. We can prescribe their signs arbitrarily by sign changes on lines. The tests are invariant under these changes. If a new vertex appears, its sign can be changed without affecting the past, so this step is always free along a solution path. For a prefix on $v$ vertices the $2^{v-1}$ choices of the tree signs cancel the corresponding coin factors. The other free choices give the stated weight. Two full matrices are related by line sign changes exactly when they have the same dephased representative. Thus the list gives all the desired prefixes, with repetitions removed.
\end{proof}

We used the following orders. Rows go from left to right, the snake starts the same way, squares use increasing $\max(i,j)$, and triangles use increasing $N-i+j$, with row order for ties. The inward spiral starts at the top left and turns clockwise. The outward spiral reads this very list backwards.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[ochre!60] (0.15,0.15) rectangle (7.35,7.35);
\node[black,inner sep=0pt,font=\small] at (3.75,3.75) {$1$};
\fill[sea!16!white] (7.65,0.15) rectangle (14.85,7.35);
\node[black,inner sep=0pt,font=\small] at (11.25,3.75) {$2$};
\fill[sea!23!white] (15.15,0.15) rectangle (22.35,7.35);
\node[black,inner sep=0pt,font=\small] at (18.75,3.75) {$5$};
\fill[sea!35!white] (22.65,0.15) rectangle (29.85,7.35);
\node[black,inner sep=0pt,font=\small] at (26.25,3.75) {$10$};
\fill[sea!19!white] (0.15,7.65) rectangle (7.35,14.85);
\node[black,inner sep=0pt,font=\small] at (3.75,11.25) {$3$};
\fill[sea!21!white] (7.65,7.65) rectangle (14.85,14.85);
\node[black,inner sep=0pt,font=\small] at (11.25,11.25) {$4$};
\fill[sea!26!white] (15.15,7.65) rectangle (22.35,14.85);
\node[black,inner sep=0pt,font=\small] at (18.75,11.25) {$6$};
\fill[sea!38!white] (22.65,7.65) rectangle (29.85,14.85);
\node[black,inner sep=0pt,font=\small] at (26.25,11.25) {$11$};
\fill[sea!28!white] (0.15,15.15) rectangle (7.35,22.35);
\node[black,inner sep=0pt,font=\small] at (3.75,18.75) {$7$};
\fill[sea!31!white] (7.65,15.15) rectangle (14.85,22.35);
\node[black,inner sep=0pt,font=\small] at (11.25,18.75) {$8$};
\fill[sea!33!white] (15.15,15.15) rectangle (22.35,22.35);
\node[black,inner sep=0pt,font=\small] at (18.75,18.75) {$9$};
\fill[sea!40!white] (22.65,15.15) rectangle (29.85,22.35);
\node[black,inner sep=0pt,font=\small] at (26.25,18.75) {$12$};
\fill[sea!42!white] (0.15,22.65) rectangle (7.35,29.85);
\node[black,inner sep=0pt,font=\small] at (3.75,26.25) {$13$};
\fill[sea!45!white] (7.65,22.65) rectangle (14.85,29.85);
\node[black,inner sep=0pt,font=\small] at (11.25,26.25) {$14$};
\fill[sea!47!white] (15.15,22.65) rectangle (22.35,29.85);
\node[black,inner sep=0pt,font=\small] at (18.75,26.25) {$15$};
\fill[sea!50!white] (22.65,22.65) rectangle (29.85,29.85);
\node[black,inner sep=0pt,font=\small] at (26.25,26.25) {$16$};
\node at (15,34) {Squares};
\fill[sea!28!white] (37.15,0.15) rectangle (44.35,7.35);
\node[black,inner sep=0pt,font=\small] at (40.75,3.75) {$7$};
\fill[sea!38!white] (44.65,0.15) rectangle (51.85,7.35);
\node[black,inner sep=0pt,font=\small] at (48.25,3.75) {$11$};
\fill[sea!45!white] (52.15,0.15) rectangle (59.35,7.35);
\node[black,inner sep=0pt,font=\small] at (55.75,3.75) {$14$};
\fill[sea!50!white] (59.65,0.15) rectangle (66.85,7.35);
\node[black,inner sep=0pt,font=\small] at (63.25,3.75) {$16$};
\fill[sea!21!white] (37.15,7.65) rectangle (44.35,14.85);
\node[black,inner sep=0pt,font=\small] at (40.75,11.25) {$4$};
\fill[sea!31!white] (44.65,7.65) rectangle (51.85,14.85);
\node[black,inner sep=0pt,font=\small] at (48.25,11.25) {$8$};
\fill[sea!40!white] (52.15,7.65) rectangle (59.35,14.85);
\node[black,inner sep=0pt,font=\small] at (55.75,11.25) {$12$};
\fill[sea!47!white] (59.65,7.65) rectangle (66.85,14.85);
\node[black,inner sep=0pt,font=\small] at (63.25,11.25) {$15$};
\fill[sea!16!white] (37.15,15.15) rectangle (44.35,22.35);
\node[black,inner sep=0pt,font=\small] at (40.75,18.75) {$2$};
\fill[sea!23!white] (44.65,15.15) rectangle (51.85,22.35);
\node[black,inner sep=0pt,font=\small] at (48.25,18.75) {$5$};
\fill[sea!33!white] (52.15,15.15) rectangle (59.35,22.35);
\node[black,inner sep=0pt,font=\small] at (55.75,18.75) {$9$};
\fill[sea!42!white] (59.65,15.15) rectangle (66.85,22.35);
\node[black,inner sep=0pt,font=\small] at (63.25,18.75) {$13$};
\fill[ochre!60] (37.15,22.65) rectangle (44.35,29.85);
\node[black,inner sep=0pt,font=\small] at (40.75,26.25) {$1$};
\fill[sea!19!white] (44.65,22.65) rectangle (51.85,29.85);
\node[black,inner sep=0pt,font=\small] at (48.25,26.25) {$3$};
\fill[sea!26!white] (52.15,22.65) rectangle (59.35,29.85);
\node[black,inner sep=0pt,font=\small] at (55.75,26.25) {$6$};
\fill[sea!35!white] (59.65,22.65) rectangle (66.85,29.85);
\node[black,inner sep=0pt,font=\small] at (63.25,26.25) {$10$};
\node at (52,34) {Triangles};
\fill[ochre!60] (74.15,0.15) rectangle (81.35,7.35);
\node[black,inner sep=0pt,font=\small] at (77.75,3.75) {$1$};
\fill[sea!16!white] (81.65,0.15) rectangle (88.85,7.35);
\node[black,inner sep=0pt,font=\small] at (85.25,3.75) {$2$};
\fill[sea!19!white] (89.15,0.15) rectangle (96.35,7.35);
\node[black,inner sep=0pt,font=\small] at (92.75,3.75) {$3$};
\fill[sea!21!white] (96.65,0.15) rectangle (103.85,7.35);
\node[black,inner sep=0pt,font=\small] at (100.25,3.75) {$4$};
\fill[sea!40!white] (74.15,7.65) rectangle (81.35,14.85);
\node[black,inner sep=0pt,font=\small] at (77.75,11.25) {$12$};
\fill[sea!42!white] (81.65,7.65) rectangle (88.85,14.85);
\node[black,inner sep=0pt,font=\small] at (85.25,11.25) {$13$};
\fill[sea!45!white] (89.15,7.65) rectangle (96.35,14.85);
\node[black,inner sep=0pt,font=\small] at (92.75,11.25) {$14$};
\fill[sea!23!white] (96.65,7.65) rectangle (103.85,14.85);
\node[black,inner sep=0pt,font=\small] at (100.25,11.25) {$5$};
\fill[sea!38!white] (74.15,15.15) rectangle (81.35,22.35);
\node[black,inner sep=0pt,font=\small] at (77.75,18.75) {$11$};
\fill[sea!50!white] (81.65,15.15) rectangle (88.85,22.35);
\node[black,inner sep=0pt,font=\small] at (85.25,18.75) {$16$};
\fill[sea!47!white] (89.15,15.15) rectangle (96.35,22.35);
\node[black,inner sep=0pt,font=\small] at (92.75,18.75) {$15$};
\fill[sea!26!white] (96.65,15.15) rectangle (103.85,22.35);
\node[black,inner sep=0pt,font=\small] at (100.25,18.75) {$6$};
\fill[sea!35!white] (74.15,22.65) rectangle (81.35,29.85);
\node[black,inner sep=0pt,font=\small] at (77.75,26.25) {$10$};
\fill[sea!33!white] (81.65,22.65) rectangle (88.85,29.85);
\node[black,inner sep=0pt,font=\small] at (85.25,26.25) {$9$};
\fill[sea!31!white] (89.15,22.65) rectangle (96.35,29.85);
\node[black,inner sep=0pt,font=\small] at (92.75,26.25) {$8$};
\fill[sea!28!white] (96.65,22.65) rectangle (103.85,29.85);
\node[black,inner sep=0pt,font=\small] at (100.25,26.25) {$7$};
\node at (89,34) {Inward};
\fill[sea!50!white] (111.15,0.15) rectangle (118.35,7.35);
\node[black,inner sep=0pt,font=\small] at (114.75,3.75) {$16$};
\fill[sea!47!white] (118.65,0.15) rectangle (125.85,7.35);
\node[black,inner sep=0pt,font=\small] at (122.25,3.75) {$15$};
\fill[sea!45!white] (126.15,0.15) rectangle (133.35,7.35);
\node[black,inner sep=0pt,font=\small] at (129.75,3.75) {$14$};
\fill[sea!42!white] (133.65,0.15) rectangle (140.85,7.35);
\node[black,inner sep=0pt,font=\small] at (137.25,3.75) {$13$};
\fill[sea!23!white] (111.15,7.65) rectangle (118.35,14.85);
\node[black,inner sep=0pt,font=\small] at (114.75,11.25) {$5$};
\fill[sea!21!white] (118.65,7.65) rectangle (125.85,14.85);
\node[black,inner sep=0pt,font=\small] at (122.25,11.25) {$4$};
\fill[sea!19!white] (126.15,7.65) rectangle (133.35,14.85);
\node[black,inner sep=0pt,font=\small] at (129.75,11.25) {$3$};
\fill[sea!40!white] (133.65,7.65) rectangle (140.85,14.85);
\node[black,inner sep=0pt,font=\small] at (137.25,11.25) {$12$};
\fill[sea!26!white] (111.15,15.15) rectangle (118.35,22.35);
\node[black,inner sep=0pt,font=\small] at (114.75,18.75) {$6$};
\fill[ochre!60] (118.65,15.15) rectangle (125.85,22.35);
\node[black,inner sep=0pt,font=\small] at (122.25,18.75) {$1$};
\fill[sea!16!white] (126.15,15.15) rectangle (133.35,22.35);
\node[black,inner sep=0pt,font=\small] at (129.75,18.75) {$2$};
\fill[sea!38!white] (133.65,15.15) rectangle (140.85,22.35);
\node[black,inner sep=0pt,font=\small] at (137.25,18.75) {$11$};
\fill[sea!28!white] (111.15,22.65) rectangle (118.35,29.85);
\node[black,inner sep=0pt,font=\small] at (114.75,26.25) {$7$};
\fill[sea!31!white] (118.65,22.65) rectangle (125.85,29.85);
\node[black,inner sep=0pt,font=\small] at (122.25,26.25) {$8$};
\fill[sea!33!white] (126.15,22.65) rectangle (133.35,29.85);
\node[black,inner sep=0pt,font=\small] at (129.75,26.25) {$9$};
\fill[sea!35!white] (133.65,22.65) rectangle (140.85,29.85);
\node[black,inner sep=0pt,font=\small] at (137.25,26.25) {$10$};
\node at (126,34) {Outward};
\end{tikzpicture}
\caption{Four itineraries. The first visit is orange. If a new line is met, its first sign can be prescribed by changing the sign of that whole line.}
\end{figure}

Starting with the all-positive row we append every row beginning with $+$ orthogonal to its predecessors. At orders 4 and 8 this gives 6 and 151200 matrices, respectively. We sort the normalized words in visiting order. A word contributes for precisely the prefix lengths larger than its common prefix length with the previous word, with the first word contributing at every length. A common denominator is $2^{(N-1)^2}$.

As a check, for a row sweep at order 4 the tree consists of the first row and first column, with 7 free signs. The other 9 cells contain all the interesting decisions. The tree has divided the original list of 768 by $2^7$, leaving the 6 matrices we actually have to store.

At order 4 the 6 orders succeed with certainty at both positive levels. At order 8 the answer is as follows. The probabilities are exact and the means, obtained by summing $P(V\geq t)$ for $1\leq t\leq 64$, are rounded.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Order & $p_1$ & $p_2$ & $E_1(V)$ & $E_2(V)$\\
\midrule
Rows & $3411/65536$ & $2033/2048$ & 27.53 & 63.79\\
Snake & $57537/1048576$ & $65071/65536$ & 28.30 & 63.80\\
Squares & $3411/65536$ & $2033/2048$ & 19.57 & 63.70\\
Triangles & $3411/65536$ & $2033/2048$ & 26.47 & 63.80\\
Inward & $29732309/536870912$ & $31905/32768$ & 38.27 & 63.52\\
Outward & $9657/262144$ & $64735/65536$ & 19.03 & 63.50\\
\bottomrule
\end{tabular}
\end{center}
By comparison $p_0=151200/2^{49}$. The inward spiral wins with pairs and comes last with triples. The first possible loss with pairs is at entry 9 for squares, 13 for triangles and 19 for rows. All 3 nevertheless give the same final probability.

For a concrete look at the delay take the square order at level 1. Its first 9 entries make a $3\times3$ square. If they are all positive, the first 3 rows require 3 copies of one type. With $N=8$ this is fatal. Neither a row nor a column pair can yet force a single sign.

In fact we can account for the whole first drop of the square order in Figure~\ref{fig:survival}. Changing row and column signs of the positive corner gives $2^{3+3-1}=32$ corners with the same defect. There are $2^9=512$ possible corners. Thus we lose
\[
 \frac{32}{512}=\frac1{16}
\]
of the players at one stroke. The exact count below shows that all other corners survive this step.

Here is the whole calculation for the 3 increasing orders. At abscissa $t$ we plot the probability that the first $t$ signs still admit a completion, using the pair test.

\begin{figure}[!ht]
\centering
\scalebox{1.1}{%
\begin{tikzpicture}[x=0.195cm,y=4.75cm,font=\small]
\foreach \y/\lab in {0/0,0.25/0.25,0.5/0.50,0.75/0.75,1/1}
 \draw[gray!30] (0,\y) node[left,black] {$\lab$} -- (64,\y);
\foreach \x in {0,8,...,64} \draw[gray!30] (\x,0) node[below,black] {$\x$} -- (\x,1);
\draw[blue!65!black,very thick] (0,1) -| (19,0.9375000) -| (20,0.7968750) -| (21,0.6562500) -| (22,0.5976563) -| (27,0.5141602) -| (28,0.3647461) -| (29,0.2526855) -| (30,0.2098389) -| (35,0.1719360) -| (36,0.1186523) -| (37,0.0900879) -| (38,0.0802002) -| (43,0.0729218) -| (44,0.0645447) -| (45,0.0608368) -| (46,0.0520477) -- (64,0.0520477);
\draw[magenta!90!black,very thick,dashed] (0,1) -| (13,0.9375000) -| (18,0.7968750) -| (19,0.6914063) -| (24,0.5683594) -| (25,0.4101563) -| (26,0.3376465) -| (31,0.3004761) -| (32,0.2070923) -| (33,0.1417236) -| (34,0.1251068) -| (39,0.1054688) -| (40,0.0809555) -| (41,0.0701065) -| (46,0.0645447) -| (47,0.0608368) -| (52,0.0520477) -- (64,0.0520477);
\draw[teal!85!black,very thick,densely dotted] (0,1) -| (9,0.9375000) -| (12,0.7968750) -| (15,0.6914063) -| (16,0.4980469) -| (19,0.4101563) -| (20,0.2900391) -| (23,0.2373047) -| (24,0.1611328) -| (25,0.1201172) -| (28,0.1065674) -| (29,0.0900879) -| (30,0.0802002) -| (33,0.0729218) -| (34,0.0645447) -| (35,0.0608368) -| (36,0.0520477) -- (64,0.0520477);
\draw[blue!65!black,very thick] (34,.93)--(38,.93) node[right,black] {Rows};
\draw[magenta!90!black,very thick,dashed] (34,.78)--(38,.78) node[right,black] {Triangles};
\draw[teal!85!black,very thick,densely dotted] (34,.63)--(38,.63) node[right,black] {Squares};
\node[right] at (64,0) {$t$};
\end{tikzpicture}%
}
\caption{Probability of still having a solution after $t$ visits at order 8. The 3 staircases meet at exactly the same height. A horizontal stretch means that no player still in the game can lose the last solution there.}
\label{fig:survival}
\end{figure}

The last drops are at steps 36, 46 and 52 for squares, rows and triangles. On any still viable path after the last drop, every locally allowed choice preserves a solution. Indeed a single exception would give a strictly positive loss of probability.

\medskip

We next let the machine play without telling it the answers. In each trial we put an independent fair proposal at every cell, using the same array of proposals across rules and orders. With random visits we use the same random permutation across rules. Here are the mean numbers $T$ filled, and the number of successes at level 2. There were 4000 starts per order at $N=16$ and 1000 at $N=32$. There were no successes at level 1 at either size.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{lrrrcrrr}
\toprule
&\multicolumn{3}{c}{$N=16$}&&\multicolumn{3}{c}{$N=32$}\\
\cmidrule{2-4}\cmidrule{6-8}
Order & Pairs & Triples & Hits && Pairs & Triples & Hits\\
\midrule
Rows &53.8&103.8&123&&105.2&184.6&0\\
Snake &55.9&107.4&146&&108.6&188.9&0\\
Squares &113.2&86.3&123&&475.1&238.8&0\\
Triangles &121.7&122.0&108&&427.5&307.2&0\\
Inward &83.9&146.1&59&&170.8&309.6&0\\
Outward &113.4&80.7&48&&474.2&236.1&0\\
Random &181.5&156.6&0&&761.8&663.2&0\\
\bottomrule
\end{tabular}
\end{center}

Notice the 2 occurrences of 123. This is no coincidence. Rows and squares have used the same coin at each site, so by the increasing order theorem they win on exactly the same starts. For triangles we would have to reverse the rows of the coins as well to obtain this agreement.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\node[left] at (-2,2) {Rows};
\fill[sea] (0,0) rectangle (30.666,2.2);
\fill[ochre] (0,2.6) rectangle (59.166,4.8);
\node[left] at (-2,9) {Snake};
\fill[sea] (0,7) rectangle (31.863,9.2);
\fill[ochre] (0,9.6) rectangle (61.218,11.8);
\node[left] at (-2,16) {Squares};
\fill[sea] (0,14) rectangle (64.524,16.2);
\fill[ochre] (0,16.6) rectangle (49.191,18.8);
\node[left] at (-2,23) {Triangles};
\fill[sea] (0,21) rectangle (69.369,23.2);
\fill[ochre] (0,23.6) rectangle (69.54,25.8);
\node[left] at (-2,30) {Inward};
\fill[sea] (0,28) rectangle (47.823,30.2);
\fill[ochre] (0,30.6) rectangle (83.277,32.8);
\node[left] at (-2,37) {Outward};
\fill[sea] (0,35) rectangle (64.638,37.2);
\fill[ochre] (0,37.6) rectangle (45.999,39.8);
\node[left] at (-2,44) {Random};
\fill[sea] (0,42) rectangle (103.455,44.2);
\fill[ochre] (0,44.6) rectangle (89.262,46.8);
\node[sea] at (85,3) {Pairs};
\node[ochre] at (85,10) {Triples};
\end{tikzpicture}
\caption{Mean number of entries written at order 16, with pairs in blue and triples in orange. The longest blue bar belongs to a search which never succeeded in these trials.}
\label{fig:trials}
\end{figure}

The longest runs in Figure~\ref{fig:trials} belong to random visiting. The picture changes if we ask for solutions. Even at order 8, random visiting gave 0 and 62 successes in 4000 trials with pairs and triples. For squares at order 8 the pair test stopped at 34.115 entries on average, about 14.54 entries beyond the exact mean last viable time. With random visits at order 32 the first forced sign for pairs was on average at step 704.14, counting an absent first force as step 1025.

The hit counts are observations. Even 0 hits in 1000 independent starts is compatible with a success probability of about $0.003$ at the one-sided 95 percent level, by solving $(1-p)^{1000}=0.05$. More importantly, a triple check can involve order $N^2$ triples at a cell, compared with order $N$ pairs. A success rate per start and a success rate per second are different questions.

\section{Erasures and recovery}

Let us now turn the problem around. Take a Hadamard matrix and erase some entries. In this experiment we are certain that there is a way home.

Kline \cite{kline} uses $H^t=NH^{-1}$ for recovery and geometric search. For example, if $Y$ is obtained by replacing $h=H_{ij}$ by zero, we have
\[
 \det Y=(1-1/N)\det H,\qquad h=(N-1)(Y^{-1})_{ji}.
\]
Indeed the cofactor is unchanged and equals $(\det H)h/N$. Kline studies random erasures and reports searches up to order 228, including a symmetric example of order 116.

Peres, Dias, Sarmento and Penedones \cite{peres} learn an equivariant prediction, with $F(PYQ^t)=PF(Y)Q^t$ for permutation matrices $P,Q$. In their one-step comparison the neural method does better through order 20 and Kline's does better at 24, 28 and 32. Recomputing after filling the most confident entry changes the outcome at order 32 in favor of their sequential method. In another setting Bouyukliev, Fack and Winne \cite{bfw} choose places with few admissible blocks in an orbit matrix expansion and backtrack. Their design search with prescribed symmetry produced 7238 matrices at order 36.

A trade is a nonempty set of entries whose simultaneous reversal gives another Hadamard matrix. In the real case \'{O} Cath\'ain and Wanless \cite{trade} proved that a trade has at least $N$ entries. What can we do if fewer entries are missing?

\begin{lem}
Suppose $r$ rows are unfinished and row $i$ has $k$ holes, in columns $J$. The restrictions to $J$ of the finished rows have a common orthogonal complement in $\mathbb R^k$ of dimension at most $rk/N$ if there is a completion. Consequently at most $2^{[rk/N]}$ candidate rows need be tried against the finished rows.
\end{lem}
\begin{proof}
On the columns $J$ let $A,C$ be the unfinished and finished parts in a completion. We have
\[
 C^tC=NI_k-A^tA,\qquad Tr(A^tA)=rk.
\]
Every null direction for $C$ contributes $N$ to the trace. If $b$ is the known part of row $i$ and $D$ is the remaining part of the finished rows, the missing vector satisfies $Cx=-Db^t$. Choose as many free coordinates as the nullity and try their signs. The remaining entries are determined by linear elimination. If the nullity bound fails we discard the branch.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[mist] (7.15,0.15) rectangle (11.35,4.35);
\fill[mist] (11.65,0.15) rectangle (15.85,4.35);
\fill[sea] (16.15,0.15) rectangle (20.35,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,2.25) {$+$};
\fill[sea] (20.65,0.15) rectangle (24.85,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,2.25) {$+$};
\fill[sea] (25.15,0.15) rectangle (29.35,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,2.25) {$+$};
\fill[sea] (29.65,0.15) rectangle (33.85,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,2.25) {$+$};
\fill[sea] (34.15,0.15) rectangle (38.35,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,2.25) {$+$};
\fill[sea] (38.65,0.15) rectangle (42.85,4.35);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,2.25) {$+$};
\fill[sea] (7.15,4.65) rectangle (11.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,6.75) {$+$};
\fill[sea] (11.65,4.65) rectangle (15.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,6.75) {$+$};
\fill[sea] (16.15,4.65) rectangle (20.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,6.75) {$+$};
\fill[sea] (20.65,4.65) rectangle (24.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,6.75) {$+$};
\fill[ochre] (25.15,4.65) rectangle (29.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,6.75) {$-$};
\fill[ochre] (29.65,4.65) rectangle (33.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,6.75) {$-$};
\fill[ochre] (34.15,4.65) rectangle (38.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,6.75) {$-$};
\fill[ochre] (38.65,4.65) rectangle (42.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,6.75) {$-$};
\fill[sea] (7.15,9.15) rectangle (11.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,11.25) {$+$};
\fill[sea] (11.65,9.15) rectangle (15.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,11.25) {$+$};
\fill[ochre] (16.15,9.15) rectangle (20.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,11.25) {$-$};
\fill[ochre] (20.65,9.15) rectangle (24.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,11.25) {$-$};
\fill[sea] (25.15,9.15) rectangle (29.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,11.25) {$+$};
\fill[sea] (29.65,9.15) rectangle (33.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,11.25) {$+$};
\fill[ochre] (34.15,9.15) rectangle (38.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,11.25) {$-$};
\fill[ochre] (38.65,9.15) rectangle (42.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,11.25) {$-$};
\fill[sea] (7.15,13.65) rectangle (11.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,15.75) {$+$};
\fill[sea] (11.65,13.65) rectangle (15.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,15.75) {$+$};
\fill[ochre] (16.15,13.65) rectangle (20.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,15.75) {$-$};
\fill[ochre] (20.65,13.65) rectangle (24.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,15.75) {$-$};
\fill[ochre] (25.15,13.65) rectangle (29.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,15.75) {$-$};
\fill[ochre] (29.65,13.65) rectangle (33.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,15.75) {$-$};
\fill[sea] (34.15,13.65) rectangle (38.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,15.75) {$+$};
\fill[sea] (38.65,13.65) rectangle (42.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,15.75) {$+$};
\fill[sea] (7.15,18.15) rectangle (11.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,20.25) {$+$};
\fill[ochre] (11.65,18.15) rectangle (15.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,20.25) {$-$};
\fill[sea] (16.15,18.15) rectangle (20.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,20.25) {$+$};
\fill[ochre] (20.65,18.15) rectangle (24.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,20.25) {$-$};
\fill[sea] (25.15,18.15) rectangle (29.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,20.25) {$+$};
\fill[ochre] (29.65,18.15) rectangle (33.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,20.25) {$-$};
\fill[sea] (34.15,18.15) rectangle (38.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,20.25) {$+$};
\fill[ochre] (38.65,18.15) rectangle (42.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,20.25) {$-$};
\fill[sea] (7.15,22.65) rectangle (11.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,24.75) {$+$};
\fill[ochre] (11.65,22.65) rectangle (15.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,24.75) {$-$};
\fill[sea] (16.15,22.65) rectangle (20.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,24.75) {$+$};
\fill[ochre] (20.65,22.65) rectangle (24.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,24.75) {$-$};
\fill[ochre] (25.15,22.65) rectangle (29.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,24.75) {$-$};
\fill[sea] (29.65,22.65) rectangle (33.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,24.75) {$+$};
\fill[ochre] (34.15,22.65) rectangle (38.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,24.75) {$-$};
\fill[sea] (38.65,22.65) rectangle (42.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,24.75) {$+$};
\fill[sea] (7.15,27.15) rectangle (11.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,29.25) {$+$};
\fill[ochre] (11.65,27.15) rectangle (15.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,29.25) {$-$};
\fill[ochre] (16.15,27.15) rectangle (20.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,29.25) {$-$};
\fill[sea] (20.65,27.15) rectangle (24.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,29.25) {$+$};
\fill[sea] (25.15,27.15) rectangle (29.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,29.25) {$+$};
\fill[ochre] (29.65,27.15) rectangle (33.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,29.25) {$-$};
\fill[ochre] (34.15,27.15) rectangle (38.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,29.25) {$-$};
\fill[sea] (38.65,27.15) rectangle (42.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,29.25) {$+$};
\fill[sea] (7.15,31.65) rectangle (11.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (9.25,33.75) {$+$};
\fill[ochre] (11.65,31.65) rectangle (15.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (13.75,33.75) {$-$};
\fill[ochre] (16.15,31.65) rectangle (20.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (18.25,33.75) {$-$};
\fill[sea] (20.65,31.65) rectangle (24.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (22.75,33.75) {$+$};
\fill[ochre] (25.15,31.65) rectangle (29.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (27.25,33.75) {$-$};
\fill[sea] (29.65,31.65) rectangle (33.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (31.75,33.75) {$+$};
\fill[sea] (34.15,31.65) rectangle (38.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (36.25,33.75) {$+$};
\fill[ochre] (38.65,31.65) rectangle (42.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (40.75,33.75) {$-$};
\node at (25,40) {2 holes};
\fill[mist] (57.15,0.15) rectangle (61.35,4.35);
\fill[mist] (61.65,0.15) rectangle (65.85,4.35);
\fill[mist] (66.15,0.15) rectangle (70.35,4.35);
\fill[mist] (70.65,0.15) rectangle (74.85,4.35);
\fill[mist] (75.15,0.15) rectangle (79.35,4.35);
\fill[mist] (79.65,0.15) rectangle (83.85,4.35);
\fill[mist] (84.15,0.15) rectangle (88.35,4.35);
\fill[mist] (88.65,0.15) rectangle (92.85,4.35);
\fill[mist] (57.15,4.65) rectangle (61.35,8.85);
\fill[sea] (61.65,4.65) rectangle (65.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,6.75) {$+$};
\fill[sea] (66.15,4.65) rectangle (70.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,6.75) {$+$};
\fill[sea] (70.65,4.65) rectangle (74.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,6.75) {$+$};
\fill[ochre] (75.15,4.65) rectangle (79.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,6.75) {$-$};
\fill[ochre] (79.65,4.65) rectangle (83.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,6.75) {$-$};
\fill[ochre] (84.15,4.65) rectangle (88.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,6.75) {$-$};
\fill[ochre] (88.65,4.65) rectangle (92.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,6.75) {$-$};
\fill[sea] (57.15,9.15) rectangle (61.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,11.25) {$+$};
\fill[sea] (61.65,9.15) rectangle (65.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,11.25) {$+$};
\fill[ochre] (66.15,9.15) rectangle (70.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,11.25) {$-$};
\fill[ochre] (70.65,9.15) rectangle (74.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,11.25) {$-$};
\fill[sea] (75.15,9.15) rectangle (79.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,11.25) {$+$};
\fill[sea] (79.65,9.15) rectangle (83.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,11.25) {$+$};
\fill[ochre] (84.15,9.15) rectangle (88.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,11.25) {$-$};
\fill[ochre] (88.65,9.15) rectangle (92.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,11.25) {$-$};
\fill[sea] (57.15,13.65) rectangle (61.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,15.75) {$+$};
\fill[sea] (61.65,13.65) rectangle (65.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,15.75) {$+$};
\fill[ochre] (66.15,13.65) rectangle (70.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,15.75) {$-$};
\fill[ochre] (70.65,13.65) rectangle (74.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,15.75) {$-$};
\fill[ochre] (75.15,13.65) rectangle (79.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,15.75) {$-$};
\fill[ochre] (79.65,13.65) rectangle (83.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,15.75) {$-$};
\fill[sea] (84.15,13.65) rectangle (88.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,15.75) {$+$};
\fill[sea] (88.65,13.65) rectangle (92.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,15.75) {$+$};
\fill[sea] (57.15,18.15) rectangle (61.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,20.25) {$+$};
\fill[ochre] (61.65,18.15) rectangle (65.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,20.25) {$-$};
\fill[sea] (66.15,18.15) rectangle (70.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,20.25) {$+$};
\fill[ochre] (70.65,18.15) rectangle (74.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,20.25) {$-$};
\fill[sea] (75.15,18.15) rectangle (79.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,20.25) {$+$};
\fill[ochre] (79.65,18.15) rectangle (83.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,20.25) {$-$};
\fill[sea] (84.15,18.15) rectangle (88.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,20.25) {$+$};
\fill[ochre] (88.65,18.15) rectangle (92.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,20.25) {$-$};
\fill[sea] (57.15,22.65) rectangle (61.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,24.75) {$+$};
\fill[ochre] (61.65,22.65) rectangle (65.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,24.75) {$-$};
\fill[sea] (66.15,22.65) rectangle (70.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,24.75) {$+$};
\fill[ochre] (70.65,22.65) rectangle (74.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,24.75) {$-$};
\fill[ochre] (75.15,22.65) rectangle (79.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,24.75) {$-$};
\fill[sea] (79.65,22.65) rectangle (83.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,24.75) {$+$};
\fill[ochre] (84.15,22.65) rectangle (88.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,24.75) {$-$};
\fill[sea] (88.65,22.65) rectangle (92.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,24.75) {$+$};
\fill[sea] (57.15,27.15) rectangle (61.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,29.25) {$+$};
\fill[ochre] (61.65,27.15) rectangle (65.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,29.25) {$-$};
\fill[ochre] (66.15,27.15) rectangle (70.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,29.25) {$-$};
\fill[sea] (70.65,27.15) rectangle (74.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,29.25) {$+$};
\fill[sea] (75.15,27.15) rectangle (79.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,29.25) {$+$};
\fill[ochre] (79.65,27.15) rectangle (83.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,29.25) {$-$};
\fill[ochre] (84.15,27.15) rectangle (88.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,29.25) {$-$};
\fill[sea] (88.65,27.15) rectangle (92.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,29.25) {$+$};
\fill[sea] (57.15,31.65) rectangle (61.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (59.25,33.75) {$+$};
\fill[ochre] (61.65,31.65) rectangle (65.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (63.75,33.75) {$-$};
\fill[ochre] (66.15,31.65) rectangle (70.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (68.25,33.75) {$-$};
\fill[sea] (70.65,31.65) rectangle (74.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (72.75,33.75) {$+$};
\fill[ochre] (75.15,31.65) rectangle (79.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (77.25,33.75) {$-$};
\fill[sea] (79.65,31.65) rectangle (83.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (81.75,33.75) {$+$};
\fill[sea] (84.15,31.65) rectangle (88.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (86.25,33.75) {$+$};
\fill[ochre] (88.65,31.65) rectangle (92.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (90.75,33.75) {$-$};
\node at (75,40) {9 holes};
\fill[mist] (107.15,0.15) rectangle (111.35,4.35);
\fill[mist] (111.65,0.15) rectangle (115.85,4.35);
\fill[mist] (116.15,0.15) rectangle (120.35,4.35);
\fill[mist] (120.65,0.15) rectangle (124.85,4.35);
\fill[mist] (125.15,0.15) rectangle (129.35,4.35);
\fill[mist] (129.65,0.15) rectangle (133.85,4.35);
\fill[mist] (134.15,0.15) rectangle (138.35,4.35);
\fill[mist] (138.65,0.15) rectangle (142.85,4.35);
\fill[sea] (107.15,4.65) rectangle (111.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,6.75) {$+$};
\fill[sea] (111.65,4.65) rectangle (115.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,6.75) {$+$};
\fill[sea] (116.15,4.65) rectangle (120.35,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,6.75) {$+$};
\fill[sea] (120.65,4.65) rectangle (124.85,8.85);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,6.75) {$+$};
\fill[mist] (125.15,4.65) rectangle (129.35,8.85);
\fill[mist] (129.65,4.65) rectangle (133.85,8.85);
\fill[mist] (134.15,4.65) rectangle (138.35,8.85);
\fill[mist] (138.65,4.65) rectangle (142.85,8.85);
\fill[sea] (107.15,9.15) rectangle (111.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,11.25) {$+$};
\fill[sea] (111.65,9.15) rectangle (115.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,11.25) {$+$};
\fill[ochre] (116.15,9.15) rectangle (120.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,11.25) {$-$};
\fill[ochre] (120.65,9.15) rectangle (124.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,11.25) {$-$};
\fill[sea] (125.15,9.15) rectangle (129.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,11.25) {$+$};
\fill[sea] (129.65,9.15) rectangle (133.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,11.25) {$+$};
\fill[ochre] (134.15,9.15) rectangle (138.35,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,11.25) {$-$};
\fill[ochre] (138.65,9.15) rectangle (142.85,13.35);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,11.25) {$-$};
\fill[sea] (107.15,13.65) rectangle (111.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,15.75) {$+$};
\fill[sea] (111.65,13.65) rectangle (115.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,15.75) {$+$};
\fill[ochre] (116.15,13.65) rectangle (120.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,15.75) {$-$};
\fill[ochre] (120.65,13.65) rectangle (124.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,15.75) {$-$};
\fill[ochre] (125.15,13.65) rectangle (129.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,15.75) {$-$};
\fill[ochre] (129.65,13.65) rectangle (133.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,15.75) {$-$};
\fill[sea] (134.15,13.65) rectangle (138.35,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,15.75) {$+$};
\fill[sea] (138.65,13.65) rectangle (142.85,17.85);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,15.75) {$+$};
\fill[sea] (107.15,18.15) rectangle (111.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,20.25) {$+$};
\fill[ochre] (111.65,18.15) rectangle (115.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,20.25) {$-$};
\fill[sea] (116.15,18.15) rectangle (120.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,20.25) {$+$};
\fill[ochre] (120.65,18.15) rectangle (124.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,20.25) {$-$};
\fill[sea] (125.15,18.15) rectangle (129.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,20.25) {$+$};
\fill[ochre] (129.65,18.15) rectangle (133.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,20.25) {$-$};
\fill[sea] (134.15,18.15) rectangle (138.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,20.25) {$+$};
\fill[ochre] (138.65,18.15) rectangle (142.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,20.25) {$-$};
\fill[sea] (107.15,22.65) rectangle (111.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,24.75) {$+$};
\fill[ochre] (111.65,22.65) rectangle (115.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,24.75) {$-$};
\fill[sea] (116.15,22.65) rectangle (120.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,24.75) {$+$};
\fill[ochre] (120.65,22.65) rectangle (124.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,24.75) {$-$};
\fill[ochre] (125.15,22.65) rectangle (129.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,24.75) {$-$};
\fill[sea] (129.65,22.65) rectangle (133.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,24.75) {$+$};
\fill[ochre] (134.15,22.65) rectangle (138.35,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,24.75) {$-$};
\fill[sea] (138.65,22.65) rectangle (142.85,26.85);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,24.75) {$+$};
\fill[sea] (107.15,27.15) rectangle (111.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,29.25) {$+$};
\fill[ochre] (111.65,27.15) rectangle (115.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,29.25) {$-$};
\fill[ochre] (116.15,27.15) rectangle (120.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,29.25) {$-$};
\fill[sea] (120.65,27.15) rectangle (124.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,29.25) {$+$};
\fill[sea] (125.15,27.15) rectangle (129.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,29.25) {$+$};
\fill[ochre] (129.65,27.15) rectangle (133.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,29.25) {$-$};
\fill[ochre] (134.15,27.15) rectangle (138.35,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,29.25) {$-$};
\fill[sea] (138.65,27.15) rectangle (142.85,31.35);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,29.25) {$+$};
\fill[sea] (107.15,31.65) rectangle (111.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (109.25,33.75) {$+$};
\fill[ochre] (111.65,31.65) rectangle (115.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (113.75,33.75) {$-$};
\fill[ochre] (116.15,31.65) rectangle (120.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (118.25,33.75) {$-$};
\fill[sea] (120.65,31.65) rectangle (124.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (122.75,33.75) {$+$};
\fill[ochre] (125.15,31.65) rectangle (129.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (127.25,33.75) {$-$};
\fill[sea] (129.65,31.65) rectangle (133.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (131.75,33.75) {$+$};
\fill[sea] (134.15,31.65) rectangle (138.35,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (136.25,33.75) {$+$};
\fill[ochre] (138.65,31.65) rectangle (142.85,35.85);
\node[white,inner sep=0pt,font=\footnotesize] at (140.75,33.75) {$-$};
\node at (125,40) {12 holes};
\end{tikzpicture}
\caption{Three damaged matrices. On the left use 2 finished rows beginning with $++$ and $+-$. In the middle try the short job first. On the right even the best mathematician in the world will have to guess.}
\label{fig:holes}
\end{figure}

On the left of Figure~\ref{fig:holes} the 2 missing signs satisfy $x+y=2$ and $x-y=0$. In the middle, finishing the second row costs nothing and leaves one free sign in the first. Starting with the first row would have cost 2 free signs, since we have only 6 finished rows.

Taking a row with the fewest holes gives an algorithm and another proof of the bound in \cite{trade}.

\begin{prop}
Fewer than $N$ arbitrary erasures can be decoded uniquely in polynomial time whenever a completion exists. With exactly $N$ erasures there are at most $2$ completions, and this is sharp.
\end{prop}
\begin{proof}
For the chosen row $rk$ is at most the total number of holes. When this is less than $N$ the system determines the row. Repeat and check the final matrix, rejecting inconsistent systems or nonsigns along the way. With $N$ erasures guess one sign first. A whole missing row permits either sign of that row.
\end{proof}

We can in fact go a little further. All numbers of completions here refer to labelled matrices, so a change of row sign counts.

\begin{prop}
Suppose there is a Hadamard matrix of order $N$. With $b$ erasures the largest possible number of completions is
\[
 1,\qquad 2,\qquad 4
\]
on the successive intervals $[0,N)$, $[N,3N/2)$ and $[3N/2,5N/3)$.
\end{prop}
\begin{proof}
Any 2 answers differ in at least $N$ places. Among $s$ answers a single hole separates at most $[s^2/4]$ unordered pairs, by splitting the answers into the pluses and the minuses. Thus
\[
 b[s^2/4]\geq N\binom{s}{2}.
\]
Taking $s=3,5$ in any list containing this many answers gives the upper bounds.

Erase a row $u$, then the half of a second row $v$ where it differs from $u$. The choices $(\pm u,v)$ and $(\pm v,u)$ are all available. Further erasures cannot shorten the list, which proves sharpness.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.45,7.45);
\node[white,inner sep=0pt,font=\small] at (3.8,3.8) {$+$};
\fill[sea] (7.75,0.15) rectangle (15.05,7.45);
\node[white,inner sep=0pt,font=\small] at (11.4,3.8) {$+$};
\fill[sea] (15.35,0.15) rectangle (22.65,7.45);
\node[white,inner sep=0pt,font=\small] at (19,3.8) {$+$};
\fill[sea] (22.95,0.15) rectangle (30.25,7.45);
\node[white,inner sep=0pt,font=\small] at (26.6,3.8) {$+$};
\fill[sea] (30.55,0.15) rectangle (37.85,7.45);
\node[white,inner sep=0pt,font=\small] at (34.2,3.8) {$+$};
\fill[sea] (38.15,0.15) rectangle (45.45,7.45);
\node[white,inner sep=0pt,font=\small] at (41.8,3.8) {$+$};
\fill[sea] (45.75,0.15) rectangle (53.05,7.45);
\node[white,inner sep=0pt,font=\small] at (49.4,3.8) {$+$};
\fill[sea] (53.35,0.15) rectangle (60.65,7.45);
\node[white,inner sep=0pt,font=\small] at (57,3.8) {$+$};
\fill[sea] (0.15,7.75) rectangle (7.45,15.05);
\node[white,inner sep=0pt,font=\small] at (3.8,11.4) {$+$};
\fill[sea] (7.75,7.75) rectangle (15.05,15.05);
\node[white,inner sep=0pt,font=\small] at (11.4,11.4) {$+$};
\fill[sea] (15.35,7.75) rectangle (22.65,15.05);
\node[white,inner sep=0pt,font=\small] at (19,11.4) {$+$};
\fill[sea] (22.95,7.75) rectangle (30.25,15.05);
\node[white,inner sep=0pt,font=\small] at (26.6,11.4) {$+$};
\fill[ochre] (30.55,7.75) rectangle (37.85,15.05);
\node[white,inner sep=0pt,font=\small] at (34.2,11.4) {$-$};
\fill[ochre] (38.15,7.75) rectangle (45.45,15.05);
\node[white,inner sep=0pt,font=\small] at (41.8,11.4) {$-$};
\fill[ochre] (45.75,7.75) rectangle (53.05,15.05);
\node[white,inner sep=0pt,font=\small] at (49.4,11.4) {$-$};
\fill[ochre] (53.35,7.75) rectangle (60.65,15.05);
\node[white,inner sep=0pt,font=\small] at (57,11.4) {$-$};
\draw[berry,line width=1.2pt] (0,7.6) rectangle (30.4,15.2);
\fill[ochre] (78.15,0.15) rectangle (85.45,7.45);
\node[white,inner sep=0pt,font=\small] at (81.8,3.8) {$-$};
\fill[ochre] (85.75,0.15) rectangle (93.05,7.45);
\node[white,inner sep=0pt,font=\small] at (89.4,3.8) {$-$};
\fill[ochre] (93.35,0.15) rectangle (100.65,7.45);
\node[white,inner sep=0pt,font=\small] at (97,3.8) {$-$};
\fill[ochre] (100.95,0.15) rectangle (108.25,7.45);
\node[white,inner sep=0pt,font=\small] at (104.6,3.8) {$-$};
\fill[ochre] (108.55,0.15) rectangle (115.85,7.45);
\node[white,inner sep=0pt,font=\small] at (112.2,3.8) {$-$};
\fill[ochre] (116.15,0.15) rectangle (123.45,7.45);
\node[white,inner sep=0pt,font=\small] at (119.8,3.8) {$-$};
\fill[ochre] (123.75,0.15) rectangle (131.05,7.45);
\node[white,inner sep=0pt,font=\small] at (127.4,3.8) {$-$};
\fill[ochre] (131.35,0.15) rectangle (138.65,7.45);
\node[white,inner sep=0pt,font=\small] at (135,3.8) {$-$};
\fill[sea] (78.15,7.75) rectangle (85.45,15.05);
\node[white,inner sep=0pt,font=\small] at (81.8,11.4) {$+$};
\fill[sea] (85.75,7.75) rectangle (93.05,15.05);
\node[white,inner sep=0pt,font=\small] at (89.4,11.4) {$+$};
\fill[sea] (93.35,7.75) rectangle (100.65,15.05);
\node[white,inner sep=0pt,font=\small] at (97,11.4) {$+$};
\fill[sea] (100.95,7.75) rectangle (108.25,15.05);
\node[white,inner sep=0pt,font=\small] at (104.6,11.4) {$+$};
\fill[ochre] (108.55,7.75) rectangle (115.85,15.05);
\node[white,inner sep=0pt,font=\small] at (112.2,11.4) {$-$};
\fill[ochre] (116.15,7.75) rectangle (123.45,15.05);
\node[white,inner sep=0pt,font=\small] at (119.8,11.4) {$-$};
\fill[ochre] (123.75,7.75) rectangle (131.05,15.05);
\node[white,inner sep=0pt,font=\small] at (127.4,11.4) {$-$};
\fill[ochre] (131.35,7.75) rectangle (138.65,15.05);
\node[white,inner sep=0pt,font=\small] at (135,11.4) {$-$};
\draw[berry,line width=1.2pt] (78,7.6) rectangle (108.4,15.2);
\fill[sea] (0.15,22.15) rectangle (7.45,29.45);
\node[white,inner sep=0pt,font=\small] at (3.8,25.8) {$+$};
\fill[sea] (7.75,22.15) rectangle (15.05,29.45);
\node[white,inner sep=0pt,font=\small] at (11.4,25.8) {$+$};
\fill[sea] (15.35,22.15) rectangle (22.65,29.45);
\node[white,inner sep=0pt,font=\small] at (19,25.8) {$+$};
\fill[sea] (22.95,22.15) rectangle (30.25,29.45);
\node[white,inner sep=0pt,font=\small] at (26.6,25.8) {$+$};
\fill[ochre] (30.55,22.15) rectangle (37.85,29.45);
\node[white,inner sep=0pt,font=\small] at (34.2,25.8) {$-$};
\fill[ochre] (38.15,22.15) rectangle (45.45,29.45);
\node[white,inner sep=0pt,font=\small] at (41.8,25.8) {$-$};
\fill[ochre] (45.75,22.15) rectangle (53.05,29.45);
\node[white,inner sep=0pt,font=\small] at (49.4,25.8) {$-$};
\fill[ochre] (53.35,22.15) rectangle (60.65,29.45);
\node[white,inner sep=0pt,font=\small] at (57,25.8) {$-$};
\fill[sea] (0.15,29.75) rectangle (7.45,37.05);
\node[white,inner sep=0pt,font=\small] at (3.8,33.4) {$+$};
\fill[sea] (7.75,29.75) rectangle (15.05,37.05);
\node[white,inner sep=0pt,font=\small] at (11.4,33.4) {$+$};
\fill[sea] (15.35,29.75) rectangle (22.65,37.05);
\node[white,inner sep=0pt,font=\small] at (19,33.4) {$+$};
\fill[sea] (22.95,29.75) rectangle (30.25,37.05);
\node[white,inner sep=0pt,font=\small] at (26.6,33.4) {$+$};
\fill[sea] (30.55,29.75) rectangle (37.85,37.05);
\node[white,inner sep=0pt,font=\small] at (34.2,33.4) {$+$};
\fill[sea] (38.15,29.75) rectangle (45.45,37.05);
\node[white,inner sep=0pt,font=\small] at (41.8,33.4) {$+$};
\fill[sea] (45.75,29.75) rectangle (53.05,37.05);
\node[white,inner sep=0pt,font=\small] at (49.4,33.4) {$+$};
\fill[sea] (53.35,29.75) rectangle (60.65,37.05);
\node[white,inner sep=0pt,font=\small] at (57,33.4) {$+$};
\draw[berry,line width=1.2pt] (0,29.6) rectangle (30.4,37.2);
\fill[ochre] (78.15,22.15) rectangle (85.45,29.45);
\node[white,inner sep=0pt,font=\small] at (81.8,25.8) {$-$};
\fill[ochre] (85.75,22.15) rectangle (93.05,29.45);
\node[white,inner sep=0pt,font=\small] at (89.4,25.8) {$-$};
\fill[ochre] (93.35,22.15) rectangle (100.65,29.45);
\node[white,inner sep=0pt,font=\small] at (97,25.8) {$-$};
\fill[ochre] (100.95,22.15) rectangle (108.25,29.45);
\node[white,inner sep=0pt,font=\small] at (104.6,25.8) {$-$};
\fill[sea] (108.55,22.15) rectangle (115.85,29.45);
\node[white,inner sep=0pt,font=\small] at (112.2,25.8) {$+$};
\fill[sea] (116.15,22.15) rectangle (123.45,29.45);
\node[white,inner sep=0pt,font=\small] at (119.8,25.8) {$+$};
\fill[sea] (123.75,22.15) rectangle (131.05,29.45);
\node[white,inner sep=0pt,font=\small] at (127.4,25.8) {$+$};
\fill[sea] (131.35,22.15) rectangle (138.65,29.45);
\node[white,inner sep=0pt,font=\small] at (135,25.8) {$+$};
\fill[sea] (78.15,29.75) rectangle (85.45,37.05);
\node[white,inner sep=0pt,font=\small] at (81.8,33.4) {$+$};
\fill[sea] (85.75,29.75) rectangle (93.05,37.05);
\node[white,inner sep=0pt,font=\small] at (89.4,33.4) {$+$};
\fill[sea] (93.35,29.75) rectangle (100.65,37.05);
\node[white,inner sep=0pt,font=\small] at (97,33.4) {$+$};
\fill[sea] (100.95,29.75) rectangle (108.25,37.05);
\node[white,inner sep=0pt,font=\small] at (104.6,33.4) {$+$};
\fill[sea] (108.55,29.75) rectangle (115.85,37.05);
\node[white,inner sep=0pt,font=\small] at (112.2,33.4) {$+$};
\fill[sea] (116.15,29.75) rectangle (123.45,37.05);
\node[white,inner sep=0pt,font=\small] at (119.8,33.4) {$+$};
\fill[sea] (123.75,29.75) rectangle (131.05,37.05);
\node[white,inner sep=0pt,font=\small] at (127.4,33.4) {$+$};
\fill[sea] (131.35,29.75) rectangle (138.65,37.05);
\node[white,inner sep=0pt,font=\small] at (135,33.4) {$+$};
\draw[berry,line width=1.2pt] (78,29.6) rectangle (108.4,37.2);
\end{tikzpicture}
\caption{The 4 repairs of the board with 12 holes. In the first 2 rows only the signs inside the red boxes survived.}
\end{figure}

There are therefore 2 quite different ways of getting stuck with a damaged board. We can fail to reconstruct a uniquely determined sign. Or we can keep trying to reconstruct a sign which is simply no longer determined.

\medskip

Which diagonals can we lose? In Figure~\ref{fig:diagonal} all the positions look alike. If the first choice is correct, the rest of the diagonal follows by ordinary multiplication and addition.

\begin{figure}[!ht]
\centering
\scalebox{1.06}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[mist] (5.15,0.15) rectangle (14.85,9.85);
\fill[sea] (15.15,0.15) rectangle (24.85,9.85);
\node[white,inner sep=0pt,font=\small] at (20,5) {$+$};
\fill[sea] (25.15,0.15) rectangle (34.85,9.85);
\node[white,inner sep=0pt,font=\small] at (30,5) {$+$};
\fill[sea] (35.15,0.15) rectangle (44.85,9.85);
\node[white,inner sep=0pt,font=\small] at (40,5) {$+$};
\fill[ochre] (5.15,10.15) rectangle (14.85,19.85);
\node[white,inner sep=0pt,font=\small] at (10,15) {$-$};
\fill[mist] (15.15,10.15) rectangle (24.85,19.85);
\fill[sea] (25.15,10.15) rectangle (34.85,19.85);
\node[white,inner sep=0pt,font=\small] at (30,15) {$+$};
\fill[ochre] (35.15,10.15) rectangle (44.85,19.85);
\node[white,inner sep=0pt,font=\small] at (40,15) {$-$};
\fill[ochre] (5.15,20.15) rectangle (14.85,29.85);
\node[white,inner sep=0pt,font=\small] at (10,25) {$-$};
\fill[ochre] (15.15,20.15) rectangle (24.85,29.85);
\node[white,inner sep=0pt,font=\small] at (20,25) {$-$};
\fill[mist] (25.15,20.15) rectangle (34.85,29.85);
\fill[sea] (35.15,20.15) rectangle (44.85,29.85);
\node[white,inner sep=0pt,font=\small] at (40,25) {$+$};
\fill[ochre] (5.15,30.15) rectangle (14.85,39.85);
\node[white,inner sep=0pt,font=\small] at (10,35) {$-$};
\fill[sea] (15.15,30.15) rectangle (24.85,39.85);
\node[white,inner sep=0pt,font=\small] at (20,35) {$+$};
\fill[ochre] (25.15,30.15) rectangle (34.85,39.85);
\node[white,inner sep=0pt,font=\small] at (30,35) {$-$};
\fill[mist] (35.15,30.15) rectangle (44.85,39.85);
\node at (25,44) {Given};
\fill[sea] (55.15,0.15) rectangle (64.85,9.85);
\node[white,inner sep=0pt,font=\small] at (60,5) {$+$};
\fill[sea] (65.15,0.15) rectangle (74.85,9.85);
\node[white,inner sep=0pt,font=\small] at (70,5) {$+$};
\fill[sea] (75.15,0.15) rectangle (84.85,9.85);
\node[white,inner sep=0pt,font=\small] at (80,5) {$+$};
\fill[sea] (85.15,0.15) rectangle (94.85,9.85);
\node[white,inner sep=0pt,font=\small] at (90,5) {$+$};
\fill[ochre] (55.15,10.15) rectangle (64.85,19.85);
\node[white,inner sep=0pt,font=\small] at (60,15) {$-$};
\fill[sea] (65.15,10.15) rectangle (74.85,19.85);
\node[white,inner sep=0pt,font=\small] at (70,15) {$+$};
\fill[sea] (75.15,10.15) rectangle (84.85,19.85);
\node[white,inner sep=0pt,font=\small] at (80,15) {$+$};
\fill[ochre] (85.15,10.15) rectangle (94.85,19.85);
\node[white,inner sep=0pt,font=\small] at (90,15) {$-$};
\fill[ochre] (55.15,20.15) rectangle (64.85,29.85);
\node[white,inner sep=0pt,font=\small] at (60,25) {$-$};
\fill[ochre] (65.15,20.15) rectangle (74.85,29.85);
\node[white,inner sep=0pt,font=\small] at (70,25) {$-$};
\fill[sea] (75.15,20.15) rectangle (84.85,29.85);
\node[white,inner sep=0pt,font=\small] at (80,25) {$+$};
\fill[sea] (85.15,20.15) rectangle (94.85,29.85);
\node[white,inner sep=0pt,font=\small] at (90,25) {$+$};
\fill[ochre] (55.15,30.15) rectangle (64.85,39.85);
\node[white,inner sep=0pt,font=\small] at (60,35) {$-$};
\fill[sea] (65.15,30.15) rectangle (74.85,39.85);
\node[white,inner sep=0pt,font=\small] at (70,35) {$+$};
\fill[ochre] (75.15,30.15) rectangle (84.85,39.85);
\node[white,inner sep=0pt,font=\small] at (80,35) {$-$};
\fill[sea] (85.15,30.15) rectangle (94.85,39.85);
\node[white,inner sep=0pt,font=\small] at (90,35) {$+$};
\node at (75,44) {First answer};
\fill[ochre] (105.15,0.15) rectangle (114.85,9.85);
\node[white,inner sep=0pt,font=\small] at (110,5) {$-$};
\fill[sea] (115.15,0.15) rectangle (124.85,9.85);
\node[white,inner sep=0pt,font=\small] at (120,5) {$+$};
\fill[sea] (125.15,0.15) rectangle (134.85,9.85);
\node[white,inner sep=0pt,font=\small] at (130,5) {$+$};
\fill[sea] (135.15,0.15) rectangle (144.85,9.85);
\node[white,inner sep=0pt,font=\small] at (140,5) {$+$};
\fill[ochre] (105.15,10.15) rectangle (114.85,19.85);
\node[white,inner sep=0pt,font=\small] at (110,15) {$-$};
\fill[ochre] (115.15,10.15) rectangle (124.85,19.85);
\node[white,inner sep=0pt,font=\small] at (120,15) {$-$};
\fill[sea] (125.15,10.15) rectangle (134.85,19.85);
\node[white,inner sep=0pt,font=\small] at (130,15) {$+$};
\fill[ochre] (135.15,10.15) rectangle (144.85,19.85);
\node[white,inner sep=0pt,font=\small] at (140,15) {$-$};
\fill[ochre] (105.15,20.15) rectangle (114.85,29.85);
\node[white,inner sep=0pt,font=\small] at (110,25) {$-$};
\fill[ochre] (115.15,20.15) rectangle (124.85,29.85);
\node[white,inner sep=0pt,font=\small] at (120,25) {$-$};
\fill[ochre] (125.15,20.15) rectangle (134.85,29.85);
\node[white,inner sep=0pt,font=\small] at (130,25) {$-$};
\fill[sea] (135.15,20.15) rectangle (144.85,29.85);
\node[white,inner sep=0pt,font=\small] at (140,25) {$+$};
\fill[ochre] (105.15,30.15) rectangle (114.85,39.85);
\node[white,inner sep=0pt,font=\small] at (110,35) {$-$};
\fill[sea] (115.15,30.15) rectangle (124.85,39.85);
\node[white,inner sep=0pt,font=\small] at (120,35) {$+$};
\fill[ochre] (125.15,30.15) rectangle (134.85,39.85);
\node[white,inner sep=0pt,font=\small] at (130,35) {$-$};
\fill[ochre] (135.15,30.15) rectangle (144.85,39.85);
\node[white,inner sep=0pt,font=\small] at (140,35) {$-$};
\node at (125,44) {Second answer};
\end{tikzpicture}%
}
\caption{Off the diagonal we see opposite signs at reflected positions. The 2 answers differ at every blank place.}
\label{fig:diagonal}
\end{figure}

\begin{prop}
Suppose only the diagonal has been erased from a Hadamard matrix of order $N$. After multiplying rows by signs to make one completion have diagonal $I_N$, write this completion as $I_N+C$. There are $2$ completions precisely when $C^t=-C$, and otherwise just one.
\end{prop}
\begin{proof}
A second completion must differ in all $N$ positions by the erasure bound. Comparing the Gram matrices of $I_N+C$ and $-I_N+C$ gives the result, since their difference is $2(C+C^t)$.
\end{proof}

The algorithm does not need the row signs in advance. Try both values of the first diagonal entry. Orthogonality to the first row then determines each other diagonal entry by a single linear equation. Test the answers.

We now have to think about long lists. If each erased row can be put back with either sign, we have $2^c$ answers for $c$ missing rows. We could also permute these rows. There is considerably more freedom than this.

Whenever the 2 factors exist take $H_c\otimes H_s$ and erase the $c$ rows using a given row of $H_s$. We can put any Hadamard matrix of order $c$ in place of $H_c$ on this group. Thus $h_c$ is a lower bound for the largest list at $N=cs$.

For example, Stepaniants \cite{step} gives $h_{2m}\geq (2m-1)!!\,h_m^2$. Pair up the $2m$ row positions, order the pairs by their smaller members, and put $(A_i,B_i),(A_i,-B_i)$ in pair $i$ using 2 Hadamard matrices $A,B$ of order $m$. The identical left halves recover the matching. Iteration using $(2m-1)!!\geq m!$ gives $\log h_c\geq \mathrm{const}\cdot c(\log c)^2$ along powers of 2. Thus simply counting signed permutations of missing rows would underestimate the number of answers.

\medskip

Our next task is to get an upper bound which does not even mention $N$. The example with 9 holes suggests giving some priority to the short jobs. We will let the rows themselves decide when it is their turn.

Let $k_i$ be the number of holes in row $i$ and put $x_i=k_i/N$. We keep all finished rows. Choose the next unfinished row with probability proportional to $1/x_i$, and repeat, drawing without replacement. This rule knows where the holes are, but knows none of their signs.

Go back to the board with 9 holes in Figure~\ref{fig:holes}. The short job wins with probability $8/9$. In that case the 2 rows together cost one free sign. If the long job wins we pay 2 signs and the last hole is forced. Thus we pay $(8/9)\cdot1+(1/9)\cdot2=10/9$ bits on average for the 9 signs. Let us do the accounts in general.

\begin{figure}[!ht]
\centering
\scalebox{1.04}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (5.85,5.85);
\fill[sea] (6.15,0.15) rectangle (11.85,5.85);
\fill[sea] (12.15,0.15) rectangle (17.85,5.85);
\fill[sea] (18.15,0.15) rectangle (23.85,5.85);
\fill[sea] (24.15,0.15) rectangle (29.85,5.85);
\fill[sea] (30.15,0.15) rectangle (35.85,5.85);
\fill[sea] (36.15,0.15) rectangle (41.85,5.85);
\fill[sea] (42.15,0.15) rectangle (47.85,5.85);
\node at (65,3) {$8$ holes};
\fill[sea] (83,1) rectangle (90.5,5);
\node[right] at (92.5,3) {$1$};
\fill[fern] (0.15,8.15) rectangle (5.85,13.85);
\fill[fern] (6.15,8.15) rectangle (11.85,13.85);
\fill[fern] (12.15,8.15) rectangle (17.85,13.85);
\fill[fern] (18.15,8.15) rectangle (23.85,13.85);
\fill[mist] (24.15,8.15) rectangle (29.85,13.85);
\fill[mist] (30.15,8.15) rectangle (35.85,13.85);
\fill[mist] (36.15,8.15) rectangle (41.85,13.85);
\fill[mist] (42.15,8.15) rectangle (47.85,13.85);
\node at (65,11) {$4$ holes};
\fill[fern] (83,9) rectangle (98,13);
\node[right] at (100,11) {$2$};
\fill[ochre] (0.15,16.15) rectangle (5.85,21.85);
\fill[ochre] (6.15,16.15) rectangle (11.85,21.85);
\fill[mist] (12.15,16.15) rectangle (17.85,21.85);
\fill[mist] (18.15,16.15) rectangle (23.85,21.85);
\fill[mist] (24.15,16.15) rectangle (29.85,21.85);
\fill[mist] (30.15,16.15) rectangle (35.85,21.85);
\fill[mist] (36.15,16.15) rectangle (41.85,21.85);
\fill[mist] (42.15,16.15) rectangle (47.85,21.85);
\node at (65,19) {$2$ holes};
\fill[ochre] (83,17) rectangle (113,21);
\node[right] at (115,19) {$4$};
\fill[berry] (0.15,24.15) rectangle (5.85,29.85);
\fill[mist] (6.15,24.15) rectangle (11.85,29.85);
\fill[mist] (12.15,24.15) rectangle (17.85,29.85);
\fill[mist] (18.15,24.15) rectangle (23.85,29.85);
\fill[mist] (24.15,24.15) rectangle (29.85,29.85);
\fill[mist] (30.15,24.15) rectangle (35.85,29.85);
\fill[mist] (36.15,24.15) rectangle (41.85,29.85);
\fill[mist] (42.15,24.15) rectangle (47.85,29.85);
\node at (65,27) {$1$ hole};
\fill[berry] (83,25) rectangle (143,29);
\node[right] at (145,27) {$8$};
\end{tikzpicture}%
}
\caption{A lottery at order 8. On the left we show the holes in color, on the right the number of tickets. A single hole gives a row 8 tickets against one for a missing row.}
\end{figure}

\begin{thm}
With at most $cN$ holes the number of Hadamard completions is at most $2^{2c^2}$, for every $c\geq1$.
\end{thm}
\begin{proof}
Fix a true completion $H$. Upon visiting a row, pay one bit for each free coordinate in the linear system against the earlier rows. These bits specify the row by elimination. We show that the expected total bill for $H$ is at most $2c^2$.

Write the positive $x_j$ in decreasing order $y_1\geq\ldots\geq y_b$, and let $a_m=m/(\sum_{j\leq m}1/y_j)$ be the harmonic mean of the first $m$. Watch a particular row $i$ with $x_i=x>0$ while it waits. Let $P$ project onto the vectors supported on its holes and orthogonal to the rows already dealt with. If $d$ is the rank of $P$, we have
\[
 \sum_j\|PH_j^t\|^2=Nd,\qquad \|PH_j^t\|^2\leq Nx .
\]
Thus at least $m=\lceil d/x\rceil$ rows still in the lottery would lower $d$ if revealed. The level $d>0$ ends when one of them is drawn or $i$ itself is drawn. Other draws leave $P$ unchanged. The chance that $i$ wins this race, conditional on reaching the level, is at most
\[
 \frac{1/x}{\sum_{j\leq m}1/y_j}.
\]
Indeed the relative ticket counts of the contenders stay the same while other rows are being drawn. Multiplying by $d$ bounds our expected payment at this level by $a_m$.

The sequence $a_m$ decreases. Summing over levels, and comparing right endpoints with areas, gives
\[
 E(\text{bill for row }i)\leq\sum_{d=1}^{k_i}a_{\lceil d/x\rceil}
 \leq x\sum_{m=1}^b a_m .
\]
We put $a_m=0$ beyond the end of the list.

\begin{figure}[!ht]
\centering
\scalebox{1.04}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea!17] (0,0) rectangle (29,32);
\draw[sea,very thick] (0,0)--(29,0);
\node at (14.5,36) {$1$};
\fill[sea!17] (29,10.667) rectangle (58,32);
\draw[sea,very thick] (29,10.667)--(58,10.667);
\node at (43.5,36) {$2$};
\fill[ochre!42] (0,10.667) rectangle (58,32);
\fill[ochre] (58,10.667) circle[radius=1.1mm];
\fill[sea!17] (58,18.286) rectangle (87,32);
\draw[sea,very thick] (58,18.286)--(87,18.286);
\node at (72.5,36) {$3$};
\fill[sea!17] (87,23.467) rectangle (116,32);
\draw[sea,very thick] (87,23.467)--(116,23.467);
\node at (101.5,36) {$4$};
\fill[ochre!42] (58,23.467) rectangle (116,32);
\fill[ochre] (116,23.467) circle[radius=1.1mm];
\draw[ink] (0,32)--(118,32);
\node at (-4,0) {$1$};
\node at (-4,32) {$0$};
\end{tikzpicture}%
}
\caption{For the preceding lottery the harmonic means are $1,2/3,3/7,4/15$. At $x=1/2$ we take every second value. Twice this sum is the orange area, which fits under the staircase.}
\end{figure}

We claim that the sum of these harmonic means is at most twice the sum of the $y_j$. Indeed, Cauchy--Schwarz applied to $1+3+\ldots+(2m-1)=m^2$ gives
\[
 a_m\leq m^{-3}\sum_{j\leq m}(2j-1)^2y_j .
\]
Now $\sum_{m\geq j}m^{-3}\leq\int_{j-1/2}^\infty t^{-3}\,dt=2/(2j-1)^2$ by convexity. Summing first over $m$ proves the claim. Summing the bills over $i$ gives at most $2(\sum x_i)^2\leq2c^2$ in expectation.

How can an average bill give an upper bound on the number of matrices? Imagine tossing a fair coin each time we have to pay a bit. A matrix costing 3 bits is reached with probability $1/8$, even if the 3 coins come at quite different stages. A cheap matrix uses up a large share of the total probability available.

Finally let there be $L>0$ answers. Some order has average bill at most $2c^2$ over these answers. For that fixed order the strings of bits form a prefix code, since the next system is known from the preceding bits. If $b_H$ denotes the bill, we get
\[
 L\,2^{-2c^2}\leq\sum_H2^{-b_H}\leq1
\]
by convexity and by counting disjoint branches of the binary tree.
\end{proof}

This proves a bound on the number of answers, with a much smaller exponent than we would get by recording every missing sign. Can we improve it to $2^{O(c^2/\log(2c))}$, as in the count of full matrices?

\medskip

Can we keep the power of $N$ in the running time independent of $c$? We can. The trick is to try a short list of row orders. Each solution only needs one good order, and these orders can be different.

\begin{prop}
With at most $cN$ holes, $c\geq1$, all completions can be listed deterministically in time $2^{20c^2}N^{O(1)}$, with an absolute exponent of $N$.
\end{prop}
\begin{proof}
Put $x_j=k_j/N$, where $k_j$ counts the holes in row $j$. Keep the finished rows and visit the others in order of increasing $T_j=x_j U_j$, breaking ties by index. The $U_j$ are uniform on the grid $0,1/M,\ldots,(M-1)/M$, where $N\leq M<2N$ is a power of 2. We need independence only for any 5 of them. Indeed, take a random polynomial of degree at most 4 over the field of order $M$, evaluate it at $N$ distinct points and identify the field with the grid by any bijection. Interpolation gives the independence, and we have only $M^5$ orders to try, counting repetitions.

\begin{figure}[!ht]
\centering
\scalebox{1.155}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\node[left] at (-3,0) {$1$ hole};
\fill[ochre] (0,0) circle[radius=1.3mm];
\fill[ochre] (2,0) circle[radius=1.3mm];
\fill[ochre] (4,0) circle[radius=1.3mm];
\fill[ochre] (6,0) circle[radius=1.3mm];
\fill[ochre] (8,0) circle[radius=1.3mm];
\fill[ochre] (10,0) circle[radius=1.3mm];
\fill[sea] (12,0) circle[radius=1.3mm];
\fill[sea] (14,0) circle[radius=1.3mm];
\node[left] at (-3,9) {$2$ holes};
\fill[ochre] (0,9) circle[radius=1.3mm];
\fill[ochre] (4,9) circle[radius=1.3mm];
\fill[ochre] (8,9) circle[radius=1.3mm];
\fill[sea] (12,9) circle[radius=1.3mm];
\fill[sea] (16,9) circle[radius=1.3mm];
\fill[sea] (20,9) circle[radius=1.3mm];
\fill[sea] (24,9) circle[radius=1.3mm];
\fill[sea] (28,9) circle[radius=1.3mm];
\node[left] at (-3,18) {$4$ holes};
\fill[ochre] (0,18) circle[radius=1.3mm];
\fill[ochre] (8,18) circle[radius=1.3mm];
\fill[sea] (16,18) circle[radius=1.3mm];
\fill[sea] (24,18) circle[radius=1.3mm];
\fill[sea] (32,18) circle[radius=1.3mm];
\fill[sea] (40,18) circle[radius=1.3mm];
\fill[sea] (48,18) circle[radius=1.3mm];
\fill[sea] (56,18) circle[radius=1.3mm];
\node[left] at (-3,27) {$8$ holes};
\fill[ochre] (0,27) circle[radius=1.3mm];
\fill[sea] (16,27) circle[radius=1.3mm];
\fill[sea] (32,27) circle[radius=1.3mm];
\fill[sea] (48,27) circle[radius=1.3mm];
\fill[sea] (64,27) circle[radius=1.3mm];
\fill[sea] (80,27) circle[radius=1.3mm];
\fill[sea] (96,27) circle[radius=1.3mm];
\fill[sea] (112,27) circle[radius=1.3mm];
\draw[berry,thick,dashed] (12,-4)--(12,32);
\node[berry] at (12,37) {$t$};
\end{tikzpicture}%
}
\caption{The possible starting times for $N=M=8$, with an example of a cutoff $t$. The orange dots are strictly earlier. For equally spaced dots starting at 0, the proportion before the cutoff is at least the fraction of the interval covered.}
\end{figure}

Fix a completion $H$. For row $i$ with holes in $J$, put $x=x_i>0$ and condition on $T_i=t$. Restrict the rows of $H/\sqrt N$ to $J$, writing them as column vectors $v_j$. Put $B_j=v_jv_j^t$. We have
\[
 \sum_j B_j=I,\qquad Tr(B_j)=x,\qquad B_j^2=x B_j .
\]
Let $Q$ project onto the common kernel of the $B_j$ for finished rows and for $T_j<t$. Its rank $d$ bounds the nullity at our visit, since we ignored ties.

Set aside row $i$ and all $j$ with $xx_j>t$, and let $A$ be the sum of their $B_j$. For the other rows let $I_j$ indicate that we used row $j$ in defining $Q$, and write $p_j$ for its conditional mean. Finished rows have $p_j=1$, and otherwise $p_j\geq\min(t/x_j,1)>0$. With sums over these other rows put
\[
 Z=\sum_j (I_j/p_j-1)B_j .
\]
Thus $Q(I-A+Z)=0$. Taking traces and using $4|z|\leq 3+z^4$ on the eigenvalues of $Z$ gives $d\leq4Tr(A)+Tr(Z^4)$.

Here is why we use 5 independent evaluations. One is for fixing the time of our row. The remaining 4 are just enough to expand the fourth power.

\begin{figure}[!ht]
\centering
\scalebox{1.065}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\node at (0,0) {$jjjj$};
\fill[ochre] (-9,7) circle[radius=2.4mm];
\fill[ochre] (-3,7) circle[radius=2.4mm];
\fill[ochre] (3,7) circle[radius=2.4mm];
\fill[ochre] (9,7) circle[radius=2.4mm];
\node[ink] at (0,15) {survives};
\node at (30,0) {$jjll$};
\fill[ochre] (21,7) circle[radius=2.4mm];
\fill[ochre] (27,7) circle[radius=2.4mm];
\fill[sea] (33,7) circle[radius=2.4mm];
\fill[sea] (39,7) circle[radius=2.4mm];
\node[ink] at (30,15) {survives};
\node at (60,0) {$jljl$};
\fill[ochre] (51,7) circle[radius=2.4mm];
\fill[sea] (57,7) circle[radius=2.4mm];
\fill[ochre] (63,7) circle[radius=2.4mm];
\fill[sea] (69,7) circle[radius=2.4mm];
\node[ink] at (60,15) {survives};
\node at (90,0) {$jllj$};
\fill[ochre] (81,7) circle[radius=2.4mm];
\fill[sea] (87,7) circle[radius=2.4mm];
\fill[sea] (93,7) circle[radius=2.4mm];
\fill[ochre] (99,7) circle[radius=2.4mm];
\node[ink] at (90,15) {survives};
\node at (120,0) {$jjjl$};
\fill[ochre] (111,7) circle[radius=2.4mm];
\fill[ochre] (117,7) circle[radius=2.4mm];
\fill[ochre] (123,7) circle[radius=2.4mm];
\fill[sea] (129,7) circle[radius=2.4mm];
\node[berry] at (120,15) {$0$};
\end{tikzpicture}%
}
\caption{Terms in the fourth power. Any index appearing once gives zero after averaging. The 3 middle patterns also occur with the colors interchanged.}
\label{fig:pairings}
\end{figure}

For instance, the order $j,l,j,l$ gives a trace $(v_j^t v_l)^4$, while $j,j,l,l$ gives $x^2(v_j^t v_l)^2$. The former is no larger, since both vectors have squared length $x$. This is why the 3 pairings in Figure~\ref{fig:pairings} can be estimated together.

After conditioning we still have independence in fours. In the fourth moment only single indices and pairs of doubled indices survive. The centered coefficients have second and fourth moments at most $1/p_j$ and $1/p_j^3$. For a pair every trace is at most $Tr(B_j^2 B_l^2)=x^2 Tr(B_j B_l)$ by Cauchy--Schwarz. Hence, omitting deterministic terms,
\[
 E(Tr(Z^4)\mid T_i=t)
 \leq x^4\sum_j p_j^{-3}+3x^3\sum_j p_j^{-2}
 \leq 4x^3\sum_j (x_j/t)^2 .
\]
Indeed use $2/(p_jp_l)\leq p_j^{-2}+p_l^{-2}$ and $\sum_l Tr(B_jB_l)=x$ over all rows. The last sum is empty at $t=0$.

Finally for $x_j>0$ put $a=xx_j$, so the grid spacing $h=x/M$ is at most $a$. We have $P(T_i<a)\leq2x_j$, and comparison with an integral gives
\[
 \frac1M\sum_{t\geq a}t^{-2}\leq\frac1M\left(a^{-2}+(ha)^{-1}\right)\leq\frac2{xa}.
\]
Thus, on putting back the rows which were set aside, we have
\[
 E(Tr(A))\leq x+2x\sum_j x_j,\qquad
 E(Tr(Z^4))\leq 4x^3\sum_{x_j>0} x_j^2\frac{2}{x^2x_j}.
\]
It follows that $E(d)\leq4x+8cx+8cx$. Summing over $i$, some order costs at most $20c^2$ in total nullity along $H$. Try every order, branching on the free signs and pruning as soon as the cost would exceed this bound. Each order has at most $2^{20c^2}$ paths at each depth, and every solution survives somewhere. Exact elimination, checking and removing repetitions take polynomial work per path.
\end{proof}

In the last estimate the term $4x$ pays for row $i$ itself. The first $8cx$ pays for rows set aside because of their long intervals, and the second pays for the fourth moment.

There is a pleasant distinction here. In the counting argument we found one order which is good on average for all the answers. In the listing argument we let each answer pick its own favorite order from a polynomial list. For actual small boards Gaussian elimination often does the whole job without any lottery at all.

\section{Changing signs}

Let us give ourselves the right to make mistakes and correct them. For the rows of a sign matrix $Y$ put
\[
 G=YY^t-NI_N,\qquad L(Y)=\sum_{ij}|G_{ij}|,\qquad E(Y)=\|G\|_F^2=\sum_{ij}G_{ij}^2 .
\]
For columns we use $L(Y^t),E(Y^t)$. By taking traces we have $E(Y^t)=E(Y)$, and for the absolute error we will specify the side.

Suksmono \cite{sa} fixes $C_1=\mathbf1$ and takes the remaining columns $C_a$ random and balanced at initialization. Every Hadamard equivalence class admits this normalization. Write $H=[C_1\ \ldots\ C_N]$, $g_{ab}=\langle C_a,C_b\rangle$ and let $A(H)=\sum_{a<b}|g_{ab}|$. Its zeros are exactly the Hadamard matrices in this space.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (7.65,7.65);
\node[white,inner sep=0pt,font=\small] at (3.9,3.9) {$+$};
\fill[sea] (7.95,0.15) rectangle (15.45,7.65);
\node[white,inner sep=0pt,font=\small] at (11.7,3.9) {$+$};
\fill[ochre] (15.75,0.15) rectangle (23.25,7.65);
\node[white,inner sep=0pt,font=\small] at (19.5,3.9) {$-$};
\fill[ochre] (23.55,0.15) rectangle (31.05,7.65);
\node[white,inner sep=0pt,font=\small] at (27.3,3.9) {$-$};
\fill[sea] (31.35,0.15) rectangle (38.85,7.65);
\node[white,inner sep=0pt,font=\small] at (35.1,3.9) {$+$};
\fill[ochre] (39.15,0.15) rectangle (46.65,7.65);
\node[white,inner sep=0pt,font=\small] at (42.9,3.9) {$-$};
\fill[sea] (46.95,0.15) rectangle (54.45,7.65);
\node[white,inner sep=0pt,font=\small] at (50.7,3.9) {$+$};
\fill[ochre] (54.75,0.15) rectangle (62.25,7.65);
\node[white,inner sep=0pt,font=\small] at (58.5,3.9) {$-$};
\fill[sea] (81.15,0.15) rectangle (88.65,7.65);
\node[white,inner sep=0pt,font=\small] at (84.9,3.9) {$+$};
\fill[ochre] (88.95,0.15) rectangle (96.45,7.65);
\node[white,inner sep=0pt,font=\small] at (92.7,3.9) {$-$};
\fill[ochre] (96.75,0.15) rectangle (104.25,7.65);
\node[white,inner sep=0pt,font=\small] at (100.5,3.9) {$-$};
\fill[sea] (104.55,0.15) rectangle (112.05,7.65);
\node[white,inner sep=0pt,font=\small] at (108.3,3.9) {$+$};
\fill[sea] (112.35,0.15) rectangle (119.85,7.65);
\node[white,inner sep=0pt,font=\small] at (116.1,3.9) {$+$};
\fill[ochre] (120.15,0.15) rectangle (127.65,7.65);
\node[white,inner sep=0pt,font=\small] at (123.9,3.9) {$-$};
\fill[sea] (127.95,0.15) rectangle (135.45,7.65);
\node[white,inner sep=0pt,font=\small] at (131.7,3.9) {$+$};
\fill[ochre] (135.75,0.15) rectangle (143.25,7.65);
\node[white,inner sep=0pt,font=\small] at (139.5,3.9) {$-$};
\draw[sea,thick,->,>=stealth] (66,4)--(77,4);
\draw[berry,line width=1.2pt] (7.8,0) rectangle (15.6,7.8);
\draw[berry,line width=1.2pt] (23.4,0) rectangle (31.2,7.8);
\draw[berry,line width=1.2pt] (88.8,0) rectangle (96.6,7.8);
\draw[berry,line width=1.2pt] (104.4,0) rectangle (112.2,7.8);
\draw[berry,thick,<->,>=stealth] (11.7,9)--(11.7,15)--(27.3,15)--(27.3,9);
\node at (112,15) {$4$ pluses, $4$ minuses};
\end{tikzpicture}
\caption{A column written horizontally. Exchange signs 2 and 4. We can decline all offers to move a single spin, since the columns must stay balanced.}
\end{figure}

\begin{prop}
Exchange two opposite entries in positions $i,j$ of column $a$ and put $\eta=C_a(j)-C_a(i)$. The resulting matrix $H'$ has the same column sums, and its energy increment is
\[
A(H')-A(H)=\sum_{b\ne a}\bigl(|g_{ab}+\eta(C_b(i)-C_b(j))|-|g_{ab}|\bigr).
\]
Thus only correlations involving the changed column enter the acceptance test.
\end{prop}
\begin{proof}
The new column is $C_a+\eta(e_i-e_j)$. Taking its scalar products with $C_b$ gives the formula, since every pair avoiding $a$ has kept its previous scalar product.
\end{proof}

In Suksmono's pseudocode a strict improvement is accepted. Any other move is accepted when a uniform random number exceeds the scheduled threshold $p_T(t)$, increasing from $1/2$ to $1$. Table 1 of \cite{sa} gives the following instance counts.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Order $N$ & 8 & 12 & 16 & 20\\
\midrule
Iterations to a solution & 4,637 & 69,900 & 1,551,886 & 29,548,458\\
Reported MaxIter & 64,000 & 144,000 & 2,560,000 & 40,000,000\\
\bottomrule
\end{tabular}
\end{center}
A success probability would also require the unsuccessful trials. Suksmono and Minato \cite{quantum} use a squared-correlation spin Hamiltonian for quantum annealing. The expansion of $g_{ab}^2$ has terms of degree 4 in the signs, which require a reduction on hardware supporting only pair interactions.

Balogh and Ruiz \cite{balogh} use balanced columns with crossover between parents and mutations within columns. An offspring $[U\ V]$ inheriting blocks from different parents retains $U^tU$ and $V^tV$, while the cross term $U^tV$ has to be scored. In an order-20 run the parents became identical at positive energy. Crossover alone then reproduces the same matrix. They compare the running times for two scores, here divided by 2, namely $\sum_{a<b}|g_{ab}|$ and $\sum_{a<b}\mathbf1_{\{g_{ab}\ne0\}}$.

\medskip

The coordinate-exchange method of Meyer and Nachtsheim \cite{meyer} for optimal experimental designs specializes to increasing $\det(H^tH)$ by a change of sign.

\begin{prop}
For a nonsingular sign matrix $H$, flipping $H_{ij}$ increases $|\det H|$ exactly when
\[
|1-2H_{ij}(H^{-1})_{ji}|>1.
\]
The global upper bound $N^{N/2}$ is attained exactly at a Hadamard matrix.
\end{prop}
\begin{proof}
The flip replaces $H$ by $H-2H_{ij}e_i e_j^t$. The rank-one determinant formula gives the displayed factor in absolute value. Hadamard's inequality bounds the volume of the row parallelepiped by the product of its edge lengths, $(\sqrt N)^N$, with equality precisely for orthogonal edges.
\end{proof}

\medskip

A continuous version is to maximize the sum of absolute values over $O_N$. Cauchy--Schwarz gives $\sum_{ij}|U_{ij}|\leq N\sqrt N$, with equality precisely at $U=H/\sqrt N$. The maximum is the same on $SO_N$ since we can change a row sign. In the hard matrix model Dong, Elser, Gyawali, Jee, Kent-Dobias, Mandaiya, Renz and Su \cite{glass} observe glassy behavior upon cooling on this group. For the theory of almost Hadamard matrices see \cite{almost}.

\begin{prop}
For a real matrix $Y=U\Sigma V^t$ in singular value form, a nearest point of $\sqrt N O_N$ in Frobenius norm is $\sqrt N UV^t$. A nearest sign matrix is obtained by taking entrywise signs, with either choice at zero.
\end{prop}
\begin{proof}
For the first assertion we must maximize $Tr(Q^tY)$ on $O_N$. Each diagonal entry of $U^tQV$ is at most 1, so the trace is at most $Tr(\Sigma)$, achieved at $Q=UV^t$. The second minimization separates over the entries.
\end{proof}

Denote these projections by $P_O,P_S$. Alternating projections on signs use $Y\to P_SP_OY$. With the Douglas--Rachford method studied for matrix completion by Arag\'on Artacho, Borwein and Tam \cite{dr}, one can instead iterate
\[
 Z\ \to\ Z+P_O(2P_SZ-Z)-P_SZ.
\]
At a fixed point $P_SZ$ belongs to both sets. Thus a wrong fixed point of alternating projections need not stop the reflection algorithm.

\begin{figure}[!ht]
\centering
\scalebox{1.1}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[ochre] (0.15,0.15) rectangle (7.35,7.35);
\node[white,inner sep=0pt,font=\small] at (3.75,3.75) {$-$};
\fill[sea] (7.65,0.15) rectangle (14.85,7.35);
\node[white,inner sep=0pt,font=\small] at (11.25,3.75) {$+$};
\fill[sea] (15.15,0.15) rectangle (22.35,7.35);
\node[white,inner sep=0pt,font=\small] at (18.75,3.75) {$+$};
\fill[sea] (22.65,0.15) rectangle (29.85,7.35);
\node[white,inner sep=0pt,font=\small] at (26.25,3.75) {$+$};
\fill[sea] (30.15,0.15) rectangle (37.35,7.35);
\node[white,inner sep=0pt,font=\small] at (33.75,3.75) {$+$};
\fill[sea] (0.15,7.65) rectangle (7.35,14.85);
\node[white,inner sep=0pt,font=\small] at (3.75,11.25) {$+$};
\fill[ochre] (7.65,7.65) rectangle (14.85,14.85);
\node[white,inner sep=0pt,font=\small] at (11.25,11.25) {$-$};
\fill[sea] (15.15,7.65) rectangle (22.35,14.85);
\node[white,inner sep=0pt,font=\small] at (18.75,11.25) {$+$};
\fill[sea] (22.65,7.65) rectangle (29.85,14.85);
\node[white,inner sep=0pt,font=\small] at (26.25,11.25) {$+$};
\fill[sea] (30.15,7.65) rectangle (37.35,14.85);
\node[white,inner sep=0pt,font=\small] at (33.75,11.25) {$+$};
\fill[sea] (0.15,15.15) rectangle (7.35,22.35);
\node[white,inner sep=0pt,font=\small] at (3.75,18.75) {$+$};
\fill[sea] (7.65,15.15) rectangle (14.85,22.35);
\node[white,inner sep=0pt,font=\small] at (11.25,18.75) {$+$};
\fill[ochre] (15.15,15.15) rectangle (22.35,22.35);
\node[white,inner sep=0pt,font=\small] at (18.75,18.75) {$-$};
\fill[sea] (22.65,15.15) rectangle (29.85,22.35);
\node[white,inner sep=0pt,font=\small] at (26.25,18.75) {$+$};
\fill[sea] (30.15,15.15) rectangle (37.35,22.35);
\node[white,inner sep=0pt,font=\small] at (33.75,18.75) {$+$};
\fill[sea] (0.15,22.65) rectangle (7.35,29.85);
\node[white,inner sep=0pt,font=\small] at (3.75,26.25) {$+$};
\fill[sea] (7.65,22.65) rectangle (14.85,29.85);
\node[white,inner sep=0pt,font=\small] at (11.25,26.25) {$+$};
\fill[sea] (15.15,22.65) rectangle (22.35,29.85);
\node[white,inner sep=0pt,font=\small] at (18.75,26.25) {$+$};
\fill[ochre] (22.65,22.65) rectangle (29.85,29.85);
\node[white,inner sep=0pt,font=\small] at (26.25,26.25) {$-$};
\fill[sea] (30.15,22.65) rectangle (37.35,29.85);
\node[white,inner sep=0pt,font=\small] at (33.75,26.25) {$+$};
\fill[sea] (0.15,30.15) rectangle (7.35,37.35);
\node[white,inner sep=0pt,font=\small] at (3.75,33.75) {$+$};
\fill[sea] (7.65,30.15) rectangle (14.85,37.35);
\node[white,inner sep=0pt,font=\small] at (11.25,33.75) {$+$};
\fill[sea] (15.15,30.15) rectangle (22.35,37.35);
\node[white,inner sep=0pt,font=\small] at (18.75,33.75) {$+$};
\fill[sea] (22.65,30.15) rectangle (29.85,37.35);
\node[white,inner sep=0pt,font=\small] at (26.25,33.75) {$+$};
\fill[ochre] (30.15,30.15) rectangle (37.35,37.35);
\node[white,inner sep=0pt,font=\small] at (33.75,33.75) {$-$};
\draw[sea,thick,->,>=stealth] (42,19)--(65,19);
\node at (53,12) {polar};
\fill[ochre] (70.15,0.15) rectangle (77.35,7.35);
\fill[sea!50] (77.65,0.15) rectangle (84.85,7.35);
\fill[sea!50] (85.15,0.15) rectangle (92.35,7.35);
\fill[sea!50] (92.65,0.15) rectangle (99.85,7.35);
\fill[sea!50] (100.15,0.15) rectangle (107.35,7.35);
\fill[sea!50] (70.15,7.65) rectangle (77.35,14.85);
\fill[ochre] (77.65,7.65) rectangle (84.85,14.85);
\fill[sea!50] (85.15,7.65) rectangle (92.35,14.85);
\fill[sea!50] (92.65,7.65) rectangle (99.85,14.85);
\fill[sea!50] (100.15,7.65) rectangle (107.35,14.85);
\fill[sea!50] (70.15,15.15) rectangle (77.35,22.35);
\fill[sea!50] (77.65,15.15) rectangle (84.85,22.35);
\fill[ochre] (85.15,15.15) rectangle (92.35,22.35);
\fill[sea!50] (92.65,15.15) rectangle (99.85,22.35);
\fill[sea!50] (100.15,15.15) rectangle (107.35,22.35);
\fill[sea!50] (70.15,22.65) rectangle (77.35,29.85);
\fill[sea!50] (77.65,22.65) rectangle (84.85,29.85);
\fill[sea!50] (85.15,22.65) rectangle (92.35,29.85);
\fill[ochre] (92.65,22.65) rectangle (99.85,29.85);
\fill[sea!50] (100.15,22.65) rectangle (107.35,29.85);
\fill[sea!50] (70.15,30.15) rectangle (77.35,37.35);
\fill[sea!50] (77.65,30.15) rectangle (84.85,37.35);
\fill[sea!50] (85.15,30.15) rectangle (92.35,37.35);
\fill[sea!50] (92.65,30.15) rectangle (99.85,37.35);
\fill[ochre] (100.15,30.15) rectangle (107.35,37.35);
\node[sea] at (128,12) {$2/5$};
\node[ochre] at (128,25) {$-3/5$};
\draw[ink,thick,->,>=stealth] (89,40)--(89,46)--(19,46)--(19,40);
\node at (54,41) {signs};
\end{tikzpicture}%
}
\caption{Off the diagonal the value is $2/5$, on it $-3/5$. Taking signs sends us straight back to the matrix we started with.}
\label{fig:polar}
\end{figure}

For the example in Figure~\ref{fig:polar} take $r=5$ in the family $S_r=J_r-2I_r$, with $J_r$ the all-ones matrix. For $r>4$ its orthogonal polar factor $2J_r/r-I_r$ has sign $S_r$. We have $S_r^{-1}=(J_r/(r-2)-I_r)/2$. The determinant criterion rules out every single flip. Yet for $r\geq 6$ changing an off-diagonal entry lowers the sum of absolute row products over unordered pairs by $2(r-3)$. Indeed one product goes up by 2 and the other $r-2$ affected products go down by 2.

\section{A common local optimum}

Can we arrange that all these methods get stuck at the same place? The matrix of order 5 in the last example is especially useful here. Its rows have scalar product 1, and its least singular value is 2. We will use both facts.

Fix a Hadamard matrix $K$ of order $s$, and put
\[
 N=20s,\qquad m=4s,\qquad B=(J_5-2I_5)\otimes H_4 ,
\]
where $H_4$ is any Hadamard matrix of order 4. We also need a genuine Hadamard matrix $P$ of order 20. For instance take the Paley matrix with first row and column positive and remaining block $(\chi(i-j)-\delta_{ij})$ for $i,j\in\mathbb F_{19}$, with $\chi$ the quadratic character, $\chi(0)=0$. The row sums of this block are $-1$. The product of distinct rows sums to $-1$ since $\chi(-1)=-1$ and the quotients $(i-x)/(j-x)$ for $x\ne j$ run through the field minus 1.

For each $r$ choose $B_r=B$ or $P$. Form a matrix $Y$ whose rows, in groups of 20, are
\[
 (B_r)_i\otimes K_r,\qquad 1\leq i\leq 20,\quad 1\leq r\leq s .
\]
Here $K_r$ is row $r$ of $K$. Different groups are orthogonal. Call a group with $B_r=B$ a bad group. If they are all bad we have, up to permutations, $S_5\otimes H_4\otimes K$.

\begin{figure}[!ht]
\centering
\scalebox{1.08}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{6.15}{0.15}{1.9}{1.6}{
  +----+++-+++-+++-+++,
  -+--+-+++-+++-+++-++,
  --+-++-+++-+++-+++-+,
  ---++++-+++-+++-+++-,
  -++++----+++-+++-+++,
  +-++-+--+-+++-+++-++,
  ++-+--+-++-+++-+++-+,
  +++----++++-+++-+++-,
  -+++-++++----+++-+++,
  +-+++-++-+--+-+++-++,
  ++-+++-+--+-++-+++-+,
  +++-+++----++++-+++-,
  -+++-+++-++++----+++,
  +-+++-+++-++-+--+-++,
  ++-+++-+++-+--+-++-+,
  +++-+++-+++----++++-,
  -+++-+++-+++-++++---,
  +-+++-+++-+++-++-+--,
  ++-+++-+++-+++-+--+-,
  +++-+++-+++-+++----+}
\node at (25,42) {$B$};
\Board{56.15}{0.15}{1.9}{1.6}{
  0000+000+000+000+000,
  00000+000+000+000+00,
  000000+000+000+000+0,
  0000000+000+000+000+,
  +0000000+000+000+000,
  0+0000000+000+000+00,
  00+0000000+000+000+0,
  000+0000000+000+000+,
  +000+0000000+000+000,
  0+000+0000000+000+00,
  00+000+0000000+000+0,
  000+000+0000000+000+,
  +000+000+0000000+000,
  0+000+000+0000000+00,
  00+000+000+0000000+0,
  000+000+000+0000000+,
  +000+000+000+0000000,
  0+000+000+000+000000,
  00+000+000+000+00000,
  000+000+000+000+0000}
\node at (75,42) {$BB^t-20I$};
\Board{106.15}{0.15}{1.9}{1.6}{
  ++++++++++++++++++++,
  +--++----+-+-++++--+,
  ++--++----+-+-++++--,
  +-+--++----+-+-++++-,
  +--+--++----+-+-++++,
  ++--+--++----+-+-+++,
  +++--+--++----+-+-++,
  ++++--+--++----+-+-+,
  +++++--+--++----+-+-,
  +-++++--+--++----+-+,
  ++-++++--+--++----+-,
  +-+-++++--+--++----+,
  ++-+-++++--+--++----,
  +-+-+-++++--+--++---,
  +--+-+-++++--+--++--,
  +---+-+-++++--+--++-,
  +----+-+-++++--+--++,
  ++----+-+-++++--+--+,
  +++----+-+-++++--+--,
  +-++----+-+-++++--+-}
\node at (125,42) {$P$};
\end{tikzpicture}%
}
\caption{Blue and orange denote signs in the 2 outer pictures. The middle picture has 80 blue entries, all equal to 4, with zero elsewhere. Grouping rows by their index modulo 4 gives 4 complete graphs on 5 vertices.}
\end{figure}

\begin{lem}
With $G=YY^t-NI_N$ we have
\[
 -mI_N\leq G\leq 4mI_N,\qquad Y_{ij}(GY)_{ij}\leq 2m .
\]
Each row of $G$ has at most $4$ nonzero entries, all $m$. Moreover
\[
 \frac1{6m}\leq Y_{ij}(Y^{-1})_{ji}\leq \frac1{3m}
\]
at every position, and the polar factor of $Y$ has sign $Y$.
\end{lem}
\begin{proof}
The diagonal blocks of $YY^t$ are $sB_rB_r^t$. For a bad group the block of $G$ is $m(J_5-I_5)\otimes I_4$, since $S_5^2=4I_5+J_5$. Its eigenvalues are $-m$ and $4m$. In this group $(J_5-I_5)S_5=2J_5+2I_5$, giving the entrywise estimate after multiplication by the original signs.

The inverse transpose $(YY^t)^{-1}Y$ has rows from $B_r^{-t}\otimes K_r/s$, where $B_r^{-t}$ denotes the inverse transpose. The inverse formula for $S_5$ gives the 2 extremes, and the good groups give $1/(5m)$. Likewise the polar factor $(YY^t)^{-1/2}Y$ uses the polar factor of $B_r$ tensored with $K_r/\sqrt{s}$. The formula for $S_5$ proves the sign assertion.
\end{proof}

\medskip

Before embarking on the estimates, let us change just one sign of $B$. Each row has only 4 enemies, namely the 4 rows with which it has a nonzero scalar product. All others are friends.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[sea!60,thick] (16,3)--(28.364,11.983);
\draw[sea!60,thick] (16,3)--(23.641,26.517);
\draw[sea!60,thick] (16,3)--(8.359,26.517);
\draw[sea!60,thick] (16,3)--(3.636,11.983);
\draw[sea!60,thick] (28.364,11.983)--(23.641,26.517);
\draw[sea!60,thick] (28.364,11.983)--(8.359,26.517);
\draw[sea!60,thick] (28.364,11.983)--(3.636,11.983);
\draw[sea!60,thick] (23.641,26.517)--(8.359,26.517);
\draw[sea!60,thick] (23.641,26.517)--(3.636,11.983);
\draw[sea!60,thick] (8.359,26.517)--(3.636,11.983);
\fill[berry] (16,3) circle[radius=3.8mm];
\node[white] at (16,3) {1};
\fill[sea] (28.364,11.983) circle[radius=3.8mm];
\node[white] at (28.364,11.983) {5};
\fill[sea] (23.641,26.517) circle[radius=3.8mm];
\node[white] at (23.641,26.517) {9};
\fill[sea] (8.359,26.517) circle[radius=3.8mm];
\node[white] at (8.359,26.517) {13};
\fill[sea] (3.636,11.983) circle[radius=3.8mm];
\node[white] at (3.636,11.983) {17};
\draw[sea!60,thick] (55,3)--(67.364,11.983);
\draw[sea!60,thick] (55,3)--(62.641,26.517);
\draw[sea!60,thick] (55,3)--(47.359,26.517);
\draw[sea!60,thick] (55,3)--(42.636,11.983);
\draw[sea!60,thick] (67.364,11.983)--(62.641,26.517);
\draw[sea!60,thick] (67.364,11.983)--(47.359,26.517);
\draw[sea!60,thick] (67.364,11.983)--(42.636,11.983);
\draw[sea!60,thick] (62.641,26.517)--(47.359,26.517);
\draw[sea!60,thick] (62.641,26.517)--(42.636,11.983);
\draw[sea!60,thick] (47.359,26.517)--(42.636,11.983);
\fill[sea] (55,3) circle[radius=3.8mm];
\node[white] at (55,3) {2};
\fill[sea] (67.364,11.983) circle[radius=3.8mm];
\node[white] at (67.364,11.983) {6};
\fill[sea] (62.641,26.517) circle[radius=3.8mm];
\node[white] at (62.641,26.517) {10};
\fill[sea] (47.359,26.517) circle[radius=3.8mm];
\node[white] at (47.359,26.517) {14};
\fill[sea] (42.636,11.983) circle[radius=3.8mm];
\node[white] at (42.636,11.983) {18};
\draw[sea!60,thick] (94,3)--(106.364,11.983);
\draw[sea!60,thick] (94,3)--(101.641,26.517);
\draw[sea!60,thick] (94,3)--(86.359,26.517);
\draw[sea!60,thick] (94,3)--(81.636,11.983);
\draw[sea!60,thick] (106.364,11.983)--(101.641,26.517);
\draw[sea!60,thick] (106.364,11.983)--(86.359,26.517);
\draw[sea!60,thick] (106.364,11.983)--(81.636,11.983);
\draw[sea!60,thick] (101.641,26.517)--(86.359,26.517);
\draw[sea!60,thick] (101.641,26.517)--(81.636,11.983);
\draw[sea!60,thick] (86.359,26.517)--(81.636,11.983);
\fill[sea] (94,3) circle[radius=3.8mm];
\node[white] at (94,3) {3};
\fill[sea] (106.364,11.983) circle[radius=3.8mm];
\node[white] at (106.364,11.983) {7};
\fill[sea] (101.641,26.517) circle[radius=3.8mm];
\node[white] at (101.641,26.517) {11};
\fill[sea] (86.359,26.517) circle[radius=3.8mm];
\node[white] at (86.359,26.517) {15};
\fill[sea] (81.636,11.983) circle[radius=3.8mm];
\node[white] at (81.636,11.983) {19};
\draw[sea!60,thick] (133,3)--(145.364,11.983);
\draw[sea!60,thick] (133,3)--(140.641,26.517);
\draw[sea!60,thick] (133,3)--(125.359,26.517);
\draw[sea!60,thick] (133,3)--(120.636,11.983);
\draw[sea!60,thick] (145.364,11.983)--(140.641,26.517);
\draw[sea!60,thick] (145.364,11.983)--(125.359,26.517);
\draw[sea!60,thick] (145.364,11.983)--(120.636,11.983);
\draw[sea!60,thick] (140.641,26.517)--(125.359,26.517);
\draw[sea!60,thick] (140.641,26.517)--(120.636,11.983);
\draw[sea!60,thick] (125.359,26.517)--(120.636,11.983);
\fill[sea] (133,3) circle[radius=3.8mm];
\node[white] at (133,3) {4};
\fill[sea] (145.364,11.983) circle[radius=3.8mm];
\node[white] at (145.364,11.983) {8};
\fill[sea] (140.641,26.517) circle[radius=3.8mm];
\node[white] at (140.641,26.517) {12};
\fill[sea] (125.359,26.517) circle[radius=3.8mm];
\node[white] at (125.359,26.517) {16};
\fill[sea] (120.636,11.983) circle[radius=3.8mm];
\node[white] at (120.636,11.983) {20};
\end{tikzpicture}
\caption{The 20 rows of $B$. An edge stands for a scalar product of 4. A change in the red row affects the 4 edges at that vertex and creates 15 new edges.}
\label{fig:enemies}
\end{figure}

Suppose we change the first sign in the red row of Figure~\ref{fig:enemies}. In its own group of 5 rows it was the exception, the other 4 signs being equal to one another. The 4 products go from 4 to 6. The 15 other products go from 0 to $\pm2$. Thus
\[
 \Delta L=2(4\cdot2+15\cdot2)=76,\qquad
 \Delta E=2(4\cdot20+15\cdot4)=280.
\]
If we change a sign where row 1 is in the majority, one product goes up and 3 go down. A product falling from 4 to 2 saves 12 in the sum of squares. A product rising from 4 to 6 costs 20. Even in this more favorable case we get
\[
 \Delta L=2(2-3\cdot2+15\cdot2)=52,\qquad
 \Delta E=2(20-3\cdot12+15\cdot4)=88 .
\] The determinant also goes down. Indeed the 2 possible ratios after a single change are $5/6$ and $11/12$, by the inverse formula.

Now the problem with this argument is that several changes might conspire to cancel the new scalar products. We must estimate the cost of a whole set of changes at once.

We measure distance by the number of entries changed. Our 3 comparisons are simultaneous, allowing arbitrary shapes for the set of changes.

\begin{thm}
Suppose $Y$ has at least one bad group. For every sign matrix $Y'$ at distance $0<t<m/3$ we have
\[
 L(Y')>L(Y),\qquad E(Y')>E(Y),\qquad |\det Y'|<|\det Y|.
\]
There is a change of at most $10N$ entries strictly improving all $3$ scores. With just one bad group such a change yields a Hadamard matrix.
\end{thm}
\begin{proof}
Write $Y=U+D$ and $Y'=U-D$, where $D$ agrees with $Y$ on the changed positions and vanishes elsewhere. Put $W=DU^t+UD^t$. The new Gram error is $G-2W$.

Thus the energy comparison amounts to
\[
 E(Y')-E(Y)=4\|W\|_F^2-4\langle G,W\rangle .
\]
The first term charges us for the disturbance we have caused. The second gives us credit for having disturbed the right entries. How much credit can we get?

\begin{figure}[!ht]
\centering
\scalebox{1.14}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0.15,0.15) rectangle (6.85,6.85);
\node[white,inner sep=0pt,font=\small] at (3.5,3.5) {$+$};
\fill[sea] (7.15,0.15) rectangle (13.85,6.85);
\node[white,inner sep=0pt,font=\small] at (10.5,3.5) {$+$};
\fill[ochre] (14.15,0.15) rectangle (20.85,6.85);
\node[white,inner sep=0pt,font=\small] at (17.5,3.5) {$-$};
\fill[sea] (21.15,0.15) rectangle (27.85,6.85);
\node[white,inner sep=0pt,font=\small] at (24.5,3.5) {$+$};
\fill[ochre] (0.15,7.15) rectangle (6.85,13.85);
\node[white,inner sep=0pt,font=\small] at (3.5,10.5) {$-$};
\fill[sea] (7.15,7.15) rectangle (13.85,13.85);
\node[white,inner sep=0pt,font=\small] at (10.5,10.5) {$+$};
\fill[sea] (14.15,7.15) rectangle (20.85,13.85);
\node[white,inner sep=0pt,font=\small] at (17.5,10.5) {$+$};
\fill[ochre] (21.15,7.15) rectangle (27.85,13.85);
\node[white,inner sep=0pt,font=\small] at (24.5,10.5) {$-$};
\fill[sea] (0.15,14.15) rectangle (6.85,20.85);
\node[white,inner sep=0pt,font=\small] at (3.5,17.5) {$+$};
\fill[ochre] (7.15,14.15) rectangle (13.85,20.85);
\node[white,inner sep=0pt,font=\small] at (10.5,17.5) {$-$};
\fill[ochre] (14.15,14.15) rectangle (20.85,20.85);
\node[white,inner sep=0pt,font=\small] at (17.5,17.5) {$-$};
\fill[sea] (21.15,14.15) rectangle (27.85,20.85);
\node[white,inner sep=0pt,font=\small] at (24.5,17.5) {$+$};
\fill[ochre] (0.15,21.15) rectangle (6.85,27.85);
\node[white,inner sep=0pt,font=\small] at (3.5,24.5) {$-$};
\fill[ochre] (7.15,21.15) rectangle (13.85,27.85);
\node[white,inner sep=0pt,font=\small] at (10.5,24.5) {$-$};
\fill[sea] (14.15,21.15) rectangle (20.85,27.85);
\node[white,inner sep=0pt,font=\small] at (17.5,24.5) {$+$};
\fill[sea] (21.15,21.15) rectangle (27.85,27.85);
\node[white,inner sep=0pt,font=\small] at (24.5,24.5) {$+$};
\node at (35,14) {$=$};
\fill[sea] (42.15,0.15) rectangle (48.85,6.85);
\node[white,inner sep=0pt,font=\small] at (45.5,3.5) {$+$};
\fill[mist] (49.15,0.15) rectangle (55.85,6.85);
\fill[ochre] (56.15,0.15) rectangle (62.85,6.85);
\node[white,inner sep=0pt,font=\small] at (59.5,3.5) {$-$};
\fill[sea] (63.15,0.15) rectangle (69.85,6.85);
\node[white,inner sep=0pt,font=\small] at (66.5,3.5) {$+$};
\fill[ochre] (42.15,7.15) rectangle (48.85,13.85);
\node[white,inner sep=0pt,font=\small] at (45.5,10.5) {$-$};
\fill[sea] (49.15,7.15) rectangle (55.85,13.85);
\node[white,inner sep=0pt,font=\small] at (52.5,10.5) {$+$};
\fill[sea] (56.15,7.15) rectangle (62.85,13.85);
\node[white,inner sep=0pt,font=\small] at (59.5,10.5) {$+$};
\fill[ochre] (63.15,7.15) rectangle (69.85,13.85);
\node[white,inner sep=0pt,font=\small] at (66.5,10.5) {$-$};
\fill[sea] (42.15,14.15) rectangle (48.85,20.85);
\node[white,inner sep=0pt,font=\small] at (45.5,17.5) {$+$};
\fill[ochre] (49.15,14.15) rectangle (55.85,20.85);
\node[white,inner sep=0pt,font=\small] at (52.5,17.5) {$-$};
\fill[mist] (56.15,14.15) rectangle (62.85,20.85);
\fill[mist] (63.15,14.15) rectangle (69.85,20.85);
\fill[ochre] (42.15,21.15) rectangle (48.85,27.85);
\node[white,inner sep=0pt,font=\small] at (45.5,24.5) {$-$};
\fill[ochre] (49.15,21.15) rectangle (55.85,27.85);
\node[white,inner sep=0pt,font=\small] at (52.5,24.5) {$-$};
\fill[sea] (56.15,21.15) rectangle (62.85,27.85);
\node[white,inner sep=0pt,font=\small] at (59.5,24.5) {$+$};
\fill[sea] (63.15,21.15) rectangle (69.85,27.85);
\node[white,inner sep=0pt,font=\small] at (66.5,24.5) {$+$};
\node at (77,14) {$+$};
\fill[mist] (84.15,0.15) rectangle (90.85,6.85);
\fill[sea] (91.15,0.15) rectangle (97.85,6.85);
\node[white,inner sep=0pt,font=\small] at (94.5,3.5) {$+$};
\fill[mist] (98.15,0.15) rectangle (104.85,6.85);
\fill[mist] (105.15,0.15) rectangle (111.85,6.85);
\fill[mist] (84.15,7.15) rectangle (90.85,13.85);
\fill[mist] (91.15,7.15) rectangle (97.85,13.85);
\fill[mist] (98.15,7.15) rectangle (104.85,13.85);
\fill[mist] (105.15,7.15) rectangle (111.85,13.85);
\fill[mist] (84.15,14.15) rectangle (90.85,20.85);
\fill[mist] (91.15,14.15) rectangle (97.85,20.85);
\fill[ochre] (98.15,14.15) rectangle (104.85,20.85);
\node[white,inner sep=0pt,font=\small] at (101.5,17.5) {$-$};
\fill[sea] (105.15,14.15) rectangle (111.85,20.85);
\node[white,inner sep=0pt,font=\small] at (108.5,17.5) {$+$};
\fill[mist] (84.15,21.15) rectangle (90.85,27.85);
\fill[mist] (91.15,21.15) rectangle (97.85,27.85);
\fill[mist] (98.15,21.15) rectangle (104.85,27.85);
\fill[mist] (105.15,21.15) rectangle (111.85,27.85);
\node at (14,32) {$Y$};
\node at (56,32) {$U$};
\node at (98,32) {$D$};
\end{tikzpicture}%
}
\caption{The decomposition on a small example. For $Y^\prime$ we reverse only the last picture. The quadratic term $DD^t$ is the same on both sides.}
\end{figure}

Let $t_i$ be the number of changes in row $i$. Since $Y^tY\geq 4mI_N$ we have $\|DY^t\|_F^2\geq 4mt$. The entries of $DY^t$ are bounded in modulus by $t_i$ in row $i$, and those of $DD^t$ by $t_j$ in column $j$. Consequently
\[
 \|DU^t\|_F^2=\|DY^t-DD^t\|_F^2\geq 4mt-2t^2.
\]
The cross term $\langle DU^t,UD^t\rangle$ has absolute value at most $\sum_{ij}t_it_j=t^2$. Thus
\[
 \|W\|_F^2\geq 8mt-6t^2,\qquad
 \langle G,W\rangle=2\langle GY,D\rangle-2\langle G,DD^t\rangle\leq 6mt,
\]
by the preceding lemma. All matrix scalar products here are entrywise. We obtain
\[
 E(Y')-E(Y)\geq 4(2mt-6t^2)>0 .
\]

Next $|W_{ij}|\leq t_i+t_j$ off the diagonal, and $W_{ii}=0$. In particular $|W_{ij}|\leq t$ and $\sum_{ij}|W_{ij}|\geq \|W\|_F^2/t>6m$. On the support of $G$ the sum of $|W_{ij}|$ is at most $8t$ by the degree bound. Using the triangle inequality there gives
\[
 L(Y')-L(Y)\geq 2\left(\sum_{ij}|W_{ij}|-16t\right)>0 .
\]

For the determinant, list the changed cells as $(i_a,j_a)$, $1\leq a\leq t$. By the determinant formula for a sum of rank-one changes we have
\[
 \frac{\det Y'}{\det Y}=\det(I_t+M),\qquad
 M_{ab}=-2Y_{i_a j_a}(Y^{-1})_{j_a i_b}.
\]
Each row of $I_t+M$ has squared norm at most $1-2/(3m)+4t/(9m^2)<1$. Hadamard's inequality gives the strict decrease.

\medskip

Finally replace one bad group by a good one, choosing the signs of its 20 new rows to minimize the distance separately. At most half the entries of each row change. All its off-diagonal Gram errors disappear and the other groups are untouched. The absolute determinant increases since its square is the product of the Gram block determinants, and the new block attains the strict Hadamard bound.
\end{proof}

The 3 estimates have different origins. For $E$ we used the least singular value of $Y$. For $L$ the decisive fact was the small number of nonzero products per row. For the determinant we needed uniform control of individual entries of the inverse.

\medskip

The polar iteration fixes all these examples. They also apply to searches with a positive first column and all other columns balanced. Take a good group and a bad one, transpose, and multiply the rows by signs making one column from the good group positive. All other columns are then balanced by orthogonality to that column. The absolute error in this description is the column error. The group repair preserves the normalization.

\medskip

There are many different examples even after we take equivalence into account.

\begin{figure}[!ht]
\centering
\scalebox{1.06}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[ochre] (0,0) rectangle (41,9.5);
\node[white] at (20.5,4.75) {$B$};
\fill[ochre] (0,10) rectangle (41,19.5);
\node[white] at (20.5,14.75) {$B$};
\fill[sea] (0,20) rectangle (41,29.5);
\node[white] at (20.5,24.75) {$P$};
\fill[sea] (0,30) rectangle (41,39.5);
\node[white] at (20.5,34.75) {$P$};
\fill[ochre] (50,0) rectangle (91,9.5);
\node[white] at (70.5,4.75) {$B$};
\fill[sea] (50,10) rectangle (91,19.5);
\node[white] at (70.5,14.75) {$P$};
\fill[ochre] (50,20) rectangle (91,29.5);
\node[white] at (70.5,24.75) {$B$};
\fill[sea] (50,30) rectangle (91,39.5);
\node[white] at (70.5,34.75) {$P$};
\fill[sea] (100,0) rectangle (141,9.5);
\node[white] at (120.5,4.75) {$P$};
\fill[ochre] (100,10) rectangle (141,19.5);
\node[white] at (120.5,14.75) {$B$};
\fill[ochre] (100,20) rectangle (141,29.5);
\node[white] at (120.5,24.75) {$B$};
\fill[sea] (100,30) rectangle (141,39.5);
\node[white] at (120.5,34.75) {$P$};
\end{tikzpicture}%
}
\caption{Three ways of spending the same energy at $N=80$. Each strip has 20 rows, using the corresponding row of $K$. At small orders some choices can of course be equivalent.}
\end{figure}

Suppose we have $b$ bad groups. Counting edges as before gives
\[
 L=80bm,\qquad E=80bm^2 .
\]
For the determinant, each good group contributes $N^{10}$ in absolute value after separating the Gram blocks. On a bad group the eigenvalues of the Gram matrix are $9m$ with multiplicity 4 and $4m$ with multiplicity 16. Thus all that matters here too is the number of bad groups.

\begin{prop}
For $s=2^k$, arbitrarily large, the construction gives at least $2^{s-O(k^2)}$ inequivalent sign matrices with the same $3$ scores and the strict inequalities of the theorem.
\end{prop}
\begin{proof}
Use the Walsh matrix $K_{uv}=(-1)^{u\cdot v}$ on $\mathbb F_2^k$, choosing exactly $s/2$ bad groups. A bad row is recognized by having a nonzero scalar product with another row. Regard sign rows modulo overall sign as points in $\mathbb F_2^N/\langle\mathbf1\rangle$ by writing a minus sign as 1. The sets of bad rows are different for the $\binom{s}{s/2}$ choices, since restriction to the first $s$ coordinates recovers the corresponding Walsh row up to sign.

All these points belong to one subspace of dimension at most $20+k$, generated by the 20 repeated row patterns of $B$ and the $k$ repeated Walsh generators. Signed row and column permutations act on the sets by affine maps. Any such equivalence between sets restricts to an affine isomorphism of their affine spans, which extends by completing bases to an affine automorphism of this common subspace. There are at most $2^{(20+k)(21+k)}$ such maps. Dividing by this bound proves the assertion. Allowing transposition as well costs at most another factor of 2.
\end{proof}

There are therefore many genuinely different places where the same 3 algorithms will tell us exactly the same story.

\section{The cost of escape}

A local optimum need not cause much trouble for a search that sometimes accepts a loss. We would like to know how much we have to lose.

\begin{figure}[!ht]
\centering
\scalebox{1.105}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[mist] (0,51.52)--(126,51.52);
\node[left] at (-1,51.52) {$0$};
\draw[mist] (0,38.72)--(126,38.72);
\node[left] at (-1,38.72) {$1280$};
\draw[mist] (0,21.52)--(126,21.52);
\node[left] at (-1,21.52) {$3000$};
\draw[mist] (0,0)--(126,0);
\node[left] at (-1,0) {$5152$};
\draw[sea,very thick] (0,38.72)--(0.75,35.92)--(1.5,33.28)--(2.25,30.8)--(3,30.4)--(3.75,29.52)--(4.5,28.16)--(5.25,26.32)--(6,23.04)--(6.75,22.8)--(7.5,21.76)--(8.25,21.84)--(9,22.72)--(9.75,22.48)--(10.5,21.76)--(11.25,21.2)--(12,20.48)--(12.75,17.04)--(13.5,17.28)--(14.25,16.72)--(15,16)--(15.75,15.44)--(16.5,16.64)--(17.25,16.08)--(18,15.04)--(18.75,14.8)--(19.5,11.2)--(20.25,12.88)--(21,12.48)--(21.75,11.6)--(22.5,12.16)--(23.25,11.6)--(24,12.8)--(24.75,12.24)--(25.5,11.84)--(26.25,12.56)--(27,10.24)--(27.75,9.36)--(28.5,9.28)--(29.25,9.36)--(30,9.6)--(30.75,8.72)--(31.5,9.28)--(32.25,6.48)--(33,4.8)--(33.75,4.56)--(34.5,4.16)--(35.25,4.56)--(36,5.12)--(36.75,5.84)--(37.5,4.8)--(38.25,4.24)--(39,2.24)--(39.75,1.36)--(40.5,0)--(41.25,0.72)--(42,0.64)--(42.75,1.68)--(43.5,1.92)--(44.25,2.96)--(45,3.2)--(45.75,2.96)--(46.5,2.88)--(47.25,1.68)--(48,0.96)--(48.75,1.04)--(49.5,1.6)--(50.25,1.68)--(51,1.92)--(51.75,1.68)--(52.5,0.96)--(53.25,1.36)--(54,1.92)--(54.75,2)--(55.5,2.88)--(56.25,3.28)--(57,2.56)--(57.75,3.92)--(58.5,2.24)--(59.25,2.32)--(60,1.92)--(60.75,2.32)--(61.5,2.56)--(62.25,2.32)--(63,2.24)--(63.75,1.04)--(64.5,1.6)--(65.25,2.32)--(66,1.6)--(66.75,2.32)--(67.5,2.24)--(68.25,3.28)--(69,2.56)--(69.75,2.64)--(70.5,1.6)--(71.25,2.64)--(72,3.2)--(72.75,5.2)--(73.5,4.8)--(74.25,5.2)--(75,5.44)--(75.75,5.2)--(76.5,6.4)--(77.25,7.44)--(78,6.72)--(78.75,7.76)--(79.5,7.68)--(80.25,5.84)--(81,6.72)--(81.75,8.08)--(82.5,8.32)--(83.25,8.4)--(84,8.32)--(84.75,7.76)--(85.5,8)--(86.25,9.04)--(87,10.88)--(87.75,12.24)--(88.5,12.8)--(89.25,12.88)--(90,12.48)--(90.75,13.52)--(91.5,14.08)--(92.25,14.8)--(93,16.64)--(93.75,17.68)--(94.5,18.88)--(95.25,20.24)--(96,19.52)--(96.75,20.24)--(97.5,20.8)--(98.25,22.16)--(99,22.72)--(99.75,23.12)--(100.5,23.04)--(101.25,23.44)--(102,24)--(102.75,25.36)--(103.5,26.24)--(104.25,27.92)--(105,28.48)--(105.75,29.52)--(106.5,29.12)--(107.25,29.52)--(108,30.08)--(108.75,30.48)--(109.5,31.68)--(110.25,32.72)--(111,33.92)--(111.75,34.96)--(112.5,35.84)--(113.25,36.24)--(114,36.16)--(114.75,37.2)--(115.5,38.4)--(116.25,38.8)--(117,40.32)--(117.75,41.04)--(118.5,42.24)--(119.25,43.6)--(120,43.84)--(120.75,44.24)--(121.5,44.8)--(122.25,45.52)--(123,46.4)--(123.75,47.44)--(124.5,48.64)--(125.25,50)--(126,51.52);
\draw[ochre,thick,dashed] (0,38.72)--(126,38.72);
\fill[berry] (40.5,0) circle[radius=1.3mm];
\node at (0,56) {$0$};
\node at (31.5,56) {$42$};
\node at (63,56) {$84$};
\node at (94.5,56) {$126$};
\node at (126,56) {$168$};
\end{tikzpicture}%
}
\caption{A walk from $B$ to a signed copy of $P$ at order 20. The horizontal axis counts flips. We start at $E=1280$, reach 5152 after 54 flips and get to zero after 168. The dashed line marks the starting height. It takes 155 flips to get back to this height or below.}
\label{fig:walk}
\end{figure}

For Figure~\ref{fig:walk} we used $H_4=J_4-2I_4$ and the Paley matrix in field order $0,\ldots,18$ after the border. Give each target row the closer sign, keeping the original in a tie. Make the changes in row order, from left to right. There is no suggestion that this is a particularly good route. Can we flatten the hill by taking a clever detour?

\begin{thm}
For the matrices with a bad group in Section 7, let $\gamma$ run over paths of single flips from $Y$ to any Hadamard matrix of order $N$. Then
\[
 \min_\gamma\max_{Z\in\gamma}\big(E(Z)-E(Y)\big)
\]
is bounded above and below by positive absolute constants times $N^2$ for all sufficiently large $N$ in the construction. The same holds for opposite-sign exchanges in the balanced column version.
\end{thm}
\begin{proof}
A path must reach distance at least $m/3$ from $Y$. At the first crossing of $[m/6]$ the distance is $[m/6]$ or $[m/6]+1$, even with exchanges. The lower estimate $4(2mt-6t^2)$ in the proof of the preceding theorem gives a rise of at least $m^2/2$ for large $m$.

For the other direction repair a group at a time. Between complete repairs only 20 rows are changing. At the start of this repair the matrix $Y_0$ has operator norm at most $3\sqrt m$. For any intermediate row $x$, the sum of squared products with the untouched rows is at most $\|Y_0 x^t\|^2\leq 9mN$. Products internal to the group cost at most $20^2N^2$ altogether. Each completed repair lowers the energy. In the transposed version each old and target column is balanced, so the changes can be paired into exchanges within that column.
\end{proof}

\medskip

Here is one consequence for cooling. We use the unscaled squared error, so the temperature convention matters.

\begin{prop}
Start at such a $Y$ and propose moves of at most $2$ signs with symmetric proposal kernels. At step $j$ accept an energy change $u$ with probability $\min(1,e^{-\beta_j u})$, for deterministic $\beta_j$ increasing in the weak sense, with $\beta_j\geq\beta>0$. The probability of reaching a solution by step $b$ is at most
\[
 b\exp\big(O(N\log N)-c_0\beta N^2\big)
\]
for an absolute $c_0>0$ and all sufficiently large $N$ in the construction.
\end{prop}

\begin{figure}[!ht]
\centering
\scalebox{1.08}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[sea,very thick] (0,38)--(14,26)--(28,31)--(42,20)--(56,12)--(70,30)--(84,24)--(98,15)--(112,18)--(126,0);
\draw[ink] (0,38)--(132,38);
\draw[berry,dashed,thick] (0,9)--(132,9);
\node[left] at (-1,9) {$h$};
\node[left] at (-1,38) {$0$};
\fill[sea] (0,38) circle[radius=1.4mm];
\fill[sea] (14,26) circle[radius=1.4mm];
\fill[sea] (28,31) circle[radius=1.4mm];
\fill[sea] (42,20) circle[radius=1.4mm];
\fill[sea] (56,12) circle[radius=1.4mm];
\fill[sea] (70,30) circle[radius=1.4mm];
\fill[sea] (84,24) circle[radius=1.4mm];
\fill[sea] (98,15) circle[radius=1.4mm];
\fill[sea] (112,18) circle[radius=1.4mm];
\fill[berry] (126,0) circle[radius=1.4mm];
\draw[ochre,thick,->,>=stealth] (109,3)--(68,3);
\node[ochre] at (43,3) {reverse path};
\end{tikzpicture}%
}
\caption{Stop at the first crossing of the red line. Read backwards from that point, with the temperatures in reverse order. The endpoint can overshoot the line.}
\end{figure}

\begin{proof}
Stop at the first rise of at least $h=m^2/2$ above the initial energy. This must occur by the first crossing used above, hence within distance $[m/6]+1$. There are at most $\exp(O(N\log N))$ endpoints in this ball.

For a path first reaching the rise at step $l$, let $u_j$ be the energy increments and $v_j=u_1+\ldots+u_j$. The ratio of its probability to that of the reversed path, starting at its endpoint and using the kernels in reverse order, is $\exp(-\sum_j\beta_j u_j)$ by symmetry. Now
\[
 \sum_{j=1}^l\beta_j u_j
 =\beta_l v_l-\sum_{j<l}(\beta_{j+1}-\beta_j)v_j\geq\beta h .
\]
The reverse probabilities sum to at most 1 for a fixed endpoint and time. Summing over both proves the bound.
\end{proof}

This is a statement about starting at the displayed matrices. The frequency with which a warm search approaches them is a separate problem. Also the acceptance rule here uses the size of the loss, whereas the threshold rule in Section 6 treats all losses alike.

For instance, at a constant temperature the ratio of the 2 path probabilities is exactly $e^{-\beta v_l}$. With cooling, a late uphill step costs more than an early one. Stopping at the first crossing lets us keep the same estimate with the initial inverse temperature.

\section{Binary sequences and Fourier search}
Put $N=4q$. For a sign sequence $a$ indexed by $\mathbb Z_q$, set
\[
P_a(t)=\sum_j a(j)a(j+t),\qquad
\widehat a(k)=\sum_j a(j)w^{-jk},\qquad w=e^{2\pi i/q}.
\]
For a circulant with first row $a$, two rows separated by $t$ have scalar product $P_a(t)$. This turns a change to an entire circulant block into a change to its defining sequence.

We can now do the order 12 construction of Figure~\ref{fig:words} by hand. The first entry in every new row of a circulant comes from the last entry of the preceding row. The white lines on the right of Figure~\ref{fig:array} separate the blocks.

\begin{figure}[!ht]
\centering
\scalebox{1.07}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{79.15}{0.15}{4.1}{3.8}{
  +++-+++-+++-,
  +++++--+++-+,
  ++++-+++--++,
  +--+++--+-++,
  --++++-+-++-,
  -+-++++--+-+,
  -+-++-+++-+-,
  +--+-+++++--,
  --+-+++++--+,
  --++--+-++++,
  -+---+-+++++,
  +---+-++-+++}
\draw[white,very thick] (79,12.3)--(128.2,12.3);
\draw[white,very thick] (91.3,0)--(91.3,49.2);
\draw[white,very thick] (79,24.6)--(128.2,24.6);
\draw[white,very thick] (103.6,0)--(103.6,49.2);
\draw[white,very thick] (79,36.9)--(128.2,36.9);
\draw[white,very thick] (115.9,0)--(115.9,49.2);
\fill[sea] (5.15,2.15) rectangle (13.85,10.85);
\node[white,inner sep=0pt,font=\small] at (9.5,6.5) {$+$};
\fill[sea] (14.15,2.15) rectangle (22.85,10.85);
\node[white,inner sep=0pt,font=\small] at (18.5,6.5) {$+$};
\fill[sea] (23.15,2.15) rectangle (31.85,10.85);
\node[white,inner sep=0pt,font=\small] at (27.5,6.5) {$+$};
\node[left] at (0,6.5) {$A$};
\fill[sea] (5.15,14.15) rectangle (13.85,22.85);
\node[white,inner sep=0pt,font=\small] at (9.5,18.5) {$+$};
\fill[sea] (14.15,14.15) rectangle (22.85,22.85);
\node[white,inner sep=0pt,font=\small] at (18.5,18.5) {$+$};
\fill[ochre] (23.15,14.15) rectangle (31.85,22.85);
\node[white,inner sep=0pt,font=\small] at (27.5,18.5) {$-$};
\node[left] at (0,18.5) {$B$};
\fill[sea] (5.15,26.15) rectangle (13.85,34.85);
\node[white,inner sep=0pt,font=\small] at (9.5,30.5) {$+$};
\fill[ochre] (14.15,26.15) rectangle (22.85,34.85);
\node[white,inner sep=0pt,font=\small] at (18.5,30.5) {$-$};
\fill[sea] (23.15,26.15) rectangle (31.85,34.85);
\node[white,inner sep=0pt,font=\small] at (27.5,30.5) {$+$};
\node[left] at (0,30.5) {$C$};
\fill[ochre] (5.15,38.15) rectangle (13.85,46.85);
\node[white,inner sep=0pt,font=\small] at (9.5,42.5) {$-$};
\fill[sea] (14.15,38.15) rectangle (22.85,46.85);
\node[white,inner sep=0pt,font=\small] at (18.5,42.5) {$+$};
\fill[sea] (23.15,38.15) rectangle (31.85,46.85);
\node[white,inner sep=0pt,font=\small] at (27.5,42.5) {$+$};
\node[left] at (0,42.5) {$D$};
\draw[sea,thick,->,>=stealth] (40,24)--(71,24);
\node at (55.5,18) {16 blocks};
\end{tikzpicture}%
}
\caption{The 4 words on the left give the matrix on the right. Every nonzero shift costs $3$ in the constant word and contributes $-1$ in each of the others.}
\label{fig:array}
\end{figure}

\begin{thm}[Goethals--Seidel \cite{gs}, with a change of signs]\label{thm:gs}
Let $A,B,C,D$ be the circulants of sign sequences $a_1,\ldots,a_4$ of length $q$, and let $R$ be the reversal matrix with ones on the antidiagonal. The array
\[
H=\begin{pmatrix}
 A&BR&CR&DR\\
 -BR&A&-RD&RC\\
 -CR&RD&A&-RB\\
 -DR&-RC&RB&A
\end{pmatrix}
\]
is Hadamard if and only if $\sum_rP_{a_r}(t)=4q\delta_{t0}$ at every shift, or equivalently $\sum_r|\widehat a_r(k)|^2=4q$ at every frequency.
\end{thm}
\begin{proof}
Circulants commute and $RUR=U^t$ for each circulant $U$. In $HH^t$ the off-diagonal blocks cancel in pairs. For example, the $(1,2)$ block is $(-AB+BA)R-CD+DC=0$. Each diagonal block is $\sum_{U=A,B,C,D}UU^t$, whose first row has entries $\sum_rP_{a_r}(t)$. This proves the shift criterion. Taking Fourier transforms gives $\widehat{P_a}(k)=\widehat a(k)\overline{\widehat a(k)}$ by writing the second summation index as $j+t$. Fourier inversion gives the converse.
\end{proof}

Chiarandini, Kotsireas, Koukouvinos and Paquete \cite{chiar} use a two-core array with $P_a(t)+P_b(t)=-2$ for $t\ne0$. They minimize absolute or squared errors by swaps with tabu restrictions, obtaining all orders $56,60,\ldots,116$ and settling 116 in this family. Cousineau, Kotsireas and Koukouvinos \cite{cousineau} use genetic search on the blocks of an order-16 orthogonal design. They found 62 inequivalent matrices of order 304 and 4 of order 336.

\medskip

We will make one mistake in the preceding construction. Change the first word from $+++$ to $++-$. How much have we lost? The constant word gave Fourier powers $(9,0,0)$. Its replacement gives $(1,4,4)$, like the other 3 words.

\begin{figure}[!ht]
\centering
\scalebox{1.025}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0,14.1) rectangle (15,41.87);
\fill[ochre] (0,11) rectangle (15,13.97);
\fill[fern] (0,7.9) rectangle (15,10.87);
\fill[berry] (0,4.8) rectangle (15,7.77);
\node at (7.5,46) {$0$};
\node at (7.5,0.8) {$12$};
\fill[ochre] (20,29.6) rectangle (35,41.87);
\fill[fern] (20,17.2) rectangle (35,29.47);
\fill[berry] (20,4.8) rectangle (35,17.07);
\node at (27.5,46) {$1$};
\node at (27.5,0.8) {$12$};
\fill[ochre] (40,29.6) rectangle (55,41.87);
\fill[fern] (40,17.2) rectangle (55,29.47);
\fill[berry] (40,4.8) rectangle (55,17.07);
\node at (47.5,46) {$2$};
\node at (47.5,0.8) {$12$};
\draw[black,dashed] (-2,4.8)--(58,4.8);
\fill[sea] (78,38.9) rectangle (93,41.87);
\fill[ochre] (78,35.8) rectangle (93,38.77);
\fill[fern] (78,32.7) rectangle (93,35.67);
\fill[berry] (78,29.6) rectangle (93,32.57);
\node at (85.5,46) {$0$};
\node at (85.5,25.6) {$4$};
\fill[sea] (98,29.6) rectangle (113,41.87);
\fill[ochre] (98,17.2) rectangle (113,29.47);
\fill[fern] (98,4.8) rectangle (113,17.07);
\fill[berry] (98,-7.6) rectangle (113,4.67);
\node at (105.5,46) {$1$};
\node at (105.5,-11.6) {$16$};
\fill[sea] (118,29.6) rectangle (133,41.87);
\fill[ochre] (118,17.2) rectangle (133,29.47);
\fill[fern] (118,4.8) rectangle (133,17.07);
\fill[berry] (118,-7.6) rectangle (133,4.67);
\node at (125.5,46) {$2$};
\node at (125.5,-11.6) {$16$};
\draw[black,dashed] (76,4.8)--(136,4.8);
\end{tikzpicture}%
}
\caption{Total power at frequencies $0,1,2$ before and after the change. The 4 colors refer to the 4 words. The total area is the same. We have moved 8 units away from frequency zero.}
\end{figure}

\medskip

In the language of shifts we have changed 2 scores of $3$ in the first word into 2 scores of $-1$. In the language of frequencies we have moved a total power of 8. We can check that the 2 bills agree.

\begin{cor}
Let $H$ be the Goethals--Seidel array of Theorem~\ref{thm:gs}, with $N=4q$. We have
\[
\|HH^t-NI_N\|_F^2
=4\sum_{k\in\mathbb Z_q}\left(\sum_{r=1}^4|\widehat a_r(k)|^2-4q\right)^2,
\]
where $\|M\|_F^2=\sum_{ij}|M_{ij}|^2$.
\end{cor}
\begin{proof}
Put $b(t)=\sum_rP_{a_r}(t)-4q\delta_{t0}$. Each of the four diagonal blocks of the Gram error has $q$ copies of each $b(t)$. The other blocks vanish. The claim follows from Parseval's identity $q\sum_t|b(t)|^2=\sum_k|\widehat b(k)|^2$.
\end{proof}

In our example we get $E=4(8^2+4^2+4^2)=384$. The same answer comes from the 2 nonzero shifts, both of which now cost $-4$, giving $12(4^2+4^2)=384$.

Williamson, Yacobi and Zinn-Justin \cite{wyz} use a logarithmic score. Put $z_k=(4q)^{-1}\sum_r|\widehat a_r(k)|^2$. The eigenvalues of $HH^t$ are $4qz_k$, each repeated 4 times. Since $\sum_k z_k=q$, we obtain
\[
 \log\frac{(4q)^{2q}}{|\det H|}
 =-2\sum_k\log z_k=2\sum_k(z_k-1-\log z_k)
\]
for a nonsingular array. Near the flat spectrum this agrees to second order with $\sum_k(z_k-1)^2$. A vanishing power at any frequency makes the logarithmic loss infinite.

A single letter flip gives $\Delta\widehat a(k)=-2a(j)w^{-jk}$. This is a rather large move, since each word occurs in 4 blocks and each letter occurs $q$ times per block. We can already see a difference between the scores at length 12.

\medskip

Here are 2 small traps for the search on words. The first one is visible with one score and the second with the other. We include all the signs so that the reader can try to win a move before reading the proof.

\begin{figure}[!ht]
\centering
\scalebox{1.055}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[ochre] (0.15,0.15) rectangle (5.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (2.8,2.8) {$-$};
\fill[ochre] (5.75,0.15) rectangle (11.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (8.4,2.8) {$-$};
\fill[ochre] (11.35,0.15) rectangle (16.65,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (14,2.8) {$-$};
\fill[sea] (16.95,0.15) rectangle (22.25,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (19.6,2.8) {$+$};
\fill[sea] (22.55,0.15) rectangle (27.85,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (25.2,2.8) {$+$};
\fill[sea] (28.15,0.15) rectangle (33.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (30.8,2.8) {$+$};
\fill[sea] (33.75,0.15) rectangle (39.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (36.4,2.8) {$+$};
\fill[sea] (39.35,0.15) rectangle (44.65,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (42,2.8) {$+$};
\fill[sea] (44.95,0.15) rectangle (50.25,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (47.6,2.8) {$+$};
\fill[sea] (50.55,0.15) rectangle (55.85,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (53.2,2.8) {$+$};
\fill[sea] (56.15,0.15) rectangle (61.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (58.8,2.8) {$+$};
\fill[sea] (61.75,0.15) rectangle (67.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (64.4,2.8) {$+$};
\fill[ochre] (0.15,5.75) rectangle (5.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (2.8,8.4) {$-$};
\fill[ochre] (5.75,5.75) rectangle (11.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (8.4,8.4) {$-$};
\fill[sea] (11.35,5.75) rectangle (16.65,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (14,8.4) {$+$};
\fill[ochre] (16.95,5.75) rectangle (22.25,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (19.6,8.4) {$-$};
\fill[sea] (22.55,5.75) rectangle (27.85,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (25.2,8.4) {$+$};
\fill[ochre] (28.15,5.75) rectangle (33.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (30.8,8.4) {$-$};
\fill[ochre] (33.75,5.75) rectangle (39.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (36.4,8.4) {$-$};
\fill[sea] (39.35,5.75) rectangle (44.65,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (42,8.4) {$+$};
\fill[sea] (44.95,5.75) rectangle (50.25,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (47.6,8.4) {$+$};
\fill[sea] (50.55,5.75) rectangle (55.85,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (53.2,8.4) {$+$};
\fill[sea] (56.15,5.75) rectangle (61.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (58.8,8.4) {$+$};
\fill[sea] (61.75,5.75) rectangle (67.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (64.4,8.4) {$+$};
\fill[ochre] (0.15,11.35) rectangle (5.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (2.8,14) {$-$};
\fill[ochre] (5.75,11.35) rectangle (11.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (8.4,14) {$-$};
\fill[sea] (11.35,11.35) rectangle (16.65,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (14,14) {$+$};
\fill[ochre] (16.95,11.35) rectangle (22.25,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (19.6,14) {$-$};
\fill[sea] (22.55,11.35) rectangle (27.85,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (25.2,14) {$+$};
\fill[ochre] (28.15,11.35) rectangle (33.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (30.8,14) {$-$};
\fill[ochre] (33.75,11.35) rectangle (39.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (36.4,14) {$-$};
\fill[sea] (39.35,11.35) rectangle (44.65,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (42,14) {$+$};
\fill[sea] (44.95,11.35) rectangle (50.25,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (47.6,14) {$+$};
\fill[sea] (50.55,11.35) rectangle (55.85,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (53.2,14) {$+$};
\fill[sea] (56.15,11.35) rectangle (61.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (58.8,14) {$+$};
\fill[sea] (61.75,11.35) rectangle (67.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (64.4,14) {$+$};
\fill[ochre] (0.15,16.95) rectangle (5.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (2.8,19.6) {$-$};
\fill[ochre] (5.75,16.95) rectangle (11.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (8.4,19.6) {$-$};
\fill[sea] (11.35,16.95) rectangle (16.65,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (14,19.6) {$+$};
\fill[sea] (16.95,16.95) rectangle (22.25,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (19.6,19.6) {$+$};
\fill[ochre] (22.55,16.95) rectangle (27.85,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (25.2,19.6) {$-$};
\fill[ochre] (28.15,16.95) rectangle (33.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (30.8,19.6) {$-$};
\fill[sea] (33.75,16.95) rectangle (39.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (36.4,19.6) {$+$};
\fill[ochre] (39.35,16.95) rectangle (44.65,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (42,19.6) {$-$};
\fill[sea] (44.95,16.95) rectangle (50.25,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (47.6,19.6) {$+$};
\fill[ochre] (50.55,16.95) rectangle (55.85,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (53.2,19.6) {$-$};
\fill[sea] (56.15,16.95) rectangle (61.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (58.8,19.6) {$+$};
\fill[sea] (61.75,16.95) rectangle (67.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (64.4,19.6) {$+$};
\draw[berry,line width=1.2pt] (5.6,0) rectangle (11.2,5.6);
\node at (33.6,28) {$e=5$};
\fill[ochre] (77.15,0.15) rectangle (82.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (79.8,2.8) {$-$};
\fill[ochre] (82.75,0.15) rectangle (88.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (85.4,2.8) {$-$};
\fill[ochre] (88.35,0.15) rectangle (93.65,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (91,2.8) {$-$};
\fill[ochre] (93.95,0.15) rectangle (99.25,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (96.6,2.8) {$-$};
\fill[sea] (99.55,0.15) rectangle (104.85,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (102.2,2.8) {$+$};
\fill[sea] (105.15,0.15) rectangle (110.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (107.8,2.8) {$+$};
\fill[sea] (110.75,0.15) rectangle (116.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (113.4,2.8) {$+$};
\fill[sea] (116.35,0.15) rectangle (121.65,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (119,2.8) {$+$};
\fill[sea] (121.95,0.15) rectangle (127.25,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (124.6,2.8) {$+$};
\fill[sea] (127.55,0.15) rectangle (132.85,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (130.2,2.8) {$+$};
\fill[sea] (133.15,0.15) rectangle (138.45,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (135.8,2.8) {$+$};
\fill[sea] (138.75,0.15) rectangle (144.05,5.45);
\node[white,inner sep=0pt,font=\footnotesize] at (141.4,2.8) {$+$};
\fill[ochre] (77.15,5.75) rectangle (82.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (79.8,8.4) {$-$};
\fill[ochre] (82.75,5.75) rectangle (88.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (85.4,8.4) {$-$};
\fill[sea] (88.35,5.75) rectangle (93.65,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (91,8.4) {$+$};
\fill[sea] (93.95,5.75) rectangle (99.25,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (96.6,8.4) {$+$};
\fill[sea] (99.55,5.75) rectangle (104.85,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (102.2,8.4) {$+$};
\fill[sea] (105.15,5.75) rectangle (110.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (107.8,8.4) {$+$};
\fill[ochre] (110.75,5.75) rectangle (116.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (113.4,8.4) {$-$};
\fill[sea] (116.35,5.75) rectangle (121.65,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (119,8.4) {$+$};
\fill[sea] (121.95,5.75) rectangle (127.25,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (124.6,8.4) {$+$};
\fill[sea] (127.55,5.75) rectangle (132.85,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (130.2,8.4) {$+$};
\fill[sea] (133.15,5.75) rectangle (138.45,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (135.8,8.4) {$+$};
\fill[sea] (138.75,5.75) rectangle (144.05,11.05);
\node[white,inner sep=0pt,font=\footnotesize] at (141.4,8.4) {$+$};
\fill[ochre] (77.15,11.35) rectangle (82.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (79.8,14) {$-$};
\fill[ochre] (82.75,11.35) rectangle (88.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (85.4,14) {$-$};
\fill[sea] (88.35,11.35) rectangle (93.65,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (91,14) {$+$};
\fill[sea] (93.95,11.35) rectangle (99.25,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (96.6,14) {$+$};
\fill[ochre] (99.55,11.35) rectangle (104.85,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (102.2,14) {$-$};
\fill[ochre] (105.15,11.35) rectangle (110.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (107.8,14) {$-$};
\fill[sea] (110.75,11.35) rectangle (116.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (113.4,14) {$+$};
\fill[ochre] (116.35,11.35) rectangle (121.65,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (119,14) {$-$};
\fill[sea] (121.95,11.35) rectangle (127.25,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (124.6,14) {$+$};
\fill[ochre] (127.55,11.35) rectangle (132.85,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (130.2,14) {$-$};
\fill[sea] (133.15,11.35) rectangle (138.45,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (135.8,14) {$+$};
\fill[sea] (138.75,11.35) rectangle (144.05,16.65);
\node[white,inner sep=0pt,font=\footnotesize] at (141.4,14) {$+$};
\fill[ochre] (77.15,16.95) rectangle (82.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (79.8,19.6) {$-$};
\fill[ochre] (82.75,16.95) rectangle (88.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (85.4,19.6) {$-$};
\fill[sea] (88.35,16.95) rectangle (93.65,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (91,19.6) {$+$};
\fill[sea] (93.95,16.95) rectangle (99.25,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (96.6,19.6) {$+$};
\fill[ochre] (99.55,16.95) rectangle (104.85,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (102.2,19.6) {$-$};
\fill[ochre] (105.15,16.95) rectangle (110.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (107.8,19.6) {$-$};
\fill[sea] (110.75,16.95) rectangle (116.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (113.4,19.6) {$+$};
\fill[ochre] (116.35,16.95) rectangle (121.65,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (119,19.6) {$-$};
\fill[sea] (121.95,16.95) rectangle (127.25,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (124.6,19.6) {$+$};
\fill[ochre] (127.55,16.95) rectangle (132.85,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (130.2,19.6) {$-$};
\fill[sea] (133.15,16.95) rectangle (138.45,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (135.8,19.6) {$+$};
\fill[sea] (138.75,16.95) rectangle (144.05,22.25);
\node[white,inner sep=0pt,font=\footnotesize] at (141.4,19.6) {$+$};
\draw[berry,line width=1.2pt] (77,11.2) rectangle (82.6,16.8);
\node at (110.6,28) {$e=7$};
\end{tikzpicture}%
}
\caption{The outlined sign on the left improves the determinant. The one on the right improves the Gram error. The first letter is bit 0.}
\end{figure}

\begin{prop}
At order $48$, with one letter flip as a move, there is a strict local minimum of squared Gram error admitting a determinant improvement, and a strict local maximum of absolute determinant admitting a squared error improvement.
\end{prop}
\begin{proof}
Encode a word by the integer whose bit $j$ is 1 when $a(j)=-1$, starting at bit zero. Put $u(t)=\sum_rP_{a_r}(t)/4$, $e=\sum_{t\ne0}u(t)^2$ and let $d$ be the determinant of the circulant with first row $u$. Its eigenvalues are $qz_k$, so $E(H)=16Ne$ and $|\det H|=4^{2q}d^2$, with $d\geq 0$.

Here are the integer calculations, with primes denoting the 48 neighbors.
\begin{center}
\begin{tabular}{lrrrr}
\toprule
Words & $e$ & $\min e'$ & $d$ & $\max d'$\\
\midrule
$(7,107,107,691)$ & 5&6&7096803630917&7142515200000\\
$(15,67,691,691)$ &7&6&6779695852800&6718464000000\\
\bottomrule
\end{tabular}
\end{center}
For reproducibility, for each word in turn and each $0\leq j<12$ toggle its bit $j$, recompute the 12 cyclic sums, then take the determinant by integer elimination. Equivalently, for $t\ne0$ change $4u(t)$ by
\[
 -2a(j)\big(a(j+t)+a(j-t)\big).
\]
In the first row flipping bit 1 of 7 improves the determinant. In the second row flipping bit 0 of a 691 improves the squared error. The two strict comparisons follow from the other extrema in the table.
\end{proof}

Thus even though both scores solve the same global problem, changing scores can rescue a run in either direction. A natural algorithm is to try the other score when the first one stops, keeping a record of the visited quadruples to prevent returns.

We tried this. Start from 4 independent uniform words of length 12. Inspect the 48 neighbors, in word order and then in increasing bit order, skipping visited quadruples. Take the best strict improvement for the preferred score, using the first in case of equality. If there is none, either stop or take the best strict improvement for the other score. After such a move we give priority to the original score again. Stop at a solution, at a scan giving no move, or after 64 scans.

\medskip

For a quick integer implementation write $u(0),\ldots,u(6)=a,b,c,f,g,h,l$, respectively. Symmetry gives the other 5 entries. If $\lambda_j$ are the eigenvalues in frequency order, the calculation reduces to
\[
 \begin{aligned}
 \lambda_0&=a+2(b+c+f+g+h)+l,\\
 \lambda_6&=a+2(-b+c-f+g-h)+l,\\
 \lambda_2&=a+b-c-2f-g+h+l,\\
 \lambda_3&=a-2c+2g-l,\qquad
 \lambda_4=a-b-c+2f-g-h+l,\\
 \lambda_1\lambda_5&=(a+c-g-l)^2-3(b-h)^2.
 \end{aligned}
\]
Indeed $\lambda_j=a+(-1)^jl+2\sum_{t=1}^5u(t)\cos(\pi jt/6)$. Thus $d=\lambda_0\lambda_6(\lambda_1\lambda_2\lambda_3\lambda_4\lambda_5)^2$ is computed without logarithms or rounding.

Here are the results on the same 10000 starts. The last column counts runs using at least one move selected by the second score. No run exhausted the limit.
\begin{center}
\renewcommand{\arraystretch}{1.14}
\begin{tabular}{lrrr}
\toprule
Preference & Solutions & Mean scans & Used second score\\
\midrule
$e$ alone &3654&4.4651&0\\
$e$ then $d$ &3658&4.4675&9\\
$d$ alone &3665&4.4466&0\\
$d$ then $e$ &3665&4.4466&0\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\scalebox{1.055}{%
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (8,36.378) rectangle (12,38);
\fill[ochre] (12.3,36.378) rectangle (16.3,38);
\node at (12,42) {$1$};
\fill[sea] (20,26.583) rectangle (24,38);
\fill[ochre] (24.3,26.427) rectangle (28.3,38);
\node at (24,42) {$2$};
\fill[sea] (32,9.488) rectangle (36,38);
\fill[ochre] (36.3,9.8) rectangle (40.3,38);
\node at (36,42) {$3$};
\fill[sea] (44,3) rectangle (48,38);
\fill[ochre] (48.3,3) rectangle (52.3,38);
\node at (48,42) {$4$};
\fill[sea] (56,16.32) rectangle (60,38);
\fill[ochre] (60.3,15.509) rectangle (64.3,38);
\node at (60,42) {$5$};
\fill[sea] (68,27.675) rectangle (72,38);
\fill[ochre] (72.3,27.332) rectangle (76.3,38);
\node at (72,42) {$6$};
\fill[sea] (80,33.945) rectangle (84,38);
\fill[ochre] (84.3,34.444) rectangle (88.3,38);
\node at (84,42) {$7$};
\fill[sea] (92,37.158) rectangle (96,38);
\fill[ochre] (96.3,37.158) rectangle (100.3,38);
\node at (96,42) {$8$};
\fill[sea] (104,37.657) rectangle (108,38);
\fill[ochre] (108.3,37.782) rectangle (112.3,38);
\node at (108,42) {$9$};
\fill[sea] (116,37.938) rectangle (120,38);
\fill[ochre] (120.3,37.938) rectangle (124.3,38);
\node at (120,42) {$10$};
\fill[sea] (128,37.938) rectangle (132,38);
\fill[ochre] (132.3,37.969) rectangle (136.3,38);
\node at (132,42) {$\geq11$};
\draw[ink] (5,38)--(141,38);
\node[sea] at (99,7) {$e$ alone};
\node[ochre] at (122,7) {$d$ alone};
\node[left] at (4,38) {0};
\draw[black!20,dotted] (5,38)--(140,38);
\node[left] at (4,22.403) {500};
\draw[black!20,dotted] (5,22.403)--(140,22.403);
\node[left] at (4,6.806) {1000};
\draw[black!20,dotted] (5,6.806)--(140,6.806);
\end{tikzpicture}%
}
\caption{Successes by number of scans, using only the first score. A scan examines the neighbors of the current quadruple. The 2 histograms are remarkably similar.}
\end{figure}

In this sample switching scores rescues exactly 4 runs in one direction and none in the other. Of the 4 rescues, 2 were among the 996 starts won by the determinant alone, and 2 were missed by both individual searches. The 2 special examples above would have given a rather optimistic impression of this procedure.

There is a more interesting comparison. Of the original starts, 2669 are solved by both single-score searches, 985 by $e$ alone, 996 by $d$ alone and 5350 by neither. Running both searches from the beginning solves 4650 cases, at the cost of 2 searches. The difference between making the first few moves differently and trying a new score at the end is quite pronounced here.

\section{The missing word}

Suppose we have chosen 3 of the words. Before searching for the last one we can calculate its required power at every frequency,
\[
 R(k)=4q-\sum_{r=1}^3|\widehat a_r(k)|^2 .
\]
The power spectral density test of Fletcher, Gysin and Seberry \cite{fgs} requires $R(k)\geq0$. At $k=0$ we need a square, since $\widehat a(0)$ is a row sum. The same holds at $q/2$ for even $q$. Fixing the 4 sums restricts us to moves preserving them, such as swaps. We still have a phase problem. Can the 12 bars in Figure~\ref{fig:squares} come from a word?

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[ochre] (0,16.28) rectangle (5.5,39);
\node[font=\footnotesize] at (2.75,43) {$0$};
\node[font=\footnotesize] at (2.75,12.28) {$16$};
\fill[sea] (7,21.96) rectangle (12.5,39);
\node[font=\footnotesize] at (9.75,43) {$1$};
\node[font=\footnotesize] at (9.75,17.96) {$12$};
\fill[sea] (14,33.32) rectangle (19.5,39);
\node[font=\footnotesize] at (16.75,43) {$2$};
\node[font=\footnotesize] at (16.75,29.32) {$4$};
\fill[berry] (21,4.92) rectangle (26.5,39);
\node[font=\footnotesize] at (23.75,43) {$3$};
\node[font=\footnotesize] at (23.75,0.92) {$24$};
\fill[sea] (28,33.32) rectangle (33.5,39);
\node[font=\footnotesize] at (30.75,43) {$4$};
\node[font=\footnotesize] at (30.75,29.32) {$4$};
\fill[sea] (35,21.96) rectangle (40.5,39);
\node[font=\footnotesize] at (37.75,43) {$5$};
\node[font=\footnotesize] at (37.75,17.96) {$12$};
\fill[ochre] (42,16.28) rectangle (47.5,39);
\node[font=\footnotesize] at (44.75,43) {$6$};
\node[font=\footnotesize] at (44.75,12.28) {$16$};
\fill[sea] (49,21.96) rectangle (54.5,39);
\node[font=\footnotesize] at (51.75,43) {$7$};
\node[font=\footnotesize] at (51.75,17.96) {$12$};
\fill[sea] (56,33.32) rectangle (61.5,39);
\node[font=\footnotesize] at (58.75,43) {$8$};
\node[font=\footnotesize] at (58.75,29.32) {$4$};
\fill[berry] (63,4.92) rectangle (68.5,39);
\node[font=\footnotesize] at (65.75,43) {$9$};
\node[font=\footnotesize] at (65.75,0.92) {$24$};
\fill[sea] (70,33.32) rectangle (75.5,39);
\node[font=\footnotesize] at (72.75,43) {$10$};
\node[font=\footnotesize] at (72.75,29.32) {$4$};
\fill[sea] (77,21.96) rectangle (82.5,39);
\node[font=\footnotesize] at (79.75,43) {$11$};
\node[font=\footnotesize] at (79.75,17.96) {$12$};
\fill[sea] (95,13) circle[radius=0.38mm];
\fill[sea] (95,17) circle[radius=0.38mm];
\fill[sea] (95,21) circle[radius=0.38mm];
\fill[sea] (95,25) circle[radius=0.38mm];
\fill[sea] (95,29) circle[radius=0.38mm];
\fill[sea] (99,5) circle[radius=0.38mm];
\fill[sea] (99,9) circle[radius=0.38mm];
\fill[sea] (99,13) circle[radius=0.38mm];
\fill[sea] (99,17) circle[radius=0.38mm];
\fill[sea] (99,21) circle[radius=0.38mm];
\fill[sea] (99,25) circle[radius=0.38mm];
\fill[sea] (99,29) circle[radius=0.38mm];
\fill[sea] (99,33) circle[radius=0.38mm];
\fill[sea] (99,37) circle[radius=0.38mm];
\fill[sea] (103,5) circle[radius=0.38mm];
\fill[sea] (103,9) circle[radius=0.38mm];
\fill[sea] (103,13) circle[radius=0.38mm];
\fill[sea] (103,17) circle[radius=0.38mm];
\fill[sea] (103,21) circle[radius=0.38mm];
\fill[sea] (103,25) circle[radius=0.38mm];
\fill[sea] (103,29) circle[radius=0.38mm];
\fill[sea] (103,33) circle[radius=0.38mm];
\fill[sea] (103,37) circle[radius=0.38mm];
\fill[sea] (107,1) circle[radius=0.38mm];
\fill[sea] (107,5) circle[radius=0.38mm];
\fill[sea] (107,9) circle[radius=0.38mm];
\fill[sea] (107,13) circle[radius=0.38mm];
\fill[sea] (107,17) circle[radius=0.38mm];
\fill[sea] (107,21) circle[radius=0.38mm];
\fill[sea] (107,25) circle[radius=0.38mm];
\fill[sea] (107,29) circle[radius=0.38mm];
\fill[sea] (107,33) circle[radius=0.38mm];
\fill[sea] (107,37) circle[radius=0.38mm];
\fill[sea] (107,41) circle[radius=0.38mm];
\fill[sea] (111,1) circle[radius=0.38mm];
\fill[sea] (111,5) circle[radius=0.38mm];
\fill[sea] (111,9) circle[radius=0.38mm];
\fill[sea] (111,13) circle[radius=0.38mm];
\fill[sea] (111,17) circle[radius=0.38mm];
\fill[sea] (111,21) circle[radius=0.38mm];
\fill[sea] (111,25) circle[radius=0.38mm];
\fill[sea] (111,29) circle[radius=0.38mm];
\fill[sea] (111,33) circle[radius=0.38mm];
\fill[sea] (111,37) circle[radius=0.38mm];
\fill[sea] (111,41) circle[radius=0.38mm];
\fill[sea] (115,1) circle[radius=0.38mm];
\fill[sea] (115,5) circle[radius=0.38mm];
\fill[sea] (115,9) circle[radius=0.38mm];
\fill[sea] (115,13) circle[radius=0.38mm];
\fill[sea] (115,17) circle[radius=0.38mm];
\fill[sea] (115,21) circle[radius=0.38mm];
\fill[sea] (115,25) circle[radius=0.38mm];
\fill[sea] (115,29) circle[radius=0.38mm];
\fill[sea] (115,33) circle[radius=0.38mm];
\fill[sea] (115,37) circle[radius=0.38mm];
\fill[sea] (115,41) circle[radius=0.38mm];
\fill[sea] (119,1) circle[radius=0.38mm];
\fill[sea] (119,5) circle[radius=0.38mm];
\fill[sea] (119,9) circle[radius=0.38mm];
\fill[sea] (119,13) circle[radius=0.38mm];
\fill[sea] (119,17) circle[radius=0.38mm];
\fill[sea] (119,21) circle[radius=0.38mm];
\fill[sea] (119,25) circle[radius=0.38mm];
\fill[sea] (119,29) circle[radius=0.38mm];
\fill[sea] (119,33) circle[radius=0.38mm];
\fill[sea] (119,37) circle[radius=0.38mm];
\fill[sea] (119,41) circle[radius=0.38mm];
\fill[sea] (123,1) circle[radius=0.38mm];
\fill[sea] (123,5) circle[radius=0.38mm];
\fill[sea] (123,9) circle[radius=0.38mm];
\fill[sea] (123,13) circle[radius=0.38mm];
\fill[sea] (123,17) circle[radius=0.38mm];
\fill[sea] (123,21) circle[radius=0.38mm];
\fill[sea] (123,25) circle[radius=0.38mm];
\fill[sea] (123,29) circle[radius=0.38mm];
\fill[sea] (123,33) circle[radius=0.38mm];
\fill[sea] (123,37) circle[radius=0.38mm];
\fill[sea] (123,41) circle[radius=0.38mm];
\fill[sea] (127,5) circle[radius=0.38mm];
\fill[sea] (127,9) circle[radius=0.38mm];
\fill[sea] (127,13) circle[radius=0.38mm];
\fill[sea] (127,17) circle[radius=0.38mm];
\fill[sea] (127,21) circle[radius=0.38mm];
\fill[sea] (127,25) circle[radius=0.38mm];
\fill[sea] (127,29) circle[radius=0.38mm];
\fill[sea] (127,33) circle[radius=0.38mm];
\fill[sea] (127,37) circle[radius=0.38mm];
\fill[sea] (131,5) circle[radius=0.38mm];
\fill[sea] (131,9) circle[radius=0.38mm];
\fill[sea] (131,13) circle[radius=0.38mm];
\fill[sea] (131,17) circle[radius=0.38mm];
\fill[sea] (131,21) circle[radius=0.38mm];
\fill[sea] (131,25) circle[radius=0.38mm];
\fill[sea] (131,29) circle[radius=0.38mm];
\fill[sea] (131,33) circle[radius=0.38mm];
\fill[sea] (131,37) circle[radius=0.38mm];
\fill[sea] (135,13) circle[radius=0.38mm];
\fill[sea] (135,17) circle[radius=0.38mm];
\fill[sea] (135,21) circle[radius=0.38mm];
\fill[sea] (135,25) circle[radius=0.38mm];
\fill[sea] (135,29) circle[radius=0.38mm];
\draw[berry,thick] (115,21) circle[radius=19.596mm];\node at (115,47) {$x^2+y^2=24$};
\end{tikzpicture}
\caption{The 12 required powers. The orange bars are squares. Each red bar calls for a lattice point on the red circle. The circle comes tantalizingly close to $(5,0)$.}
\label{fig:squares}
\end{figure}

\begin{prop}
If $4\mid q$, the residual $R(q/4)$ must be a sum of $2$ integer squares. At length $12$ the positivity tests and the square tests at the real frequencies together do not imply this condition.
\end{prop}
\begin{proof}
At $q/4$ the Fourier coefficient is a Gaussian integer. For the counterexample take 3 words with negative positions
\[
 \{2,4,5,8,9,11\},\qquad \{4,6,10,11\},\qquad \{7,9,10,11\}.
\]
Subtracting their autocorrelations from $48\delta_0$ gives the required fourth autocorrelation
\[
 (12,0,0,0,4,0,-4,0,4,0,0,0).
\]
Its transform is $12+8\cos(2\pi k/3)-4(-1)^k$, giving
\[
 (16,12,4,24,4,12,16,12,4,24,4,12).
\]
But 24 is not a sum of 2 squares. Modulo 3 both summands would have to vanish, making the sum divisible by 9.
\end{proof}

There are only $2^{12}=4096$ words to try in this example. The little calculation saves all 4096 trials, using just one of the red bars in Figure~\ref{fig:squares}. We could have made the test without calculating a single cosine. We only need the 4 sums of signs in the 4 residue classes modulo 4.

\medskip

Here is the compression of \DJ okovi\'c and Kotsireas \cite{dk}. Group the signs by residue classes modulo a divisor of $q$.

\begin{prop}
Let $d\mid q$ and $l=q/d$. The possible powers at the frequencies $kq/d$, $0\leq k<d$, taken together, are exactly
\[
 \left(\left|\sum_{j=0}^{d-1}b_j e^{-2\pi ijk/d}\right|^2\right)_{0\leq k<d}
\]
as $b$ runs over $\{-l,-l+2,\ldots,l\}^d$.
\end{prop}
\begin{proof}
Take $b_j$ to be the sum of the signs in residue class $j$ modulo $d$. Substitution gives the formula. Conversely every one of the indicated sums can be realized using the $l$ places of its class, independently of the other classes.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0,0) rectangle (9.5,8);
\node[white] at (4.75,4) {$+$};
\draw[sea,thick] (4.75,9)--(26,26);
\fill[fern] (10,0) rectangle (19.5,8);
\node[white] at (14.75,4) {$+$};
\draw[fern,thick] (14.75,9)--(48,26);
\fill[ochre] (20,0) rectangle (29.5,8);
\node[white] at (24.75,4) {$-$};
\draw[ochre,thick] (24.75,9)--(70,26);
\fill[berry] (30,0) rectangle (39.5,8);
\node[white] at (34.75,4) {$-$};
\draw[berry,thick] (34.75,9)--(92,26);
\fill[sea] (40,0) rectangle (49.5,8);
\node[white] at (44.75,4) {$+$};
\draw[sea,thick] (44.75,9)--(26,26);
\fill[fern] (50,0) rectangle (59.5,8);
\node[white] at (54.75,4) {$+$};
\draw[fern,thick] (54.75,9)--(48,26);
\fill[ochre] (60,0) rectangle (69.5,8);
\node[white] at (64.75,4) {$-$};
\draw[ochre,thick] (64.75,9)--(70,26);
\fill[berry] (70,0) rectangle (79.5,8);
\node[white] at (74.75,4) {$+$};
\draw[berry,thick] (74.75,9)--(92,26);
\fill[sea] (80,0) rectangle (89.5,8);
\node[white] at (84.75,4) {$-$};
\draw[sea,thick] (84.75,9)--(26,26);
\fill[fern] (90,0) rectangle (99.5,8);
\node[white] at (94.75,4) {$+$};
\draw[fern,thick] (94.75,9)--(48,26);
\fill[ochre] (100,0) rectangle (109.5,8);
\node[white] at (104.75,4) {$-$};
\draw[ochre,thick] (104.75,9)--(70,26);
\fill[berry] (110,0) rectangle (119.5,8);
\node[white] at (114.75,4) {$-$};
\draw[berry,thick] (114.75,9)--(92,26);
\fill[sea] (26,29) circle[radius=4.5mm];
\node[white] at (26,29) {$1$};
\fill[fern] (48,29) circle[radius=4.5mm];
\node[white] at (48,29) {$3$};
\fill[ochre] (70,29) circle[radius=4.5mm];
\node[white] at (70,29) {$-3$};
\fill[berry] (92,29) circle[radius=4.5mm];
\node[white] at (92,29) {$-1$};
\end{tikzpicture}
\caption{A word of length 12 compressed to length 4. We add the signs of each color. We lose information about the order inside each pile, but none about the powers at $0,3,6,9$.}
\end{figure}

One can therefore tabulate these possibilities before looking for the 3 words. At $d=q$ the test is the original search, so the interest is at small divisors. Tests at different divisors may call for different words.

Williamson, Yacobi and Zinn-Justin \cite{wyz} also use larger moves. They work with residual powers, perturb phases, transform back and round to signs. A transformer learns from the better sequences found by improvement. The following comparisons illustrate the roles of the family, the starting point and the size of the move.

\medskip

At order 140 an additional symmetry can be fatal. The search for 4 symmetric circulants of length 35 satisfying the power equations has no solution, by \DJ okovi\'c \cite{dj}. Dropping symmetry, local improvement already finds solutions from random starts in \cite{wyz}. At order 148 the authors report about 5000 matrices per hour on an H100 GPU. At 212 their illustrated run took 6 hours to the first solution. The transformer samples themselves gave none, and improvement of the samples was essential. Their largest reported order is 252. The accompanying implementation is available at \href{https://github.com/pzinn/hadamard}{github.com/pzinn/hadamard}.

\medskip

For bordered arrays one can look for a match between 2 lists of partial correlations. Given a target $p$ in an equation $p_1+p_2+p_3+p_4=p$, store $p_1+p_2$ and look up $p-p_3-p_4$. Claude gives an instructive comparison in Table 1 of \cite{claude}. At the very same order 668 the searches with borders of widths 4 and 12 formed an estimated $2^{59}$ and $2^{44}$ pair sums, respectively, up to the first solution. These are counts of sums. A filter discarding unlikely sums in the width-4 search can discard solutions too. The 12 previously open orders below 2000 announced by Alp\"oge, Voinov and Reynolds-Haertle were verified and analyzed by Egan, Kotsireas, London and \'{O} Cath\'ain \cite{egan}.

\section{Which algorithm?}

Let us put several of the preceding ideas on the same small test. We fix the energy $E(Y)=\|YY^t-NI_N\|_F^2$ and allow 2048 proposed moves from each of 500 independent starts per model and order. The 3 models are the following.
\begin{center}
\renewcommand{\arraystretch}{1.13}
\begin{tabular}{lll}
\toprule
Model & Initial data & One proposal\\
\midrule
$F$ & $N^2$ fair signs & flip a uniform entry\\
$S$ & first column positive, others balanced & swap opposite signs in a column\\
$W$ & 4 independent fair words of length $N/4$ & flip a uniform letter\\
\bottomrule
\end{tabular}
\end{center}
The balanced columns are independently uniform, and we pick a uniform column other than the first and a uniform opposite pair in it. The words are used in the Goethals--Seidel array. We run strict descent ($-$) and descent accepting ties ($+$) from the same starts within each model. We count a hit when $E=0$ by the end of the budget, with no restarts inside it.

\begin{center}
\renewcommand{\arraystretch}{1.105}
\begin{tabular}{rrrrrrr}
\toprule
$N$ & $F_-$ & $F_+$ & $S_-$ & $S_+$ & $W_-$ & $W_+$\\
\midrule
8&419&419&497&500&500&500\\
12&112&112&226&348&500&500\\
16&8&8&3&2&500&500\\
20&0&0&0&0&448&500\\
24&0&0&0&0&500&500\\
28&0&0&0&0&419&500\\
32&0&0&0&0&174&174\\
36&0&0&0&0&401&499\\
40&0&0&0&0&281&281\\
44&0&0&0&0&231&449\\
48&0&0&0&0&142&142\\
64&0&0&0&0&7&7\\
\bottomrule
\end{tabular}
\end{center}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[sea] (0,5.994) rectangle (2.4,37);
\node at (4,41) {$8$};
\fill[sea] (11,28.712) rectangle (13.4,37);
\node at (15,41) {$12$};
\fill[sea] (22,36.408) rectangle (24.4,37);
\node at (26,41) {$16$};
\node at (37,41) {$20$};
\node at (48,41) {$24$};
\node at (59,41) {$28$};
\node at (70,41) {$32$};
\node at (81,41) {$36$};
\node at (92,41) {$40$};
\node at (103,41) {$44$};
\node at (114,41) {$48$};
\node at (125,41) {$64$};
\fill[sea] (20,-9) rectangle (26,-6);
\node[right] at (27,-7.5) {$F_+$};
\fill[ochre] (2.8,0) rectangle (5.2,37);
\fill[ochre] (13.8,11.248) rectangle (16.2,37);
\fill[ochre] (24.8,36.852) rectangle (27.2,37);
\fill[ochre] (57,-9) rectangle (63,-6);
\node[right] at (64,-7.5) {$S_+$};
\fill[berry] (5.6,0) rectangle (8,37);
\fill[berry] (16.6,0) rectangle (19,37);
\fill[berry] (27.6,0) rectangle (30,37);
\fill[berry] (38.6,0) rectangle (41,37);
\fill[berry] (49.6,0) rectangle (52,37);
\fill[berry] (60.6,0) rectangle (63,37);
\fill[berry] (71.6,24.124) rectangle (74,37);
\fill[berry] (82.6,0.074) rectangle (85,37);
\fill[berry] (93.6,16.206) rectangle (96,37);
\fill[berry] (104.6,3.774) rectangle (107,37);
\fill[berry] (115.6,26.492) rectangle (118,37);
\fill[berry] (126.6,36.482) rectangle (129,37);
\fill[berry] (94,-9) rectangle (100,-6);
\node[right] at (101,-7.5) {$W_+$};
\draw[ink] (0,37)--(130,37);
\node[left] at (-1,37) {0};
\node[left] at (-1,0) {500};
\end{tikzpicture}
\caption{Hits in 500 starts with ties allowed. At order 20 only the bars for the words remain visible. At order 64 the last bar is down to 7 successes.}
\end{figure}

Some of the repeated numbers have a simple explanation. For a full matrix of even order a single flip can never tie in $E$. For 4 words this depends on the parity of the length.

\begin{thm}
A single flip in a full sign matrix of even order always changes $E$. A single letter flip in a Goethals--Seidel array of order $4q$ always changes $E$ when $q$ is even.
\end{thm}
\begin{proof}
For the full matrix, each of $N-1$ affected products $g$ changes by $2$ or $-2$. Its square changes by $4(1\pm g)$, an odd multiple of 4. We add an odd number of these changes and double the result.

For the words put $b(t)=\sum_rP_{a_r}(t)$ for $t\ne 0$. Each $P_a(t)$ is congruent to $q$ modulo 4 since a word and its translate differ in an even number of places. Thus $b(t)$ is divisible by 4 and $E=N\sum_{t\ne0}b(t)^2$. In the sum divided by 16, the opposite shifts $t,-t$ make equal contributions. The one remaining shift $q/2$ has its $b(t)$ changed by exactly $4$ or $-4$, so the parity of $E/(16N)$ changes.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\draw[sea!24] (23,3)--(23,3);
\draw[sea!24] (23,3)--(33,5.679);
\draw[sea!24] (23,3)--(40.321,13);
\draw[sea!24] (23,3)--(43,23);
\draw[sea!24] (23,3)--(40.321,33);
\draw[sea!24] (23,3)--(33,40.321);
\draw[ochre,thick] (23,3)--(23,43);
\draw[sea!24] (23,3)--(13,40.321);
\draw[sea!24] (23,3)--(5.679,33);
\draw[sea!24] (23,3)--(3,23);
\draw[sea!24] (23,3)--(5.679,13);
\draw[sea!24] (23,3)--(13,5.679);
\fill[berry] (23,3) circle[radius=3.7mm];
\node[white] at (23,3) {$0$};
\fill[sea] (33,5.679) circle[radius=3.7mm];
\node[white] at (33,5.679) {$1$};
\fill[sea] (40.321,13) circle[radius=3.7mm];
\node[white] at (40.321,13) {$2$};
\fill[sea] (43,23) circle[radius=3.7mm];
\node[white] at (43,23) {$3$};
\fill[sea] (40.321,33) circle[radius=3.7mm];
\node[white] at (40.321,33) {$4$};
\fill[sea] (33,40.321) circle[radius=3.7mm];
\node[white] at (33,40.321) {$5$};
\fill[ochre] (23,43) circle[radius=3.7mm];
\node[white] at (23,43) {$6$};
\fill[sea] (13,40.321) circle[radius=3.7mm];
\node[white] at (13,40.321) {$7$};
\fill[sea] (5.679,33) circle[radius=3.7mm];
\node[white] at (5.679,33) {$8$};
\fill[sea] (3,23) circle[radius=3.7mm];
\node[white] at (3,23) {$9$};
\fill[sea] (5.679,13) circle[radius=3.7mm];
\node[white] at (5.679,13) {$10$};
\fill[sea] (13,5.679) circle[radius=3.7mm];
\node[white] at (13,5.679) {$11$};
\node[sea] at (74,3) {$1,11$};
\node at (107,3) {two contributions};
\node[sea] at (74,11) {$2,10$};
\node at (107,11) {two contributions};
\node[sea] at (74,19) {$3,9$};
\node at (107,19) {two contributions};
\node[sea] at (74,27) {$4,8$};
\node at (107,27) {two contributions};
\node[sea] at (74,35) {$5,7$};
\node at (107,35) {two contributions};
\node[ochre] at (74,43) {$6$};
\node at (107,43) {opposite to itself};
\end{tikzpicture}
\caption{A word of length 12. All shifts except 0 and 6 have a distinct partner. Changing the sign at 0 disturbs the unpaired shift 6 as well.}
\end{figure}

For a tie, take 3 copies of $+++$ and one copy of $++-$. Change the first sign of the last word. Both $++-$ and $-+-$ have correlation $-1$ with each nontrivial translate. The 2 sums of correlations stay at $3+3+3-1=8$. We are stuck at the same positive height, but have changed our position.

\medskip

The number of proposals is a natural budget here since each change can be scored with order $N$ arithmetic operations using stored correlations. The model $W$ changes $N$ matrix entries in a proposal, and searches a much smaller family. Its advantage in this experiment is considerable. At order 64 even this choice succeeds only 7 times. We have no way of inferring from a failed run that the chosen family is empty.

With 11 letters the opposite point is missing. This makes a very visible difference at order 44. Letting the machine walk at constant height when it wishes to do so brings the number of successes from 231 to 449. At 48 the 2 versions make exactly the same decisions, provided they are offered the same moves.

\medskip

For an algorithm starting with no prescribed signs one can record $P(T_N\leq b)$, with $T_N$ the work to the first solution and $T_N=\infty$ on failure. A comparison must specify the work unit and the distribution of starts. Recovery from a damaged solution and an exhaustive search in a prescribed family answer other questions. Here is a summary of the obstructions we encountered.
\begin{center}
\begin{tabular}{lll}
\toprule
Search & What can go wrong & What can be tried\\
\midrule
Rows & empty sign kernel & change an earlier row\\
Corners & excessive rank & change the corner\\
Pair and triple tests & incompatible completions & backtrack before detection\\
Erasure recovery & several completions & return the list\\
Determinant and Gram errors & common local optimum & change a group of rows\\
Cooling & high energy barrier & enlarge the moves\\
Circulant words & impossible residual & test small divisors\\
Prescribed symmetries & empty family & relax the symmetry\\
\bottomrule
\end{tabular}
\end{center}

\medskip

The main lesson of the experiments is that the number of entries filled can be a very misleading measure of success. Let us finish by combining two of the algorithms.

\begin{prop}
Suppose we fill by the triple rule until $b$ holes remain and then solve exactly for these holes. Even allowing adaptive visiting, the probability of success is at most
\[
 h_N 2^{b-N^2/16},
\]
so any reserve $b=o(N^2)$ still gives exponentially small success in $N^2$.
\end{prop}
\begin{proof}
For each possible target continue its path hypothetically through the reserve with the ordinary triple test. At least $N^2/16$ entries would have been free, of which at most $b$ are in the reserve. Sum the resulting bounds on prefix probabilities over targets and apply \cite{black}.
\end{proof}

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{5.15}{0.15}{5}{4.7}{
  0+++++++,
  +0++----,
  ++0-++--,
  ++-0--++,
  +-+-0-+-,
  +-+--0-+,
  +--++-0+,
  +--+-++0}
\node at (25,44) {Diagonal};
\Board{55.15}{0.15}{5}{4.7}{
  0+++++++,
  0+++----,
  0+--++--,
  0+----++,
  0-+-+-+-,
  0-+--+-+,
  0--++--+,
  0--+-++-}
\node at (75,44) {Column};
\Board{105.15}{0.15}{5}{4.7}{
  0++00++0,
  +-+-+-+-,
  ++--++--,
  0--0+--+,
  0+++----,
  +-+--+-+,
  ++----++,
  0--+-++-}
\node at (125,44) {Cross with one extra hole};
\end{tikzpicture}
\caption{Three ways of saving 8 places for the end. On a board which still has a solution the first 2 patterns are perfectly safe for triples. The third will give us one last surprise.}
\end{figure}

Let us be quite precise about the choice of the reserve. We ask the exact solver to take over as soon as the remaining places form the prescribed pattern. Its gain is the chance of arriving at a solvable board and then spoiling it with the local rule.

\begin{prop}
If there is at most one hole in each row, handing the board to the exact solver gives no gain over the triple rule. This holds for every order before and after the handover, and also with columns in place of rows.
\end{prop}
\begin{proof}
Fix a completion. In a pair of rows we cannot change just one missing sign, since this would change the scalar product by 2 in absolute value. Thus a finished row forces all the others. If all rows have one hole, try reversing all these signs. If this works, either choice at the first hole gives a genuine solution and all subsequent signs are forced. Otherwise some pair forbids a simultaneous reversal. A triple containing this pair forces the sign in any other row, and the pair forces its own signs.
\end{proof}

\medskip

At order 8 take $H_{ij}=(-1)^{i\cdot j}$ with rows and columns numbered from 0 to 7 in binary. The dot product is taken over $\mathbb F_2$. Erase row 0 on $J=\{0,3,4,7\}$, column 0 on the same set, and entry $(3,3)$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[berry] (2.65,0.15) rectangle (7.975,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (5.312,2.812) {$?$};
\fill[sea] (8.275,0.15) rectangle (13.6,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,2.812) {$+$};
\fill[sea] (13.9,0.15) rectangle (19.225,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,2.812) {$+$};
\fill[mist] (19.525,0.15) rectangle (24.85,5.475);
\fill[mist] (25.15,0.15) rectangle (30.475,5.475);
\fill[sea] (30.775,0.15) rectangle (36.1,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,2.812) {$+$};
\fill[sea] (36.4,0.15) rectangle (41.725,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,2.812) {$+$};
\fill[mist] (42.025,0.15) rectangle (47.35,5.475);
\fill[sea] (2.65,5.775) rectangle (7.975,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (5.312,8.438) {$+$};
\fill[ochre] (8.275,5.775) rectangle (13.6,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,8.438) {$-$};
\fill[sea] (13.9,5.775) rectangle (19.225,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,8.438) {$+$};
\fill[ochre] (19.525,5.775) rectangle (24.85,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,8.438) {$-$};
\fill[sea] (25.15,5.775) rectangle (30.475,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,8.438) {$+$};
\fill[ochre] (30.775,5.775) rectangle (36.1,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,8.438) {$-$};
\fill[sea] (36.4,5.775) rectangle (41.725,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,8.438) {$+$};
\fill[ochre] (42.025,5.775) rectangle (47.35,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,8.438) {$-$};
\fill[sea] (2.65,11.4) rectangle (7.975,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (5.312,14.062) {$+$};
\fill[sea] (8.275,11.4) rectangle (13.6,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,14.062) {$+$};
\fill[ochre] (13.9,11.4) rectangle (19.225,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,14.062) {$-$};
\fill[ochre] (19.525,11.4) rectangle (24.85,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,14.062) {$-$};
\fill[sea] (25.15,11.4) rectangle (30.475,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,14.062) {$+$};
\fill[sea] (30.775,11.4) rectangle (36.1,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,14.062) {$+$};
\fill[ochre] (36.4,11.4) rectangle (41.725,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,14.062) {$-$};
\fill[ochre] (42.025,11.4) rectangle (47.35,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,14.062) {$-$};
\fill[mist] (2.65,17.025) rectangle (7.975,22.35);
\fill[ochre] (8.275,17.025) rectangle (13.6,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,19.688) {$-$};
\fill[ochre] (13.9,17.025) rectangle (19.225,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,19.688) {$-$};
\fill[mist] (19.525,17.025) rectangle (24.85,22.35);
\fill[sea] (25.15,17.025) rectangle (30.475,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,19.688) {$+$};
\fill[ochre] (30.775,17.025) rectangle (36.1,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,19.688) {$-$};
\fill[ochre] (36.4,17.025) rectangle (41.725,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,19.688) {$-$};
\fill[sea] (42.025,17.025) rectangle (47.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,19.688) {$+$};
\fill[mist] (2.65,22.65) rectangle (7.975,27.975);
\fill[sea] (8.275,22.65) rectangle (13.6,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,25.312) {$+$};
\fill[sea] (13.9,22.65) rectangle (19.225,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,25.312) {$+$};
\fill[sea] (19.525,22.65) rectangle (24.85,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,25.312) {$+$};
\fill[ochre] (25.15,22.65) rectangle (30.475,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,25.312) {$-$};
\fill[ochre] (30.775,22.65) rectangle (36.1,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,25.312) {$-$};
\fill[ochre] (36.4,22.65) rectangle (41.725,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,25.312) {$-$};
\fill[ochre] (42.025,22.65) rectangle (47.35,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,25.312) {$-$};
\fill[sea] (2.65,28.275) rectangle (7.975,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (5.312,30.938) {$+$};
\fill[ochre] (8.275,28.275) rectangle (13.6,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,30.938) {$-$};
\fill[sea] (13.9,28.275) rectangle (19.225,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,30.938) {$+$};
\fill[ochre] (19.525,28.275) rectangle (24.85,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,30.938) {$-$};
\fill[ochre] (25.15,28.275) rectangle (30.475,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,30.938) {$-$};
\fill[sea] (30.775,28.275) rectangle (36.1,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,30.938) {$+$};
\fill[ochre] (36.4,28.275) rectangle (41.725,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,30.938) {$-$};
\fill[sea] (42.025,28.275) rectangle (47.35,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,30.938) {$+$};
\fill[sea] (2.65,33.9) rectangle (7.975,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (5.312,36.562) {$+$};
\fill[sea] (8.275,33.9) rectangle (13.6,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,36.562) {$+$};
\fill[ochre] (13.9,33.9) rectangle (19.225,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,36.562) {$-$};
\fill[ochre] (19.525,33.9) rectangle (24.85,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,36.562) {$-$};
\fill[ochre] (25.15,33.9) rectangle (30.475,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,36.562) {$-$};
\fill[ochre] (30.775,33.9) rectangle (36.1,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,36.562) {$-$};
\fill[sea] (36.4,33.9) rectangle (41.725,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,36.562) {$+$};
\fill[sea] (42.025,33.9) rectangle (47.35,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,36.562) {$+$};
\fill[mist] (2.65,39.525) rectangle (7.975,44.85);
\fill[ochre] (8.275,39.525) rectangle (13.6,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (10.938,42.188) {$-$};
\fill[ochre] (13.9,39.525) rectangle (19.225,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (16.562,42.188) {$-$};
\fill[sea] (19.525,39.525) rectangle (24.85,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (22.188,42.188) {$+$};
\fill[ochre] (25.15,39.525) rectangle (30.475,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (27.812,42.188) {$-$};
\fill[sea] (30.775,39.525) rectangle (36.1,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (33.438,42.188) {$+$};
\fill[sea] (36.4,39.525) rectangle (41.725,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (39.062,42.188) {$+$};
\fill[ochre] (42.025,39.525) rectangle (47.35,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (44.688,42.188) {$-$};
\node at (25,49) {Which sign?};
\fill[mist] (52.65,0.15) rectangle (57.975,5.475);
\fill[sea] (58.275,0.15) rectangle (63.6,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,2.812) {$+$};
\fill[sea] (63.9,0.15) rectangle (69.225,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,2.812) {$+$};
\fill[mist] (69.525,0.15) rectangle (74.85,5.475);
\fill[mist] (75.15,0.15) rectangle (80.475,5.475);
\fill[sea] (80.775,0.15) rectangle (86.1,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,2.812) {$+$};
\fill[sea] (86.4,0.15) rectangle (91.725,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,2.812) {$+$};
\fill[mist] (92.025,0.15) rectangle (97.35,5.475);
\fill[sea] (52.65,5.775) rectangle (57.975,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,8.438) {$+$};
\fill[ochre] (58.275,5.775) rectangle (63.6,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,8.438) {$-$};
\fill[sea] (63.9,5.775) rectangle (69.225,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,8.438) {$+$};
\fill[ochre] (69.525,5.775) rectangle (74.85,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,8.438) {$-$};
\fill[sea] (75.15,5.775) rectangle (80.475,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,8.438) {$+$};
\fill[ochre] (80.775,5.775) rectangle (86.1,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,8.438) {$-$};
\fill[sea] (86.4,5.775) rectangle (91.725,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,8.438) {$+$};
\fill[ochre] (92.025,5.775) rectangle (97.35,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,8.438) {$-$};
\fill[sea] (52.65,11.4) rectangle (57.975,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,14.062) {$+$};
\fill[sea] (58.275,11.4) rectangle (63.6,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,14.062) {$+$};
\fill[ochre] (63.9,11.4) rectangle (69.225,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,14.062) {$-$};
\fill[ochre] (69.525,11.4) rectangle (74.85,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,14.062) {$-$};
\fill[sea] (75.15,11.4) rectangle (80.475,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,14.062) {$+$};
\fill[sea] (80.775,11.4) rectangle (86.1,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,14.062) {$+$};
\fill[ochre] (86.4,11.4) rectangle (91.725,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,14.062) {$-$};
\fill[ochre] (92.025,11.4) rectangle (97.35,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,14.062) {$-$};
\fill[mist] (52.65,17.025) rectangle (57.975,22.35);
\fill[ochre] (58.275,17.025) rectangle (63.6,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,19.688) {$-$};
\fill[ochre] (63.9,17.025) rectangle (69.225,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,19.688) {$-$};
\fill[mist] (69.525,17.025) rectangle (74.85,22.35);
\fill[sea] (75.15,17.025) rectangle (80.475,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,19.688) {$+$};
\fill[ochre] (80.775,17.025) rectangle (86.1,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,19.688) {$-$};
\fill[ochre] (86.4,17.025) rectangle (91.725,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,19.688) {$-$};
\fill[sea] (92.025,17.025) rectangle (97.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,19.688) {$+$};
\fill[sea] (52.65,22.65) rectangle (57.975,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,25.312) {$+$};
\fill[sea] (58.275,22.65) rectangle (63.6,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,25.312) {$+$};
\fill[sea] (63.9,22.65) rectangle (69.225,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,25.312) {$+$};
\fill[sea] (69.525,22.65) rectangle (74.85,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,25.312) {$+$};
\fill[ochre] (75.15,22.65) rectangle (80.475,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,25.312) {$-$};
\fill[ochre] (80.775,22.65) rectangle (86.1,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,25.312) {$-$};
\fill[ochre] (86.4,22.65) rectangle (91.725,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,25.312) {$-$};
\fill[ochre] (92.025,22.65) rectangle (97.35,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,25.312) {$-$};
\fill[sea] (52.65,28.275) rectangle (57.975,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,30.938) {$+$};
\fill[ochre] (58.275,28.275) rectangle (63.6,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,30.938) {$-$};
\fill[sea] (63.9,28.275) rectangle (69.225,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,30.938) {$+$};
\fill[ochre] (69.525,28.275) rectangle (74.85,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,30.938) {$-$};
\fill[ochre] (75.15,28.275) rectangle (80.475,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,30.938) {$-$};
\fill[sea] (80.775,28.275) rectangle (86.1,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,30.938) {$+$};
\fill[ochre] (86.4,28.275) rectangle (91.725,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,30.938) {$-$};
\fill[sea] (92.025,28.275) rectangle (97.35,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,30.938) {$+$};
\fill[sea] (52.65,33.9) rectangle (57.975,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,36.562) {$+$};
\fill[sea] (58.275,33.9) rectangle (63.6,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,36.562) {$+$};
\fill[ochre] (63.9,33.9) rectangle (69.225,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,36.562) {$-$};
\fill[ochre] (69.525,33.9) rectangle (74.85,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,36.562) {$-$};
\fill[ochre] (75.15,33.9) rectangle (80.475,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,36.562) {$-$};
\fill[ochre] (80.775,33.9) rectangle (86.1,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,36.562) {$-$};
\fill[sea] (86.4,33.9) rectangle (91.725,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,36.562) {$+$};
\fill[sea] (92.025,33.9) rectangle (97.35,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,36.562) {$+$};
\fill[sea] (52.65,39.525) rectangle (57.975,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (55.312,42.188) {$+$};
\fill[ochre] (58.275,39.525) rectangle (63.6,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (60.938,42.188) {$-$};
\fill[ochre] (63.9,39.525) rectangle (69.225,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (66.562,42.188) {$-$};
\fill[sea] (69.525,39.525) rectangle (74.85,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (72.188,42.188) {$+$};
\fill[ochre] (75.15,39.525) rectangle (80.475,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (77.812,42.188) {$-$};
\fill[sea] (80.775,39.525) rectangle (86.1,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (83.438,42.188) {$+$};
\fill[sea] (86.4,39.525) rectangle (91.725,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (89.062,42.188) {$+$};
\fill[ochre] (92.025,39.525) rectangle (97.35,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (94.688,42.188) {$-$};
\node at (75,49) {Rows 4 and 7};
\fill[mist] (102.65,0.15) rectangle (107.975,5.475);
\fill[sea] (108.275,0.15) rectangle (113.6,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,2.812) {$+$};
\fill[sea] (113.9,0.15) rectangle (119.225,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,2.812) {$+$};
\fill[mist] (119.525,0.15) rectangle (124.85,5.475);
\fill[mist] (125.15,0.15) rectangle (130.475,5.475);
\fill[sea] (130.775,0.15) rectangle (136.1,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,2.812) {$+$};
\fill[sea] (136.4,0.15) rectangle (141.725,5.475);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,2.812) {$+$};
\fill[mist] (142.025,0.15) rectangle (147.35,5.475);
\fill[sea] (102.65,5.775) rectangle (107.975,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,8.438) {$+$};
\fill[ochre] (108.275,5.775) rectangle (113.6,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,8.438) {$-$};
\fill[sea] (113.9,5.775) rectangle (119.225,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,8.438) {$+$};
\fill[ochre] (119.525,5.775) rectangle (124.85,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,8.438) {$-$};
\fill[sea] (125.15,5.775) rectangle (130.475,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,8.438) {$+$};
\fill[ochre] (130.775,5.775) rectangle (136.1,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,8.438) {$-$};
\fill[sea] (136.4,5.775) rectangle (141.725,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,8.438) {$+$};
\fill[ochre] (142.025,5.775) rectangle (147.35,11.1);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,8.438) {$-$};
\fill[sea] (102.65,11.4) rectangle (107.975,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,14.062) {$+$};
\fill[sea] (108.275,11.4) rectangle (113.6,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,14.062) {$+$};
\fill[ochre] (113.9,11.4) rectangle (119.225,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,14.062) {$-$};
\fill[ochre] (119.525,11.4) rectangle (124.85,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,14.062) {$-$};
\fill[sea] (125.15,11.4) rectangle (130.475,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,14.062) {$+$};
\fill[sea] (130.775,11.4) rectangle (136.1,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,14.062) {$+$};
\fill[ochre] (136.4,11.4) rectangle (141.725,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,14.062) {$-$};
\fill[ochre] (142.025,11.4) rectangle (147.35,16.725);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,14.062) {$-$};
\fill[sea] (102.65,17.025) rectangle (107.975,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,19.688) {$+$};
\fill[ochre] (108.275,17.025) rectangle (113.6,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,19.688) {$-$};
\fill[ochre] (113.9,17.025) rectangle (119.225,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,19.688) {$-$};
\fill[sea] (119.525,17.025) rectangle (124.85,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,19.688) {$+$};
\fill[sea] (125.15,17.025) rectangle (130.475,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,19.688) {$+$};
\fill[ochre] (130.775,17.025) rectangle (136.1,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,19.688) {$-$};
\fill[ochre] (136.4,17.025) rectangle (141.725,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,19.688) {$-$};
\fill[sea] (142.025,17.025) rectangle (147.35,22.35);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,19.688) {$+$};
\fill[sea] (102.65,22.65) rectangle (107.975,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,25.312) {$+$};
\fill[sea] (108.275,22.65) rectangle (113.6,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,25.312) {$+$};
\fill[sea] (113.9,22.65) rectangle (119.225,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,25.312) {$+$};
\fill[sea] (119.525,22.65) rectangle (124.85,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,25.312) {$+$};
\fill[ochre] (125.15,22.65) rectangle (130.475,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,25.312) {$-$};
\fill[ochre] (130.775,22.65) rectangle (136.1,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,25.312) {$-$};
\fill[ochre] (136.4,22.65) rectangle (141.725,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,25.312) {$-$};
\fill[ochre] (142.025,22.65) rectangle (147.35,27.975);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,25.312) {$-$};
\fill[sea] (102.65,28.275) rectangle (107.975,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,30.938) {$+$};
\fill[ochre] (108.275,28.275) rectangle (113.6,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,30.938) {$-$};
\fill[sea] (113.9,28.275) rectangle (119.225,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,30.938) {$+$};
\fill[ochre] (119.525,28.275) rectangle (124.85,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,30.938) {$-$};
\fill[ochre] (125.15,28.275) rectangle (130.475,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,30.938) {$-$};
\fill[sea] (130.775,28.275) rectangle (136.1,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,30.938) {$+$};
\fill[ochre] (136.4,28.275) rectangle (141.725,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,30.938) {$-$};
\fill[sea] (142.025,28.275) rectangle (147.35,33.6);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,30.938) {$+$};
\fill[sea] (102.65,33.9) rectangle (107.975,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,36.562) {$+$};
\fill[sea] (108.275,33.9) rectangle (113.6,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,36.562) {$+$};
\fill[ochre] (113.9,33.9) rectangle (119.225,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,36.562) {$-$};
\fill[ochre] (119.525,33.9) rectangle (124.85,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,36.562) {$-$};
\fill[ochre] (125.15,33.9) rectangle (130.475,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,36.562) {$-$};
\fill[ochre] (130.775,33.9) rectangle (136.1,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,36.562) {$-$};
\fill[sea] (136.4,33.9) rectangle (141.725,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,36.562) {$+$};
\fill[sea] (142.025,33.9) rectangle (147.35,39.225);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,36.562) {$+$};
\fill[sea] (102.65,39.525) rectangle (107.975,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (105.312,42.188) {$+$};
\fill[ochre] (108.275,39.525) rectangle (113.6,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (110.938,42.188) {$-$};
\fill[ochre] (113.9,39.525) rectangle (119.225,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (116.562,42.188) {$-$};
\fill[sea] (119.525,39.525) rectangle (124.85,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (122.188,42.188) {$+$};
\fill[ochre] (125.15,39.525) rectangle (130.475,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (127.812,42.188) {$-$};
\fill[sea] (130.775,39.525) rectangle (136.1,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (133.438,42.188) {$+$};
\fill[sea] (136.4,39.525) rectangle (141.725,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (139.062,42.188) {$+$};
\fill[ochre] (142.025,39.525) rectangle (147.35,44.85);
\node[white,inner sep=0pt,font=\footnotesize] at (144.688,42.188) {$-$};
\node at (125,49) {Row 3};
\end{tikzpicture}
\caption{The same 8 holes played in 2 ways. Taking the question mark first leaves us at the mercy of a coin. Starting on the long arm away from the center leads to the unique answer.}
\label{fig:cross}
\end{figure}

In Figure~\ref{fig:cross} the missing signs in rows 4 and 7 are forced by any finished row. Row 3 agrees with row 4 at 0 and 3, so once row 4 is known both signs in row 3 are forced. Finally row 3 agrees with row 0 on $J$, determining the whole of row 0 there. Thus the red sign must be a plus.

Here is the little calculation behind the last step. On $J$ the known row 3 is all positive, and on the complementary 4 positions it is all negative. The latter positions already contribute $-4$ against row 0. We must have
\[
 H_{00}+H_{03}+H_{04}+H_{07}=4.
\]
There is only one way to do this. Yet a minus at the center passes every triple test. We can play the same trick at all powers of 2 from 8 onwards.

\begin{prop}
At each order $N=2^k\geq8$ there is a board with $N$ holes and a unique completion for which a first choice passes every triple test and destroys the solution. At order 8 at least 8 holes are needed, and up to equivalence the only minimal example is the cross of Figure~\ref{fig:cross}.
\end{prop}
\begin{proof}
In the Walsh matrix take any nonzero $a,b\in\mathbb F_2^k$ with $a\cdot b=0$. Put $J=a^\perp$, $R=b^\perp$, and erase $\{0\}\times J$, $R\times\{0\}$ and $(a,b)$. The preceding uniqueness argument works with any row of $R$ other than $0,a$ in place of 4.

Consider a triple of rows through 0. With partners $r,s\ne a$ the 2 nonzero linear forms on $J$ given by $r,s$ are either equal or independent. In either case both can take the value 1 at the same $j$. Flip row 0 at 0 and $j$. With partners $a,s$ and $s\in R$, flip column 0 in all 3 rows. If $s\notin R$ flip the rectangle $\{0,a\}\times\{0,b\}$. Row $s$ has opposite signs at 0 and $b$, so all 3 products are preserved. Transpose for columns.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\fill[berry] (0.15,0.15) rectangle (8.85,8.85);
\fill[berry] (9.15,0.15) rectangle (17.85,8.85);
\fill[mist] (0.15,9.15) rectangle (8.85,17.85);
\fill[mist] (9.15,9.15) rectangle (17.85,17.85);
\fill[mist] (0.15,18.15) rectangle (8.85,26.85);
\fill[mist] (9.15,18.15) rectangle (17.85,26.85);
\node at (9,32) {$0,r,s$};
\fill[berry] (55.15,0.15) rectangle (63.85,8.85);
\fill[mist] (64.15,0.15) rectangle (72.85,8.85);
\fill[berry] (55.15,9.15) rectangle (63.85,17.85);
\fill[mist] (64.15,9.15) rectangle (72.85,17.85);
\fill[berry] (55.15,18.15) rectangle (63.85,26.85);
\fill[mist] (64.15,18.15) rectangle (72.85,26.85);
\node at (64,32) {$0,a,s$ with $s\in R$};
\fill[berry] (110.15,0.15) rectangle (118.85,8.85);
\fill[berry] (119.15,0.15) rectangle (127.85,8.85);
\fill[berry] (110.15,9.15) rectangle (118.85,17.85);
\fill[berry] (119.15,9.15) rectangle (127.85,17.85);
\fill[mist] (110.15,18.15) rectangle (118.85,26.85);
\fill[mist] (119.15,18.15) rectangle (127.85,26.85);
\node at (119,32) {$0,a,s$ with $s\notin R$};
\end{tikzpicture}
\caption{Local repairs in red, using columns $0,j$ in the first case and $0,b$ in the other 2. Every repair changes the sign at $(0,0)$. They cannot all be made together.}
\end{figure}

Let us catch all the culprits at order 8. Fix a completion, move the suspect to $(0,0)$ and make its row and column positive. We can label the rest so as to obtain the Walsh matrix. Indeed the plus signs in the remaining $7\times7$ square give 7 triples, with each pair of points on just one triple, by column orthogonality. Label 3 noncollinear points $1,2,4$ and the third points on their lines $3,5,6$ by binary addition. The lines through 7 must pair $1,2,4$ with $6,5,3$ respectively, leaving the line $3,5,6$. Thus our lines are the nonzero parts of the planes $x^\perp$.

Suppose we have at most 8 holes and the minus at the origin passes all tests but leaves no solution. Let $t$ be the number of holes in row 0. For a finished row $s$ put
\[
 D_s=\{j\mid (0,j)\text{ is a hole},\ s\cdot j=1\}.
\]
This set is nonempty by the pair test. Here is the useful observation. Every nonzero row $r$ perpendicular to all of $D_s$ needs at least 2 holes. Indeed with at most one it is fixed against $s$. In the triple $0,r,s$ we then lose a column of type $(+,+)$, recording the products of row 0 with $r,s$. To replace it, another hole in row 0 must have type $(-,-)$, impossible by the choice of $r$. Thus for $d=|D_s|$ equal to 1 or 2 we need respectively 3 or 1 other rows with at least 2 holes.

We cannot have $t=1$. A finished row would force the sign, and with one hole per row Proposition 11.3 applies. Suppose $t=2$, with holes at $0,j$. Some row is finished, so $d=1$. All 4 rows in $j^\perp$ must therefore have 2 holes each, and the rest are finished.

Take a nonzero $r\in j^\perp$ and a finished $s$. In the triple $0,r,s$ we must flip both signs in row 0 to stay orthogonal to $s$. Since rows $0,r$ agree at $0,j$ we must also change row $r$, hence flip both its signs to stay orthogonal to $s$. Its holes $u,v$ thus satisfy $s\cdot(u+v)=1$ for every $s$ outside $j^\perp$. This gives $u+v=j$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0}{0}{4}{3.68}{
  RB000000,
  00000000,
  00RB0000,
  00000000,
  000000RB,
  00000000,
  0000++00,
  00000000}
\node[text=ink] at (16,36) {flip 3 signs};
\Board{51}{0}{4}{3.68}{
  BG000000,
  00000000,
  00BG0000,
  00000000,
  000000BG,
  00000000,
  0000++00,
  00000000}
\node[text=ink] at (67,36) {translate by $j=1$};
\Board{102}{0}{4}{3.68}{
  RG000000,
  00000000,
  00RG0000,
  00000000,
  000000RG,
  00000000,
  0000++00,
  00000000}
\node[text=ink] at (118,36) {flip all 6 signs};
\end{tikzpicture}
\caption{One repair of rows $0,2,4$ in red, its translate in green, and both together. The 2 holes in row 6 stay out of this triple. Binary addition of 1 exchanges neighbors in each pair of columns.}
\end{figure}

Now take two distinct nonzero rows $r,r'$ in $j^\perp$. In any repair of $0,r,r'$ all 3 flip counts have the same parity, since each pair must change an even number of products. If row 0 flips twice, both partners must again flip twice. Otherwise all flip once. Repeat the repair translated by $j$ and keep both changes. On a shared pair the two flips had to coincide, since each row is constant there. On disjoint pairs we simply double a zero change in the scalar product. Thus reversing all 8 signs works globally, a contradiction.

For $t=3$ at least 2 rows are finished. Each has $d=2$, since $d=1$ would cost $3+6$ holes. Only 2 rows can be negative at both nonzero holes. This leaves 5 rows with one hole each, contradicting the requirement for $d=2$.

Thus both arms have length at least 4, counting the center. Take the shorter one, say the row, of length 4. At least 3 rows are finished and at most 2 can be negative at all 3 nonzero holes. Thus some $s$ has $d\leq2$, requiring another row with 2 holes. This leaves exactly 4 holes on each arm and one extra hole $(a,b)$ in a row already hit. By transposition its column is already hit too.

If the 3 nonzero holes in row 0 were independent, the 4 finished rows would have $d=2,2,2,3$, since $d=1$ is too costly. For each pair the perpendicular row has two zero coordinates in the dual basis, in different places for the 3 pairs. We need 3 rows with 2 holes and we have only one. Hence the arm is a plane, necessarily $a^\perp$ by the same observation. Likewise the other is $b^\perp$, so $a\cdot b=0$. All such pairs are equivalent by dual changes of basis, since $b$ is a nonzero point in the plane $a^\perp$.
\end{proof}

So we can lose as late as visit 57, in exactly $7\cdot3=21$ ways for a fixed Walsh matrix with the suspect at the origin. Pick $a$, then pick $b$ in its plane. We can get there by writing the other 56 signs correctly in any order, with positive probability.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0.08}{0.08}{5.25}{5.09}{
  +00++00+,
  00000000,
  00000000,
  +00+0000,
  +0000000,
  00000000,
  00000000,
  +0000000}
\fill[berry] (0,0) rectangle (5.25,5.25);
\node at (21,47) {$N=8$};
\Board{50.08}{0.08}{2.625}{2.465}{
  +00++00++00++00+,
  0000000000000000,
  0000000000000000,
  +00+000000000000,
  +000000000000000,
  0000000000000000,
  0000000000000000,
  +000000000000000,
  +000000000000000,
  0000000000000000,
  0000000000000000,
  +000000000000000,
  +000000000000000,
  0000000000000000,
  0000000000000000,
  +000000000000000}
\fill[berry] (50,0) rectangle (52.625,2.625);
\node at (71,47) {$N=16$};
\Board{100.08}{0.08}{1.3125}{1.1525}{
  +00++00++00++00++00++00++00++00+,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +00+0000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000,
  +0000000000000000000000000000000,
  00000000000000000000000000000000,
  00000000000000000000000000000000,
  +0000000000000000000000000000000}
\fill[berry] (100,0) rectangle (101.312,1.312);
\node at (121,47) {$N=32$};
\end{tikzpicture}
\caption{The same trap enlarged. Blue and red are the reserve. The red cell is a bad place to begin. For each of these boards an exact solver gains strictly over the continuation starting there.}
\label{fig:family}
\end{figure}

But here we had a surprise. Put a minus at the origin. With 6 more holes, Claude's enumeration in \texttt{holes.c} finds that none of the $\binom{63}6=67945521$ patterns passes the tests. So far so good. With 7 more holes, 108 of the $\binom{63}7=553270671$ patterns pass. We have just accounted for 21. What happened to the other 87?

They give a second solution. By Proposition 5.2 it must differ in all 8 places. Conversely any trade of size 8 through the origin gives a second solution, and so passes the tests. Our 87 patterns are precisely these trades. Let us count them without trying half a billion possibilities.

Write $G(k,r)$ for the number of $r$-dimensional subspaces of $\mathbb F_2^k$. Counting ordered bases gives $G(k,r)=\prod_{i=0}^{r-1}\frac{2^k-2^i}{2^r-2^i}$. For $k=3$ we obtain $1,7,7,1$, and for $k=4$ we obtain $1,15,35,15,1$.

\begin{thm}
The number of trades of size $2^k$ through a specified entry of the Walsh matrix $H_{xy}=(-1)^{x\cdot y}$ on $\mathbb F_2^k$ is
\[
 \sum_{r=0}^k G(k,r)\sum_{m=0}^{\min(r,3)} G(r,m)2^{m(m-1)/2}.
\]
In particular we have $87$ at order 8 and $897$ at order 16.
\end{thm}
\begin{proof}
Translating the row and column indices only changes row and column signs, so take the specified entry at the origin. Let $R$ be the set of affected rows, and $S_x$ the set of changes in row $x\in R$. As in the equality case of the bound of \'{O} Cath\'ain and Wanless \cite{trade}, we have
\[
 |R|\cdot|S_x|=2^k.
\]
Indeed, erase the trade. We have two choices for row $x$ against the finished rows, so Lemma 5.1 gives $|S_x|\geq2^k/|R|$. Their sum is $2^k$, forcing equality throughout. Better still, the submatrix on $R\times S_x$ has rank one, since a single eigenvalue accounts for the whole trace in that proof.

Apply this first with $x=0$. Since $0\in S_0$, the rectangle $R\times S_0$ is all positive. Thus $S_0\subset\langle R\rangle^\perp$ and equality of sizes forces $|\langle R\rangle|=|R|$, so $R$ is a subspace and $S_0=R^\perp$. On every other rectangle the columns coincide, since row 0 is positive. Thus $S_x$ is a whole coset of $R^\perp$, specified by the common restriction $f(x)\in R^*$ of its columns as linear forms on $R$. We have $f(0)=0$.

For rows $x,y\in R$ with distinct cosets the product changes sign on both cosets. It is constant on each, so the two signs must be opposite. Thus our entire condition is
\[
 (x+y)\cdot(f(x)+f(y))=1\qquad\text{if }f(x)\ne f(y).
\]
Indeed equal cosets do nothing to the product. Against a row outside $R$ the product sums to zero on any coset by character orthogonality.

Put $U=\langle f(R)\rangle\subset R^*$. If $f(x)=f(y)$, comparison with any $z$ outside this fiber gives $(x+y)\cdot(f(x)+f(z))=0$. These differences span $U$ since $f(0)=0$. Conversely $x+y\in U^\perp$ forces $f(x)=f(y)$ by our condition. Thus the fibers are exactly the cosets of $U^\perp$ in $R$. Since $R/U^\perp=U^*$ has the same size as $U$, our map induces a bijection $q:U^*\to U$ fixing zero.

In dual bases with $m=\dim U$ we recognize the condition of Das and Sundar Rajan \cite{das} for real orthogonal designs. Taking one argument zero, then expanding, gives
\[
 x\cdot q(x)=1,\qquad x\cdot q(y)+y\cdot q(x)=1
\]
for $x\ne0$ in the first formula and distinct nonzero $x,y$ in the second. For $m>0$ put the nonzero vectors and their images into the columns of $A,B$ respectively. Over $\mathbb F_2$ we have
\[
 A^tB+B^tA=I+J,
\]
with $J$ all ones. The kernel on the right consists of the constant vectors, so the rank is $2^m-2$. On the left it is at most $2m$. Thus $m\leq3$.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0}{0}{4}{3.68}{
  R+++++++,
  00000000,
  00000000,
  00000000,
  00000000,
  00000000,
  00000000,
  00000000}
\node[text=ink] at (16,36) {1 trade};
\Board{39}{0}{4}{3.68}{
  R+++0000,
  00000000,
  00000000,
  00000000,
  0000++++,
  00000000,
  00000000,
  00000000}
\node[text=ink] at (55,36) {14 trades};
\Board{78}{0}{4}{3.68}{
  R+000000,
  00000000,
  00++0000,
  00000000,
  000000++,
  00000000,
  0000++00,
  00000000}
\node[text=ink] at (94,36) {42 trades};
\Board{117}{0}{4}{3.68}{
  R0000000,
  0+000000,
  000+0000,
  000000+0,
  0000000+,
  0000+000,
  00000+00,
  00+00000}
\node[text=ink] at (133,36) {30 trades};
\end{tikzpicture}
\caption{One example from each pile. Reverse all the colored signs, including the red one. Each board on the right uses twice as many rows and half as many places per row as its neighbor on the left.}
\label{fig:fourtrades}
\end{figure}

For $m=0,1,2,3$ one solution each, in binary order starting at 0, is
\[
 (0),\qquad (0,1),\qquad (0,1,3,2),\qquad (0,1,3,6,7,4,5,2).
\]
These can be checked directly. The last is one of the 8 Fano permutations of Filmus \cite{filmus}. Its graph is the last board in Figure~\ref{fig:fourtrades}. For the difference $D$ of two solutions we have $x\cdot D(y)=y\cdot D(x)$ for all $x,y$, so $D$ is linear by testing against the basis vectors. Also $x\cdot D(x)=0$. Conversely adding any alternating matrix preserves our condition, hence injectivity. This gives $2^{m(m-1)/2}$ choices.

Choose $R$, then $U$, then $q$. Each choice reconstructs a trade by taking the cosets prescribed by $f(x)=q(x|_U)$, and all three choices are recovered from it. At orders 8 and 16 the contributions by dimension of $R$ are respectively
\[
 1+14+42+30=87,\qquad 1+30+210+450+206=897.\qedhere
\]
\end{proof}

How often do we actually lose on visit 57? For each of the 6 orders of Section 4, look at the very last visit at which the last solution can disappear, using triples. In the order of the table there we get
\[
 37,\quad 37,\quad 25,\quad 40,\quad 49,\quad 25.
\]
Thus handing the last 8 places to an exact solver gains us absolutely nothing in any of these experiments.

Now visit the complement of the cross by rows, taking both indices in the order $1,2,\ldots,7,0$. With the same exact counting procedure we obtain
\[
 \begin{array}{lr}
  \text{Completable after 56 visits} &1604118/2097152\\
  \text{Success with the center first} &1603223/2097152.
 \end{array}
\]
The difference is $895/2097152$. We can save all 895 by asking for help, or simply by starting with $(4,0)$. Indeed this sign is forced against a finished row, and then we have only 7 holes. 

The number 895 counts units of probability $2^{-21}$. Several units can belong to a single board.

Playing the ending well is one thing. Arriving at a good position is quite another. The cross gives the solver a chance to show off, but we have already lost nearly a quarter of the players before it comes into play.

\begin{question}
Suppose we reserve $cN$ positions for exact completion and use the triple test on the other positions, with $c$ fixed. How should the reserve be placed to maximize the probability of reaching a completable array?
\end{question}

The accompanying programs include the trial records, the exact counts, the 2 decoders and the calculations on words. We can check the order-8 probabilities independently by row recursion. The program \texttt{trades.py} constructs and checks the 87 and 897 trades above. As a check on the proof, \texttt{holes.c} tries all 128 fillings after the minus at the origin on each of the 108 surviving boards.

We began by wondering where we had gone wrong, with one sign still to write. It seems that by then we should have been worrying for quite some time.

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1mm,y=-1mm,font=\small]
\Board{0.1}{0.1}{8}{7.8}{
  0000,
  00++,
  0-0R,
  0-RR}
\node at (16,36) {$9$};
\Board{38.1}{0.1}{4}{3.8}{
  00000000,
  0000++++,
  000000++,
  0000++++,
  0-0-0-0R,
  0-0-+R+R,
  0---0-RR,
  0---RRRR}
\node at (54,36) {$31$};
\Board{76}{0}{2}{2.02}{
  0000000000000000,
  00000000++++++++,
  000000000000++++,
  00000000++++++++,
  00000000000000++,
  00000000++++++++,
  000000000000++++,
  00000000++++++++,
  0-0-0-0-0-0-0-0R,
  0-0-0-0-+R+R+R+R,
  0-0-0-0-0-0-+R+R,
  0-0-0-0-+R+R+R+R,
  0---0---0---0-RR,
  0---0---+RRR+RRR,
  0-------0---RRRR,
  0-------RRRRRRRR}
\node at (92,36) {$117$};
\Board{114}{0}{1}{1.02}{
  00000000000000000000000000000000,
  0000000000000000++++++++++++++++,
  000000000000000000000000++++++++,
  0000000000000000++++++++++++++++,
  0000000000000000000000000000++++,
  0000000000000000++++++++++++++++,
  000000000000000000000000++++++++,
  0000000000000000++++++++++++++++,
  000000000000000000000000000000++,
  0000000000000000++++++++++++++++,
  000000000000000000000000++++++++,
  0000000000000000++++++++++++++++,
  0000000000000000000000000000++++,
  0000000000000000++++++++++++++++,
  000000000000000000000000++++++++,
  0000000000000000++++++++++++++++,
  0-0-0-0-0-0-0-0-0-0-0-0-0-0-0-0R,
  0-0-0-0-0-0-0-0-+R+R+R+R+R+R+R+R,
  0-0-0-0-0-0-0-0-0-0-0-0-+R+R+R+R,
  0-0-0-0-0-0-0-0-+R+R+R+R+R+R+R+R,
  0-0-0-0-0-0-0-0-0-0-0-0-0-0-+R+R,
  0-0-0-0-0-0-0-0-+R+R+R+R+R+R+R+R,
  0-0-0-0-0-0-0-0-0-0-0-0-+R+R+R+R,
  0-0-0-0-0-0-0-0-+R+R+R+R+R+R+R+R,
  0---0---0---0---0---0---0---0-RR,
  0---0---0---0---+RRR+RRR+RRR+RRR,
  0---0---0---0---0---0---+RRR+RRR,
  0---0---0---0---+RRR+RRR+RRR+RRR,
  0-------0-------0-------0---RRRR,
  0-------0-------+RRRRRRR+RRRRRRR,
  0---------------0-------RRRRRRRR,
  0---------------RRRRRRRRRRRRRRRR}
\node at (130,36) {$459$};
\end{tikzpicture}
\caption{The price of doubling. Starting at order 4, we count the grey cells of the bit-reversed matrices as in Section 3. At order 32 we need 459 coins for 1024 signs.}
\end{figure}

\end{document}